\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = eng-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = eng-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = eng-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = eng-palatino-sc, load = eng-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{alltt}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\ENGtitle{GAI-MUA Math: A Topos-Native Engine for Recursive Mathematical Discovery}
\def\ENGsubtitle{Kernel-Gated Experts and a Self-Reflective Meta-Layer}
\def\ENGshorttitle{GAI-MUA Math: a topos-native engine}
\def\ENGauthor{Vincent Liu}
\def\ENGaffiliation{WiseMotif.ai}
\def\ENGaffiliationurl{https://wisemotif.ai}
\def\ENGemail{vincent.liu@wisemotif.ai}
\def\ENGorcid{https://orcid.org/0009-0000-8718-222X}
\def\ENGversion{Preprint \textperiodcentered\ Version 1.0.0}
\def\ENGdate{December 2026}
\def\ENGdoi{10.5281/zenodo.24745118}
\def\ENGlicence{CC BY 4.0}
\def\ENGmsc{68V15 (primary), 68V20, 03B35, 18B25, 18F20, 68T05, 68T20 (secondary)}
\def\ENGkeywords{automated theorem proving, Lean 4, topos theory, sheaves and descent, mixture of experts, mathematical discovery, formal verification}
\hypersetup{pdftitle={GAI-MUA Math: A Topos-Native Engine for Recursive Mathematical Discovery. Kernel-Gated Experts and a Self-Reflective Meta-Layer}, pdfauthor={Vincent Liu}, pdfsubject={The engineering realisation of the Grothendieckian Machine, a paper of the Grothendieckian Programme}, pdfkeywords={automated theorem proving, Lean 4, topos theory, sheaves and descent, mixture of experts, mathematical discovery, formal verification}}

\def\DspecPages{1,724}
\def\DspecReqs{1,716}
\def\DspecImpl{1,372}

\def\DpartIReqs{125}
\def\DpartIImpl{116}
\def\DpartIIReqs{150}
\def\DpartIIImpl{138}
\def\DpartIIIReqs{85}
\def\DpartIIIImpl{83}
\def\DpartIVReqs{217}
\def\DpartIVImpl{183}
\def\DpartVReqs{107}
\def\DpartVImpl{107}
\def\DpartVIReqs{237}
\def\DpartVIImpl{237}
\def\DpartVIIReqs{145}
\def\DpartVIIImpl{123}
\def\DpartVIIIReqs{78}
\def\DpartVIIIImpl{30}
\def\DpartIXReqs{128}
\def\DpartIXImpl{128}
\def\DpartXReqs{210}
\def\DpartXImpl{204}
\def\DpartXIReqs{93}
\def\DpartXIImpl{15}
\def\DpartXIIReqs{79}
\def\DpartXIIImpl{3}
\def\DpartXIIIReqs{52}
\def\DpartXIIIImpl{2}
\def\DpartOtherReqs{10}
\def\DpartOtherImpl{3}
\def\Dtests{1,642}
\def\DmutPy{69}
\def\DmutLean{1,313}
\def\DmutAll{1,382}
\def\Dvectors{9,192}
\def\Dgates{44}
\def\DleanDecls{135,838}
\def\DleanTheorems{22,328}
\def\DleanReqTheorems{2,461}
\def\DleanToolchain{4.36.0-rc2}
\def\DleanModules{446}
\def\Dmathlib{b7fb16a940e9}
\def\DpyModules{162}
\def\DtestFiles{81}
\def\Djudgments{789}
\def\DrpcMethods{11}
\def\DexpertsDeclared{six}
\def\DexpertsRouted{three}
\def\DmodelsGB{16}
\def\DprofLapMiB{7,000}
\def\DprofWorkMiB{22,000}
\def\DpyMin{3.12}
\def\DpyMax{3.13}
\def\DmemMinGB{8}
\def\DdiskMinGB{12}
\def\DdoiSoftware{10.5281/\allowbreak zenodo.24745089}
\def\DdoiSpec{10.5281/\allowbreak zenodo.24745109}
\def\DdoiPaper{10.5281/\allowbreak zenodo.24745118}
\def\DrepoSoftware{github.com/\allowbreak gai-mua/\allowbreak gai-mua-math}

\def\DrepoOrg{github.com/gai-mua}
\def\Dgpu{RTX A2000 8GB Laptop GPU}
\def\DgpuGB{8}
\def\Dprofile{laptop-8g}
\def\Dtargets{six}

\def\DtaskFile{RSLTheory}
\def\DtaskRounds{two}
\def\DtaskCorr{three}
\def\DbaseFiles{955}
\def\DbaseDigest{f4fd2eac52602bd1}
\def\DarchOnly{\texttt{leg\_neg\_one}}
\def\DarchDigest{ed1362126e4fc390}
\def\DablEzeroDigest{49c6e2d5fd847fc0}
\def\DablEthreeDigest{78912316737fe0d2}
\def\DablEtwoDigest{efa293bad45f7959}
\def\DablFullDigest{e902e834adff8db0}
\def\DablEzeroProved{one}
\def\DablEzeroSec{555}
\def\DablEzeroCalls{456}
\def\DablEthreeProved{two}
\def\DablEthreeSec{518}
\def\DablEthreeCalls{456}
\def\DablEtwoProved{two}
\def\DablEtwoSec{4,562}
\def\DablEtwoCalls{2,514}
\def\DablFullProved{two}
\def\DablFullSec{3,505}
\def\DablFullCalls{2,386}
\def\DarchProved{three}
\def\DarchSec{4,346}
\def\DrerunStages{thirteen}
\def\DrerunCommon{six}
\def\DrerunAgree{six}
\def\DsmokeStmtSha{df52c556cf399b2c}
\def\DsmokeProofSha{02194d908d550f0d}
\def\DsmokeProofLines{33}
\def\DsmokeExpertSec{99.8}
\def\DsmokeDeclSec{15.2}
\def\DahmHexagon{2611.01265}
\def\DahmPages{113}
\def\DahmTheorems{210}
\def\DahmModules{66}
\def\DmclFamilies{sixteen}
\def\DmclSkeletons{seventeen}
\def\DcatPacks{46}
\def\DcatEntries{691}

\def\DworksPages{26,021}
\def\DworksChapters{995}
\def\DworksFormulas{349,000}
\def\DworksStatements{10,500}
\def\DworksAlgorithms{714}
\def\DworksFigures{1,434}
\def\DspecParts{thirteen}

\def\DdictEntries{3,425}
\def\DrecordTypes{3,117}
\def\DrecordChecks{86}
\def\DlicenceRules{400}
\def\DrecordModules{119}
\def\DobsKinds{twelve}
\def\DobsActions{23}
\def\DengineSteps{22}
\def\DlatHeld{85}
\def\DlatTrain{391}
\def\DlatExplCalls{203}
\def\DlatExplSolved{76}
\def\DlatLearnCalls{155}
\def\DlatLearnSolved{83}
\def\DlatLatCalls{150}
\def\DlatLatSolved{83}
\def\DlatBoundCalls{85}
\def\DlatBoundSolved{85}
\def\DmthreePool{nine}
\def\DmthreeMasked{eleven}
\def\DfamCount{six}
\def\DmthreeHeld{1,231}

\def\DmthreeWalls{81}

\def\DmthreeValues{1,616,642}
\def\DgcodeAdmitted{two}
\def\DgcodeOf{three}
\def\DuoneRings{eight}

\def\DutwoWorlds{39}
\def\DutwoOutcomes{234}
\def\DutwoChannels{six}
\def\DutwoActed{three}
\def\DutwoCerts{231}
\def\DufourCM{five}
\def\DscanData{146}
\def\DscanRank{eight}
\def\DscanWorlds{three}
\def\DthesesImpl{eight}
\def\DthesesOpen{T4, T8, T10, T11}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{engteal}{HTML}{0B5F63}      % the darkest teal of the AURORA scale (7.0 : 1 on white)
\definecolor{engrule}{HTML}{A7C2C5}
\definecolor{enggrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=engteal,citecolor=engteal,urlcolor=engteal,filecolor=engteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{engfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}

\makeatletter
\newcommand{\ENGmaketitle}[1]{%
  \thispagestyle{engfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{enggrey}\ENGversion\enspace\textperiodcentered\enspace\ENGdate\hfill
   \ifx\ENGdoi\@empty\else\href{https://doi.org/\ENGdoi}{doi:\ENGdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\ENGlicence}\par}%
  \vspace{1.4mm}{\color{engrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\ENGtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\ENGsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\ENGauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\ENGaffiliationurl}{\ENGaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\ENGemail}{\ENGemail}\enspace\textperiodcentered\enspace\url{\ENGorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\ENGmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\ENGkeywords.\par}%
  \vspace{2mm}%
  \endgroup}

\newcounter{engpart}
\renewcommand{\theengpart}{\Roman{engpart}}
\fancypagestyle{engpart}{\fancyhf{}}
\newcommand{\ENGpart}[3]{% #1 label, #2 the name, #3 the summary
  \clearpage\thispagestyle{engpart}%
  \refstepcounter{engpart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{\texorpdfstring{\protect\engtocpart{\theengpart}{#2}}{Part \theengpart. #2}}%
  \vspace*{.26\textheight}%
  \begin{center}
    {\color{engrule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{engteal}Part \theengpart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{engrule}\rule{.28\textwidth}{.4pt}}\par\vspace{6mm}%
    \begin{minipage}{.72\textwidth}\centering\small\itshape #3\end{minipage}\par
  \end{center}
  \clearpage}
\def\@pnumwidth{1.9em}
\newdimen\eng@tocgap \eng@tocgap=1.5em
\newcommand{\engtocpart}[2]{\hb@xt@5.5em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip5.5em\rightskip\@pnumwidth\@plus4em\advance\rightskip\eng@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-5.5em{\scshape #1}\nobreak\hskip\eng@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\eng@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\eng@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.4em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.4em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.5em}{\z@}{}}
\def\eng@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\eng@tocentry}
\def\tocsubsection{\eng@tocentry}
\def\tocsubsubsection{\eng@tocentry}
\def\tocappendix{\eng@tocentry}
\def\@secnumfont{\bfseries}
\def\eng@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\eng@needspace{9\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\eng@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\ENGkeep}[1]{\eng@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}

\newtheoremstyle{engplain}{.9\baselineskip plus .25\baselineskip minus .1\baselineskip}%
  {.9\baselineskip plus .25\baselineskip minus .1\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{engdefinition}{.9\baselineskip plus .25\baselineskip minus .1\baselineskip}%
  {.9\baselineskip plus .25\baselineskip minus .1\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{engremark}{.6\baselineskip plus .2\baselineskip minus .05\baselineskip}%
  {.6\baselineskip plus .2\baselineskip minus .05\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\ENGsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{engplain}
\newtheorem{theorem}{Theorem}[section]
\ENGsharedthm{proposition}{Proposition}
\ENGsharedthm{lemma}{Lemma}
\ENGsharedthm{corollary}{Corollary}
\theoremstyle{engdefinition}
\ENGsharedthm{definition}{Definition}
\ENGsharedthm{construction}{Construction}
\ENGsharedthm{principle}{Principle}
\theoremstyle{engremark}
\ENGsharedthm{remark}{Remark}
\ENGsharedthm{example}{Example}

\newwrite\eng@lnk
\AtBeginDocument{\immediate\openout\eng@lnk=\jobname.lnk\relax}
\def\eng@laststmt{}\def\eng@lastkind{}
\newcommand{\eng@track}[2]{\AddToHook{env/#1/end}{\xdef\eng@laststmt{\@currentlabel}\gdef\eng@lastkind{#2}}}
\eng@track{theorem}{Theorem}\eng@track{proposition}{Proposition}\eng@track{lemma}{Lemma}
\eng@track{corollary}{Corollary}\eng@track{definition}{Definition}\eng@track{construction}{Construction}
\eng@track{principle}{Principle}\eng@track{remark}{Remark}\eng@track{example}{Example}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \immediate\write\eng@lnk{\string\ENGleanrow{\eng@lastkind}{\eng@laststmt}{}{\detokenize{#2}}}%
  \else
    \immediate\write\eng@lnk{\string\ENGleanrowref{#1}{}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\eng@rows
\newread\eng@in

\newcommand{\ENGanchortable}{\IfFileExists{generated/lean-anchors.tex}{%
  \global\eng@rows{}%
  \openin\eng@in=generated/lean-anchors.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\eng@in
    \read\eng@in to\eng@line
    \ifx\eng@line\@empty\else\global\eng@rows\expandafter{\the\expandafter\eng@rows\eng@line}\fi
  \repeat
  \endgroup\closein\eng@in
  \begin{longtable}{@{}l l r >{\raggedright\arraybackslash}p{.62\textwidth}@{}}\toprule
  Statement & & Page & Lean declarations\\\midrule\endhead
  \the\eng@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\N}{\mathbb{N}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Psh}{\mathbf{Psh}}

\newcommand{\Sub}{\mathrm{Sub}}

\newcommand{\Om}{\Omega}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\disc}{disc}

\DeclareMathOperator{\compose}{compose}

\newcommand{\st}[1]{\mathsf{#1}}
\newcommand{\Ex}[1]{\textup{E#1}}
\newcommand{\Ly}[1]{\textup{L#1}}
\newcommand{\Mt}[1]{\textup{M#1}}

\newcommand{\sigH}{\sigma_{\mathrm H}}
\newcommand{\CB}{C_{\mathrm B}}

\newcommand{\Hone}{\mathsf{H}_2}
\newcommand{\Sthreethree}{\mathsf{S}_{33}}
\newcommand{\Sthree}{\mathsf{S}_{3}}
\DeclareUrlCommand\code{%
  }
\newcommand{\ENGplate}[1]{\makebox[\textwidth][c]{\includegraphics{#1}}}

\crefname{construction}{Construction}{Constructions}
\crefname{principle}{Principle}{Principles}
\crefname{engpart}{Part}{Parts}
\setlist{leftmargin=1.6em,itemsep=.25ex,topsep=.6ex}
\setlist[enumerate]{leftmargin=*,labelindent=0pt}   % the widest label, "(iii)", stays inside the measure
\setlist[description]{style=unboxed,leftmargin=1.2em,labelsep=.6em,font=\normalfont\bfseries}


\begin{document}
\ENGmaketitle{GAI-MUA Math is the engineering realisation of the Grothendieckian Machine, the machine at the centre of the
Grothendieckian Programme: an engine for mathematical structure discovery and creative reasoning, built from the
machine's architecture and topos-native kernel through a specification of 1,716 requirements into a system whose
every conclusion the Lean kernel decides. Its design follows the twelve theses of the programme. The unit of
knowledge is a typed world, not a sentence; status is part of a type; attention is rebuilt as descent, so that a
context is a site, the evidence a sheaf on it and a conclusion a global section, which exists only where the local
data glue. Where they do not, the engine computes the obstruction as a certified object and makes it the start of
new work: the rising-sea loop turns obstructions into conjectures, proofs, new structures, new
languages and new worlds, each admitted by the kernel, and a calculus of proved methods supplies reusable shapes of
argument. Topos-MoE routes proof experts by a coverage condition: an expert is the open sub-topos of a competence
region, a family is admitted only when its regions cover every goal, and the glued proof stands only when the kernel
accepts it whole. A self-reflective meta-layer extends the engine under a constitution in which no component judges
what it produced. Language models propose and decide nothing, so the engine runs on one laptop GPU with
8~GB of memory and open models of seven and eight billion parameters. We present the system with the Lean theorems
that state its guarantees, the engineering that traces every requirement to code, tests and receipts, an evaluation
on its own research frontier, and its part in a campaign on Grothendieck's standard conjectures, where its scan of
146 hypergeometric data found the two new worlds that the fixed-point theorem of Alien Hodge Motives covers with the
first.
}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{A machine for doing mathematics}\label{sec:intro-machine}
Machine proof in Lean has become a working instrument. Systems trained by reinforcement learning write formal proofs
of competition problems \cite{AlphaProof2025,Aristotle2025,SeedProver2025}; open models with a few billion parameters
write whole proofs and repair them against the kernel's messages \cite{DeepSeekProverV2,GoedelProverV2}; step provers
search the space of tactics one state at a time \cite{BFSProverV2,LeanDojo2023,GPTf2020}. Language models have also
found new mathematical constructions when a symbolic engine or an evaluator checks what they propose
\cite{AlphaGeometry2024,FunSearch2024,AlphaEvolve2025}. In all of these the source of trust is the same: a kernel, or
an evaluator, that checks a candidate the model has written \cite{BarendregtWiedijk2005}.

Research mathematics asks for something these systems do not organise. A proof search that fails returns a failure;
it does not return what blocked it, in which setting, or what would have to exist for the argument to go through.
Yet in research the place where an argument fails is the most informative object in sight, and the characteristic
creative act is not the next step of a proof but the construction of the setting in which the proof becomes possible.
Grothendieck described his own way of working as letting the sea rise until the problem dissolves: instead of
attacking a statement, one builds the theory in which it becomes evident \cite{GrothendieckRS}. A machine that is to
take part in that kind of work must locate an obstruction precisely, treat it as a mathematical object with its own
certificate, and respond to it by building new structure, a new language or a new world in which the obstruction
disappears; and it must do so while keeping every step checkable by a party that does not trust it.

This paper presents GAI-MUA Math, an engine built to do that, and the architecture that makes it possible. Three
levels are to be kept apart. The \emph{Grothendieckian Programme} \cite{TGP2026} is the research system: a programme
volume, three papers \cite{Overview2026,Theses2026,Problems2026} and seven monographs
\cite{GAIMUA2026,TNI2026,ASD2026,FAG2026,TAP2026,SPG2026,TAT2026}, which together state how a machine should take
part in mathematics and name the problems on which it is to be tested. At its centre stands the \emph{Grothendieckian
Machine}, designed in the first of the seven works, \emph{GAI-MUA: The Grothendieckian Machine} \cite{GAIMUA2026},
over the topos-native reasoning kernel designed in the second \cite{TNI2026}; the other five are research monographs
that supply it with problems and obstructions. GAI-MUA Math is the engineering realisation of the Grothendieckian
Machine: the machine built through its specification \cite{Spec2026} and set to work on the research problems of the
programme. The adjective \emph{Grothendieckian} in these works ``names a mathematical method used in the seven
works'' \cite[p.~39]{TGP2026}: it attributes nothing to a person. The method is the rising sea; the programme asks
that it become an operation a machine can perform and a checker can audit, and the Grothendieckian Machine is
designed to perform it.

The engine is accordingly to be judged on two counts. As the realisation of the machine, it is judged against the
specification of the machine, requirement by requirement, by a traceability that names for every requirement its
module, its test and its receipt; Parts~\ref{part:system} to~\ref{part:engineering} of this paper describe the machine as built and the evidence that it
was built as specified. As an instrument of the programme, it is judged by what it does on the programme's problems,
recorded with its provenance and with the boundary of every claim; \cref{part:evaluation} reports that work.

\subsection{The idea: from token continuation to world-scoped action}\label{sec:intro-idea}
The programme volume describes the Grothendieckian Machine as ``a verification-first operating system for
mathematical worlds, not as a monolithic language model'' \cite[p.~15]{TGP2026}. Both halves of the sentence carry weight. The positive half names what the system is
organised around: worlds that are typed, versioned and checkable, and evidence that a party that does not trust the
producer can replay. The negative half excludes an architecture in which capability grows by scale and correctness
is hoped for downstream. The move it describes is ``from token continuation to world-scoped action''
\cite[p.~15]{TGP2026}: a query is not continued but compiled against an admitted world, a target, an assumption
closure, a supported fragment, a resource envelope and a set of permitted operations, and when the construction a
query needs does not exist, the system emits a typed record of the deficiency instead of the most plausible answer
\cite[Chapter~1]{Spec2026}.

The programme states the idea as twelve theses \cite{Theses2026}, and the specification turns each of them into a
principle with a mechanism and a preregistered test. The first is that ``For a reasoning system, the unit of mathematical knowledge is a typed,
verifiable world, not an isolated theorem'' \cite[Thesis~1]{Theses2026}. The fourth is that ``Attention can be
rebuilt as descent'' \cite[Thesis~4]{Theses2026}: the second of the seven works, \emph{Topos-Native Intelligence}
\cite{TNI2026}, rebuilds the reasoning substrate on sites and sheaves, so that a context is a site, the evidence about
it is a sheaf of local information, and a conclusion is a global section, which exists exactly when the local data
glue. Where they do not glue, the failure is a cohomology class that can be located and certified. The eighth thesis
is the rising sea itself: ``Hard problems are better approached by raising the surrounding theory than by direct
attack'' \cite[Thesis~8]{Theses2026}. And the eleventh asks that ``A mathematical reasoning system must be able to
create notation and language, not only use them'' \cite[Thesis~11]{Theses2026}.

Two further theses fix the discipline under which all of this happens. ``Operational completion does not imply
mathematical validity, which does not imply epistemic promotion, which does not imply publication''
\cite[Thesis~6]{Theses2026}; and ``Machines may propose; humans authorize publication'' \cite[Thesis~7]{Theses2026}.
Together they separate proposal from certification by capability rather than by convention: the components that
generate candidates cannot sign them, and the components that can sign hold no power to generate.
\Cref{sec:programme} sets out the twelve theses and the mechanism that carries each.

\subsection{From the machine to an engine}\label{sec:intro-engine}
Between the machine as designed and a running engine stands a specification. The seven works comprise thirty-four
volumes of \DworksPages{} pages and \DworksChapters{} chapters \cite[p.~12]{TGP2026}: more structure than any reader
holds in mind, and an implementer who proceeds from impressions builds something that resembles the architecture
without behaving like it. \emph{GAI-MUA: The Engineering Specification} \cite{Spec2026} is the specification of the
Grothendieckian Machine. It draws on all seven works and condenses them, to the single criterion of what an engineer
must know to build the core engine of the machine and determine whether it conforms, into \DspecPages{} pages,
\DspecParts{} Parts and \DspecReqs{} normative requirements. Every requirement carries the printed page of the work it
comes from, the test that decides it, a profile and its status in the reference implementation. GAI-MUA Math is that
reference implementation, version 1.0: \DspecImpl{} of the \DspecReqs{} requirements are implemented, each with an
implementing module, a passing test and an effective receipt (\cref{sec:engineering}). \Cref{tab:levels} sets the
programme, the machine, the specification and the engine side by side, and \cref{fig:arch} shows the engine whole: three rings of authority over an engineering
base, with the mathematical reasoning in the first two rings and the only judge in the third.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\textwidth} >{\raggedright\arraybackslash}p{.46\textwidth}
  >{\raggedright\arraybackslash}p{.27\textwidth}@{}}
\toprule
Level & What it is & Where it is stated\\
\midrule
The programme & the research system: the twelve theses, the method of the rising sea, the fifty-seven problems and
  the seven works & \cite{TGP2026,Overview2026,Theses2026,Problems2026}; \cref{sec:programme}\\
The machine & the Grothendieckian Machine, a verification-first operating system for mathematical worlds, over a
  topos-native reasoning kernel & \cite{GAIMUA2026,TNI2026}; \cref{sec:gai-machine,sec:gai-tni}\\
The specification & the machine made precise: \DspecReqs{} requirements, each with its source, its test and its
  status & \cite{Spec2026}; \cref{sec:gai-spec}\\
The engine & GAI-MUA Math 1.0, the machine built: Lean, Python, a kernel service and pinned proposers, set to work on
  the problems of the programme & this paper; \cref{sec:gai-engine}\\
\bottomrule
\end{tabular}
\caption{From the programme to the engine. The programme states what is to be done, the machine is the instrument
designed to do it, the specification makes the instrument precise, and the engine is the instrument built.}
\label{tab:levels}
\end{table}

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{figures/fig-arch.pdf}
\caption{The engine whole: the Grothendieckian Machine as built. Proposals rise from the outer ring; certificates and receipts pass inward to the kernel,
the only judge; the specification, the code and their receipts carry all three.}\label{fig:arch}
\end{figure}

\subsection{Creative reasoning, made checkable}\label{sec:intro-creative}
Creative reasoning has, in this architecture, a precise meaning. It is not the sampling of new text but the
construction, in answer to a certified obstruction, of something the input did not contain: a conjecture, a structure
found on the raw data of the obstruction, a primitive of a new language, a world in which the obstruction disappears;
and each construction is admitted by a checker that did not produce it. The engine organises this around four
mechanisms, each the realisation of one or more theses.
\begin{enumerate}[label=(\alph*)]
\item \emph{The topos-native kernel} (\cref{sec:kernel}) computes, in nine layers, the site, the sheaf on it, the
  descent problem and its solution, and, where descent fails, the obstruction as a certified class. A theorem of the
  kernel turns a non-trivial holonomy into a proof that no global object exists (\cref{thm:holonomy}).
\item \emph{Topos-MoE} (\cref{sec:moe}) routes proof experts by a coverage condition. An expert is the open sub-topos
  of a competence region; a family of experts is admitted only when its regions cover the goals of a proof sketch;
  the glued proof stands only when the kernel accepts it whole; agreement among the experts counts for nothing.
\item \emph{The rising-sea loop} (\cref{sec:discovery}) turns a certified obstruction into a conjecture, a proof, new
  structure, a new language and a new world, each admitted by the kernel; only a certified obstruction triggers
  generation (\cref{prop:diagnostic}), and a world is admitted only as a definitional extension of Lean
  (\cref{thm:admit}). The method calculus (\cref{sec:methods}) supplies proved methods, each a skeleton of roles with
  a soundness theorem, so that discovery with a method is the search for a certified stand-in of every role.
\item \emph{The self-reflective meta-layer} (\cref{sec:evolution}) reads the engine's own failures as obstructions of
  the same kind, ranks its next moves with a value model that orders and never decides, and writes repairs as code
  confined to an atom language behind a gate, under an evolution constitution in which no module judges what it
  produced.
\end{enumerate}
Language models are proposers throughout. They need not be large, because they need not be right: the coverage
condition decides which of them is asked, and the kernel decides what they return. This is why the engine runs on
one laptop GPU with \DgpuGB~GB of memory and open models of seven and eight billion parameters
(\cref{sec:eval-compute}).

\subsection{Contributions}\label{sec:intro-contrib}
The paper makes seven contributions; each is implemented, and each is stated with the theorem, the requirement of
the specification or the record that supports it.
\begin{enumerate}[label=(\arabic*)]
\item \emph{The engineering realisation of the Grothendieckian Machine} (\cref{part:system}). The machine at the
  centre of the Grothendieckian Programme becomes a specification of \DspecReqs{} requirements and an engine that
  implements \DspecImpl{} of them. The twelve theses of the programme become twelve principles, each carried by a
  mechanism and refutable by a preregistered test; the engine implements the clauses that \DthesesImpl{} of those
  tests decide (\cref{sec:programme}, \cref{app:theses}).
\item \emph{A verification-first constitution} (\cref{part:constitution}). Three rings, five planes of authority,
  status as a type, the chain of non-implications, seven immutable roots and governed abstention, with the properties
  that matter proved in Lean: composition never strengthens a status (\cref{prop:compose}), a non-root component
  cannot make its own output both authoritative and active (\cref{thm:nonself}), and each of the four hypotheses of
  that theorem is necessary.
\item \emph{A topos-native reasoning kernel} (\cref{sec:substrate,sec:kernel}). Finite sites, sheaves, descent and
  obstruction are decided in Lean and aligned with the sheaf condition of Mathlib (\cref{prop:align}); each of the
  nine layers has a Lean module that computes it exactly over the rationals, with the theorem that states what its
  verdict guarantees.
\item \emph{Topos-MoE and the universe and language systems} (\cref{sec:moe,sec:universe}). Experts are open
  sub-toposes of competence regions, admitted by the coverage condition alone; the kernel refuses, by theorem, a family
  admitted on its scores (\cref{prop:noscores}). Worlds, notation and descent are proposed by systems that can propose
  and cannot certify.
\item \emph{Recursive discovery and a calculus of proved methods} (\cref{sec:discovery,sec:methods}). Discovery is a
  checkable state machine driven by \DobsKinds{} kinds of certified obstruction; \DmclFamilies{} families of
  mathematical method are proved skeletons whose every role is shown necessary.
\item \emph{Self-evolution under a constitution} (\cref{sec:evolution}). The engine changes itself only by steps that
  a checker other than itself accepted; no composition of the evolution interface reaches a protected capability
  (\cref{thm:inert}).
\item \emph{Engineering on small compute} (\cref{part:engineering}). A specification of \DspecPages{} pages traced
  requirement by requirement to \DleanModules{} Lean modules and \DpyModules{} Python modules, \Dtests{} passing tests,
  \DmutAll{} killed mutants, \Dvectors{} shared test vectors and \Dgates{} software gates, built and run on one
  \Dgpu{}.
\end{enumerate}

\subsection{What the engine has done}\label{sec:intro-results}
The release records its results once, on the frozen code (\cref{sec:eval}). In a masked-rediscovery task taken from
the engine's own research frontier, \Dtargets{} theorems of its library are hidden together with everything after
them and proved again, with the proof cache off: the closers alone prove \DablEzeroProved{}, and each model expert
adds a second. A rerun of a preregistered research cycle agreed with its archive on all \DrerunCommon{} stages the
archive records.

The engine's research work is recorded with its provenance (\cref{sec:case}). In the build cycle of its campaign on
the standard conjectures, the provenance ledger attributes \DengineSteps{} steps to the engine: masked theorems
regenerated under the kernel's check, code repairs admitted through the gate, inferred programs grounded on
\DfamCount{} families of hypergeometric motives and agreeing on every held-out member, a latent ranker that solved as
many states as a learned one with fewer kernel calls, a square-class law checked on all \DfamCount{} families, and the
total Lie algebras of \DuoneRings{} cohomology rings computed from their ring data alone. Earlier in the same
campaign, the engine scanned \DscanData{} hypergeometric data and found, in rank five and Hodge type
\((1,1,1,1,1)\), the hardest type of the scan, two new worlds besides the one already known; the three share one
Levelt involution, and the walls predicted from their discriminants agree, prime by prime, with the exact Frobenius
data. These worlds are the setting of the fixed-point theorem of Alien Hodge Motives \cite{AHM2026}.

\subsection{Claims and their boundary}\label{sec:intro-claims}
Every proof the engine returns has been replayed by the Lean kernel using no axioms beyond \code{propext},
\code{Classical.choice} and \code{Quot.sound}, and every number in this paper is read from a record of the release
(\cref{app:reproduce}). The boundary of these claims is part of them.
\begin{itemize}
\item We report no comparison with other provers and no ranking. The masked-rediscovery task is not a standard
  benchmark; it measures the engine on its own research frontier. Results on the standard benchmarks miniF2F and
  PutnamBench \cite{MiniF2F2022,PutnamBench2024} are deferred to version 1.1.
\item Proofs taken from the cache are not counted as proved. Where the archived run of the task proved more than the
  release run, the difference is reported (\cref{sec:ablation}).
\item Of the \DspecReqs{} requirements of the specification, \DspecImpl{} are implemented in version 1.0; the
  others are listed by Part in \cref{app:trace}.
\item We do not prove the standard conjectures. The main theorem of Alien Hodge Motives rests on stated geometric
  hypotheses and concerns numerical classes; the paper has not been refereed. Only the steps that the provenance
  ledger records as the engine's are presented as the engine's.
\end{itemize}

\subsection{Organisation}\label{sec:intro-org}
\Cref{part:system} presents the programme and the machine: the research system and its twelve theses
(\cref{sec:programme}), and the Grothendieckian Machine, its specification and the engine that realises it
(\cref{sec:gaimua}). \Cref{part:constitution} states the constitution
(\cref{sec:constitution}), the evidence model (\cref{sec:evidence}) and the mathematical substrate
(\cref{sec:substrate}). \Cref{part:reasoning} presents the reasoning engine: the kernel (\cref{sec:kernel}), Topos-MoE
(\cref{sec:moe}) and the universe and language systems (\cref{sec:universe}). \Cref{part:discovery} presents recursive
discovery (\cref{sec:discovery}), the method calculus (\cref{sec:methods}) and self-evolution
(\cref{sec:evolution}). \Cref{part:engineering} presents formal verification (\cref{sec:verification}) and the
engineering (\cref{sec:engineering}). \Cref{part:evaluation} reports the evaluation (\cref{sec:eval}) and the case
study (\cref{sec:case}), relates the work to others (\cref{sec:related}) and states its boundaries
(\cref{sec:boundaries}). The appendices give the commands that reproduce every number, the traceability of the
specification by Part, the Lean declarations behind every anchored statement, the records of the release, and the
preregistered tests of the twelve principles.

\ENGpart{part:system}{The programme and the machine}{The Grothendieckian Programme, the research system in which the
engine stands; the Grothendieckian Machine at its centre; the specification that makes the machine precise; and the
engine that realises it.}
\section{The Grothendieckian Programme and its twelve theses}\label{sec:programme}

\subsection{The programme as a research system}\label{sec:prog-programme}
The Grothendieckian Programme \cite{TGP2026} is a research system: it states a mathematical programme, designs the
machine that is to carry it out, and names the research on which the machine is to be tested. Its subject is
recursive mathematical discovery in the age of machine reasoning: how a machine should take part in mathematics, not
by producing plausible text about it, but by doing work whose every step another party can check. The programme is
set out in the programme volume and in three short papers: an overview of the seven works \cite{Overview2026}, the
twelve theses \cite{Theses2026}, and fifty-seven open problems drawn from the works \cite{Problems2026}. The seven
works themselves are monographs of two kinds. Two design the machine: \emph{GAI-MUA: The Grothendieckian Machine}
\cite{GAIMUA2026}, in six volumes, designs the Grothendieckian Machine itself, and \emph{GM-Omega-Infinity:
Topos-Native Intelligence} \cite{TNI2026} designs the reasoning kernel over which it runs. Five are research works,
which supply the machine with research input and with the obstructions against which it is tested: on the Riemann
hypothesis \cite{ASD2026}, the conjecture of Birch and Swinnerton-Dyer \cite{FAG2026}, the Hodge conjecture
\cite{TAP2026}, the abc conjecture \cite{SPG2026} and the Langlands correspondence \cite{TAT2026}. The five leave
their principal conjectures open and say so in their own words; nothing in this paper raises their status.

Together the sealed editions of the seven works comprise thirty-four volumes, \DworksPages{} pages and
\DworksChapters{} chapters, carrying more than \DworksFormulas{} formulas, more than \DworksStatements{} numbered
statements, \DworksAlgorithms{} algorithms and \DworksFigures{} figures and plates \cite[p.~12]{TGP2026}. Within
this system the engine of this paper has a definite place. It is the engineering realisation of the Grothendieckian
Machine; the bridge between the machine as designed and the machine as built is the specification \cite{Spec2026}
(\cref{sec:gaimua}); and the five research works and the fifty-seven problems are the work the engine is built to do
(\cref{sec:prog-problems,sec:prog-research}).

\subsection{The rising sea as a method}\label{sec:prog-method}
The method the programme names is Grothendieck's. Faced with a hard problem, he did not attack it; he enlarged the
surrounding theory until the problem dissolved \cite{GrothendieckRS}. The programme reads this as an operation with
four movements, and the reading is the content of its tenth thesis: discovery proceeds by a cycle, ``propose, test
against what is known, abstract what survives, ask again'' \cite[Thesis~10]{Theses2026}. A proposal is a typed
enlargement of the ambient setting, offered in answer to a recorded obstruction. It is tested against what is already
established under a bounded plan. What survives is abstracted: the surviving content is separated from the
scaffolding that produced it and restated at the scope the evidence supports. And the residue, success or failure,
becomes the obstruction that opens the next turn.

What makes the method suitable for a machine is that every one of its movements has a checkable form. An obstruction
can be a certified class rather than a feeling that something is wrong. An enlargement can be a world specification
admitted by a kernel rather than an analogy. A test can be preregistered. An abstraction can be a primitive of a
language with a declared compression. What makes it dangerous for a machine is equally clear, and the first work
names it: the method ``becomes dangerous when `iterate until better' replaces a target, budget, stop rule, or
definition of improvement'' \cite[Vol.~III, p.~9492]{GAIMUA2026}. The architecture of the engine is, to a large
extent, the set of constraints that keep the first property and exclude the second.

\subsection{The twelve theses}\label{sec:prog-theses}
The programme states its position as twelve theses about how a machine should do mathematics \cite{Theses2026}. Each
thesis is given in five parts: the thesis in one sentence, an argument for it, the passages of the seven works on
which it rests, its relation to existing work, and an observation that would refute it. The specification converts
each into a normative principle, names the mechanism that carries it, and names the test that would show an
implementation violating it \cite[Chapter~2]{Spec2026}. \Cref{tab:theses} lists them with the place in this paper
where each mechanism is described, and \cref{fig:theses} shows them as the specification draws them.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-theses.pdf}
\caption{The twelve principles of the specification, one for each thesis of the programme; each is carried by a
mechanism and refutable by a preregistered test. Figure of the specification.}\label{fig:theses}
\end{figure}

{\small
\begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.55\textwidth} >{\raggedright\arraybackslash}p{.3\textwidth}@{}}
\caption{The twelve theses and the mechanisms that carry them.}\label{tab:theses}\\
\toprule
& Thesis & Mechanism in the engine\\
\midrule\endfirsthead
\toprule
& Thesis & Mechanism in the engine\\
\midrule\endhead
\bottomrule\endfoot
T1 & ``For a reasoning system, the unit of mathematical knowledge is a typed, verifiable world, not an isolated
  theorem'' \cite[Thesis~1]{Theses2026} & world specifications and preservation profiles (\cref{sec:evidence})\\
T2 & ``The epistemic status of a statement belongs to its type'' \cite[Thesis~2]{Theses2026} & the seven status codes
  and their composition (\cref{sec:const-status})\\
T3 & ``Mathematical reasoning needs a structured, non-vectorial latent space'' \cite[Thesis~3]{Theses2026} & the
  motivic substrate MUE and its finite proxies (\cref{sec:univ-mue})\\
T4 & ``Attention can be rebuilt as descent'' \cite[Thesis~4]{Theses2026} & the nine layers of the kernel
  (\cref{sec:kernel})\\
T5 & report where local information ``fails to glue, and abstain when independent overlap data are absent''
  \cite[Thesis~5]{Theses2026} & the obstruction head and governed abstention (\cref{sec:kernel-l5,sec:const-abstain})\\
T6 & ``Operational completion does not imply mathematical validity, which does not imply epistemic promotion, which
  does not imply publication'' \cite[Thesis~6]{Theses2026} & the four inputs of promotion
  (\cref{sec:const-chain})\\
T7 & ``Machines may propose; humans authorize publication'' \cite[Thesis~7]{Theses2026} & capability security and
  non-self-authorisation (\cref{sec:const-authority})\\
T8 & ``Hard problems are better approached by raising the surrounding theory than by direct attack''
  \cite[Thesis~8]{Theses2026} & the rising-sea loop (\cref{sec:disc-rsl})\\
T9 & ``A result is not complete until it states what it does not establish'' \cite[Thesis~9]{Theses2026} & the
  required field of every result artifact (\cref{sec:evidence})\\
T10 & ``propose, test against what is known, abstract what survives, ask again'' \cite[Thesis~10]{Theses2026} & the
  discovery cycle (\cref{sec:discovery})\\
T11 & ``A mathematical reasoning system must be able to create notation and language, not only use them''
  \cite[Thesis~11]{Theses2026} & the language forge (\cref{sec:univ-gmls})\\
T12 & ``A method should be judged by an open ledger of what it establishes, what it reduces to stated hypotheses,
  and what it leaves open'' \cite[Thesis~12]{Theses2026} & the campaign ledger with zeros printed
  (\cref{sec:eval})\\
\end{longtable}}

The theses fall into four groups. T1 to T4 fix what the system reasons over: worlds rather than sentences, status as
part of a type, a structured latent space rather than a vector space, and descent in place of attention. T5 to T8 fix
how it may conclude: by reporting failure as an object, by refusing to let one kind of success imply another, by
leaving publication to a human, and by enlarging the setting rather than forcing the statement. T9 to T11 fix what a
result must contain and how the system may grow: every result states what it does not establish, failure is carried
forward with its type, and the system creates notation as well as using it. T12 fixes how the whole is to be judged.

\subsection{From thesis to principle, mechanism and test}\label{sec:prog-tests}
A thesis is refutable by argument; a principle must be refutable by observation. For each of the twelve the
specification therefore records a preregistered test, \code{T-THE-001} to \code{T-THE-012}: a procedure fixed before
any result is known, whose outcome would show that the implementation does not honour the principle, with a decision
rule stated so that both outcomes are informative \cite[Chapter~2]{Spec2026}. Each test also names a mutation build,
a deliberately weakened implementation against which the test must fail; a test that passes against it provides no
evidence until it is replaced.

The tests judge an implementation. A second instrument judges the design. For each thesis the specification
registers a falsification study whose decision criterion is the refuting observation printed with the thesis,
adopted verbatim; a study's two arms differ in the one respect the thesis is about and are matched in every other
\cite[Chapter~100]{Spec2026}. The two instruments never substitute for one another: a conformance test that passes is
not evidence for a thesis, and a refuted thesis does not make a conforming implementation non-conforming.

Version 1.0 of the engine implements the clauses that \DthesesImpl{} of the twelve preregistered tests decide
(\cref{app:theses}). For the remaining four, principles \DthesesOpen{}, the engine carries the mechanism in the form
described in this paper, but the clause as the specification states it is not yet satisfied in full: attention
implemented throughout as transport along the restriction maps of a cellular sheaf, with the degeneration to a
trivial index structure reported (T4); a rising-sea event record carrying the probes, the recovery disposition and
the costs (T8); failed candidates carried forward as typed records to every later iteration (T10); and every notation
declaring its compression, its preservation and its irrecoverable content (T11). The falsification studies of the
design have not been run; their run, or independent review, by a party other than the author is a requirement of the
specification, and none of the results of this paper is offered as such a study.

\subsection{The fifty-seven problems}\label{sec:prog-problems}
The third programme paper draws from the seven works fifty-seven open problems \cite{Problems2026}: the points at
which the theses can be tested. Four rules select them. Each is stated in its source; none is a named conjecture; each
is open as far as a literature check could determine; and each carries a decision criterion stated so that a solution
can be checked by someone other than its author. Every problem belongs to exactly one thesis, and the specification
gives each a disposition with respect to the engine \cite[Chapter~100]{Spec2026}. A thesis whose problems are solved
in the direction it predicts gains support; a thesis whose problems are solved against it is to be revised or
withdrawn, with the record kept. Several of the engine's research campaigns (\cref{sec:case}) are opened from problems
of this list.

\subsection{The research works as input}\label{sec:prog-research}
The five research monographs enter the engine as input, not as authority \cite[Part~XI]{Spec2026}. Each takes a named
conjecture as its subject and records what one method establishes, what it reduces to stated hypotheses and what it
leaves open. From each, the engine consumes four declarations and nothing else: a world profile, which fixes the
ambient setting, its object classes, invariants and supported fragment; an obstruction map, which records where the
work's method stops; falsification tests decided in advance; and a computational architecture that names the finite
computations the work's framework licenses. The engine runs those computations, certifies what can be certified and
records each result at the status its source assigns. \Cref{sec:case} describes the five campaigns opened in this way,
and the campaign on Grothendieck's standard conjectures in which the engine has done its main research work.

\section{The Grothendieckian Machine, its specification and the engine}\label{sec:gaimua}

\subsection{The Grothendieckian Machine}\label{sec:gai-machine}
The Grothendieckian Machine is the machine at the centre of the programme. The first of the seven works, \emph{GAI-MUA:
The Grothendieckian Machine} \cite{GAIMUA2026}, designs it under the name GAI-MUA as a verification-first operating
system for mathematical worlds, a machine whose unit of work is a world. Its
third volume supplies the architecture: the planes of authority, the status discipline, the artifact and world model,
the universe system, the language system, the operational rising sea and the rules of governance. Its fourth volume
supplies one hundred and twenty-six algorithm contracts; its fifth the modular machine, its constitutional root, the
adapters, the runtime and the component bindings; its sixth the governed self-evolution of the machine; its first two
the mathematical substrate \cite[Chapter~1]{Spec2026}. \Cref{fig:architecture} is the plate of the programme volume
that shows the whole: the seven works as one honeycomb, with the machine at the centre, and below it the core of the
machine decomposed into its two great systems over the five planes of authority.

\begin{figure}[p]
\centering
\ENGplate{figures/fig-architecture.pdf}
\caption{The architecture of GAI-MUA. Above, the seven works, with the machine at the core and the meta-reasoning
kernel over it; below, the core decomposed into the universe and language systems over the five planes of authority.
Plate from the programme volume \cite{TGP2026}.}\label{fig:architecture}
\end{figure}

The two systems divide the work of proposal. The Grothendieck Mathematical Universe System, GMUS, proposes and
investigates mathematical worlds. Below its reasoning engine sits MUE, the Motivic Unification Engine, a structured,
non-vectorial latent space whose semantic floor is the Geometric and Cohomological Layer, GCL, with a bounded
factorization backend, MUF-H, above it. Its Topos Reasoning Engine, TRE, is a twin: TNCA authors candidate worlds in
answer to recorded pressure, and TNRA reasons inside admitted ones. A parallel research architecture, GRA, extracts
source-audited material from the literature. The Grothendieckian Mathematical Language System, GMLS, is the proposal
side for mathematical language: a language forge that mines motifs, forms a lexicon, compiles notation and grounds
it in worlds; a cognitive architecture, GCA, that fixes contexts and covers; a descent architecture, GDRA, that carries
local results through descent to a gluing certificate; and AURORA, an experimental boundary with deliberately small
authority. The two systems are coupled by a rising-sea cycle in which structure becomes language and language
becomes world; data may cycle between them, and authority may not (\cref{sec:universe}).

Under both lies the constitution of the machine, and its central rule is the one the plate prints at its foot. The
rule joining the five planes is ``a chain of non-implications: operational completion does not imply mathematical
validity, which does not imply epistemic promotion, which does not imply publication'' \cite[p.~16]{TGP2026}. The
planes exist ``to prevent a fluent, highly connected proposal system from becoming a truth authority merely because
its functions share one orchestration surface'' \cite[p.~16]{TGP2026}. \Cref{sec:constitution} states the
constitution as the engine implements it.

\subsection{Topos-native intelligence: the meta-reasoning kernel}\label{sec:gai-tni}
\emph{GM-Omega-Infinity: Topos-Native Intelligence} \cite{TNI2026} designs the reasoning kernel over which the machine
runs, and it begins from a diagnosis. A reasoning system without a notion of locality has four specific deficiencies,
and the work names each with its observable signature: ``Absence of locality is why a model cannot carry a scoped claim
(`true in the 2019 accounting standard, false in the 2023 one') without encoding the scope in surface text. Absence of
restriction is why context truncation is lossy in an uncontrolled way. Absence of covering is why retrieval is scored
by similarity rather than by sufficiency. Absence of descent is why contradictory evidence is silently averaged rather
than flagged as unglueable.'' \cite[p.~50]{TNI2026}

The remedy is to rebuild the substrate on the mathematics of locality itself: sites, sheaves and toposes
\cite{SGA4,MacLaneMoerdijk1992,Johnstone2002}. A context is an object of a site; evidence is a sheaf of local
information on it; a conclusion is a global section; and the subobject classifier, the object \(\Om\) through which
\(\Sub(X)\cong\Hom(X,\Om)\), supplies an internal logic in which a statement's truth value records on which part of
the evidence it holds. The kernel then has seven operations, shown in \cref{fig:kernel}: covering, assignment,
transport, gluing, obstruction, decision and change of base. The fourth of the programme's theses is the claim that
this substrate can do the work attention does in a transformer, and do more: where attention averages, descent glues
or certifies that it cannot \cite[Thesis~4]{Theses2026}. \Cref{sec:substrate,sec:kernel} specify the kernel as the
engine computes it, and \cref{fig:engine} shows its place in the engine, as the cell L0--L8 next to the Lean kernel.

\begin{figure}[t]
\centering
\ENGplate{figures/fig-kernel.pdf}
\caption{The kernel in seven operations: covering, assignment, transport, gluing, obstruction, decision and change of
base. Plate from the programme volume \cite{TGP2026}.}\label{fig:kernel}
\end{figure}

\subsection{The specification of the machine}\label{sec:gai-spec}
\emph{GAI-MUA: The Engineering Specification} \cite{Spec2026} is the bridge from the machine as designed to the
machine as built. It draws on all seven works, the two that design the machine and its kernel and the five that
supply its research input, and it is a condensation performed to a single criterion: what an engineer must know to build the core engine and to
determine whether what was built conforms. Everything that bears on that question is stated once, numbered, located in
its source and attached to a test; everything else, the development of the mathematics and the proofs the works give in
full, remains in the works, which the specification cites rather than reproduces. Its \DspecPages{} pages are
organised in \DspecParts{} Parts (\cref{fig:parts}): the constitution at the core; the substance of the system, from
the mathematical substrate to the language system, in the first ring; and verification, discovery, evolution, research
input, runtime and conformance in the second.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-parts.pdf}
\caption{The Parts of the specification as one honeycomb: the constitution at the core, the substance of the system
in the first ring, and verification, discovery, evolution, research input, runtime and conformance in the second.
Figure of the specification.}\label{fig:parts}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-engine.pdf}
\caption{The engine. The Lean kernel at the centre is the only judge; every cell round it proposes, computes or
certifies, and is checked.}\label{fig:engine}
\end{figure}

Three properties of the specification determine how the engine is built. The first is that nothing in it is asserted
on its own authority: every normative requirement carries a source locator naming a work, a volume, a section and a
printed page, every quotation is verbatim and verified against that page, and where the works disagree the
specification fixes one form in a register of canonical forms and says why, and where a work contains a slip it writes
the correct form and records the slip in a register of errata for the author of the works. The second is that the
boundary of what is claimed is printed as prominently as what is claimed: the specification specifies an engine for
doing mathematics under verification, not a proof of anything, and its claim boundary precedes the technical
material. The third is that the gap between specification and implementation is itself specified: every requirement
carries a profile, Core, Extended or Research, and its status in the reference implementation, and the traceability
matrix from which the status is generated is printed in full.

A requirement has a fixed form: an identifier such as \code{GM-TOP-136}, one normative sentence containing a key word
of BCP~14 in capitals, the source locators, the test that decides it, the profile and the status. The normative words
carry their normative sense only inside a requirement block, so that the set of obligations on an implementation is
exactly the set of requirement blocks and can be enumerated mechanically. Records, the typed objects that cross
interfaces, are defined field by field in a data dictionary of \DdictEntries{} entries, from which the engine's Lean
record types, \DrecordTypes{} structures in \DrecordModules{} modules, are generated (\cref{sec:engineering}).

\subsection{The engine: the machine built}\label{sec:gai-engine}
GAI-MUA Math is the engineering realisation of the Grothendieckian Machine: the reference implementation, version 1.0,
of the machine's specification. It is not a model and contains none of its own: it is a Lean library of \DleanModules{} modules, a Python package of \DpyModules{} modules, a kernel service
that runs the trusted ring as one Lean process, and a set of pinned open-weight models that serve as proposers.
\Cref{fig:engine} shows it in the arrangement that organises the rest of this paper: the Lean kernel at the centre is
the only judge, and round it sit the topos-native kernel (L0--L8), Topos-MoE, the rising-sea loop (RSL), the meta-layer
(M1--M3), the universe of worlds and the interfaces.

The correspondence between the architecture and the code is direct, and it is enforced rather than described. Every
implemented requirement names its implementing module, and every implementing module is bound to its requirements by
an attribute in Lean or a decorator in Python that the traceability tooling reads. \Cref{tab:map} gives the
correspondence at the level of the Parts; \cref{app:trace} gives the counts of requirements and implemented
requirements Part by Part.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\textwidth} >{\raggedright\arraybackslash}p{.52\textwidth} >{\raggedright\arraybackslash}p{.09\textwidth}@{}}
\toprule
Architecture (Part of the specification) & Realisation in the engine & Section\\
\midrule
The constitution (I) & status codes, authority structure, roots, gate: Lean \code{Core/Status}, \code{Core/Authority} &
  \ref{sec:constitution}\\
Mathematical substrate (II) & finite categories, sites, descent, \'etale algebras, complexes: \code{Core/Math} &
  \ref{sec:substrate}\\
Artifacts, worlds and evidence (III) & canonical bytes, envelopes, bindings, receipts: \code{Core/Bytes},
  \code{Core/Artifact} & \ref{sec:evidence}\\
The topos-native kernel (IV) & the nine layers: \code{Core/Kernel}; Topos-MoE: \code{Core/Licence}, Python
  \code{discover} & \ref{sec:kernel}, \ref{sec:moe}\\
GMUS and GMLS (V, VI) & \code{Core/Universe}, \code{Core/Language}, \code{Core/Gdra} & \ref{sec:universe}\\
Algorithm contracts (VII) & \code{Core/Contracts}, the kernel's judgments & \ref{sec:verification}\\
Formal verification (VIII) & the Lean bridge, fidelity, AURORA-K0: \code{Core/Formal} & \ref{sec:verification}\\
Recursive discovery (IX) & obstructions, worlds, rising sea: \code{Core/Discover}, \code{Core/Discovery}; Python
  \code{discover} & \ref{sec:discovery}\\
Self-evolution (X) & \code{Core/Evolution}; the meta-layer in Python \code{discover} & \ref{sec:evolution}\\
Research programmes (XI) & \code{Core/Campaigns}, \code{Core/Method}; Python \code{campaigns}, \code{method} &
  \ref{sec:methods}, \ref{sec:case}\\
Runtime and conformance (XII, XIII) & kernel service, store, CLI, MCP server, traceability, gates &
  \ref{sec:engineering}\\
\bottomrule
\end{tabular}
\caption{The architecture of the Grothendieckian Machine and its realisation in the engine, with the section of
this paper that describes each.}\label{tab:map}
\end{table}

The specification leaves an implementation free in its languages, its stores, its provers and its schedulers, and
binds it only by the constitution (\cref{sec:constitution}). The engine fixes those freedoms in one way, and each
choice follows from the design of the machine. The trusted ring is the kernel of Lean~4 with Mathlib, so that the
judge of every verdict is the small kernel of a proof assistant in wide use \cite{deMouraUllrich2021,Mathlib2020},
and the kernel service runs it as one Lean process that the other components call. The certified ring is a set of
Lean modules whose verdicts carry soundness theorems. The proposing ring is the Python package and the model servers,
and it holds no signing capability. The records that cross the thin waist are generated as Lean structures from the
data dictionary, so that the record types and the dictionary cannot drift apart; the status of every requirement
is generated from the traceability matrix, so that the specification and the engine cannot disagree about what is
implemented; and the proposers are pinned by digest, so that a run can be repeated with the models that made it.

The engine therefore stands to the machine as a compiler stands to the definition of its language: it is checked
against the specification clause by clause, and where it does not satisfy a clause the specification says so beside
the clause. What makes it more than a faithful implementation of a design is that it does mathematics: the machine
was designed to take part in the research of the programme, and the engine does. The rest of the
paper shows how: the constitution that keeps its proposals honest (\cref{part:constitution}), the reasoning engine
that locates obstructions and routes experts (\cref{part:reasoning}), the discovery loop and the methods it applies
(\cref{part:discovery}), the engineering that makes every claim reproducible (\cref{part:engineering}), and what the
engine did on its own research frontier (\cref{part:evaluation}).

\ENGpart{part:constitution}{The constitution and the substrate}{What no part of the engine may do, what every
artifact carries, and the mathematics the engine may use, together with the exact sense in which it may use it.}
\section{The constitution}\label{sec:constitution}

The constitution is the set of rules that every later part of the engine presupposes and that no later part may relax.
They are constitutional in a precise sense: an implementation may choose its languages, its data stores, its provers
and its schedulers freely, but it may not choose these \cite[Part~I]{Spec2026}. The first work states why such rules
must be fixed first, and fixed negatively: ``A verification-first mathematical machine cannot be constituted merely by
listing what its modules are able to do. Its constitution must state which actions remain impossible even when every
proposal system, scheduler, and evaluator agrees that those actions would be useful. This negative part is decisive''
\cite[Vol.~V, p.~11912]{GAIMUA2026}. Each rule below is stated with the Lean theorem that makes it a property of the
engine rather than a convention of its authors.

\subsection{Three rings}\label{sec:const-rings}
\begin{definition}[The rings]\label{def:rings}
Every component of the engine belongs to exactly one of three rings, and the assignment is enforced by capability
(requirement \code{GM-KER-004}).
\begin{enumerate}[label=(\roman*)]
\item The \emph{trusted ring} decides and signs. It contains the proof kernel, which judges mathematical truth, and
  the governance kernel, which owns the status codes, the capabilities and signatures, the content-addressed ledger
  and replay. It is small, specified completely, and proposes nothing.
\item The \emph{certified ring} produces results with certificates. It contains the exact finite checkers: sites,
  sheaves, \v{C}ech complexes and descent; finite \'etale algebras; bounded complexes; certified numerics. Every
  output carries evidence that an independent checker or the kernel can replay, and the ring cannot promote its own
  results.
\item The \emph{proposing ring} is untrusted by construction. World authorship, conjecture generation,
  counterexample search, lemma invention, the language forge and the model experts live here. Its outputs are
  candidates; it holds no signing capability and cannot write a status (\code{GM-KER-005}).
\end{enumerate}
\end{definition}

One small part decides; every other part proposes, and every proposal is checked. In the engine the certified ring is a
set of Lean modules: sites, sheaves and descent; finite \'etale algebras; bounded complexes; finite Nori diagrams; and
the record checkers. The partition is the engineering form of the de Bruijn criterion \cite{BarendregtWiedijk2005}: the part that must be
trusted is made small enough to be audited, and everything else is arranged so that its errors are detectable. In
GAI-MUA Math the proof kernel is the kernel of Lean~4 \cite{deMouraUllrich2021} with Mathlib \cite{Mathlib2020}, at
toolchain \mbox{\texttt{\DleanToolchain}} and Mathlib revision \texttt{\Dmathlib}. A proof is accepted when the kernel
replays it and its axiom closure lies within \code{propext}, \code{Classical.choice} and \code{Quot.sound}; no other
component can accept one. Five roles refine the rings, each fixed by what it may do and what it may not: proposal,
scoped computation, evidence governance, external authority and the evolution contract. An act is permitted exactly
when the role's table permits it.

\begin{proposition}[Roles by capability]\label{prop:roles}
For every role and every act, the engine permits the act exactly when the role's table permits it. The proposing role
may not seal, certify, sign, promote, publish, retract, roll back or change a status. Heuristic output is admitted only
as a candidate at status \(\st{R}\) or \(\st{C}\).
\end{proposition}
\lean{GaiMua.Structure.act_ok_iff, GaiMua.Structure.proposal_prohibitions, GaiMua.Evidence.admitHeuristic_ok}

\subsection{Five planes of authority}\label{sec:const-planes}
The rings say who may decide; the planes say what kind of thing is decided. The system divides into five planes, and
the division is not a decomposition into services: it is a partition of authority, ``not five services but five
domains of authority'' in the words of the programme volume \cite[p.~16]{TGP2026}. Plane~A owns mathematical
meaning: typed statements, worlds, assumptions, structures and variance, and the scope within which each is asserted;
target fidelity is decided here. Plane~B contains everything that generates candidates: retrieval, statistical
generation, analogy, search, motif mining, conjecture generation, world proposal, cover proposal and language
formation; it is untrusted by design, and the language models of the engine live in it. Plane~C contains exact or
certificate-bearing procedures in declared fragments, whose outputs a party who does not trust the producer can replay.
Plane~D owns the evidence, the provenance and the epistemic status of every artifact, and it is the only writer of
status. Plane~E schedules work, enforces capabilities and budgets and records telemetry; it is where the system runs,
not where anything is concluded.

A perfect proposer would still be confined to Plane~B, because the architecture's guarantee is that no proposal becomes
authoritative without an independent act in another plane. An optional language-model proposer is admissible precisely
because it changes nothing about what the system can conclude. The crossings between planes are typed, and the two that
matter most are proved.

\begin{proposition}[Crossings]\label{prop:crossing}
A crossing into Plane~D is admitted only with Plane~C evidence and a Plane~A judgment, and a crossing out of Plane~E
broadens nothing. No observability, consensus, confidence, novelty, utility, vote, score or debate signal grounds
authority.
\end{proposition}
\lean{GaiMua.Structure.crossing_none, GaiMua.Structure.signals_carry_no_authority}

\subsection{Epistemic status as a type}\label{sec:const-status}
The programme's second thesis is that ``The epistemic status of a statement belongs to its type''
\cite[Thesis~2]{Theses2026}. Every governed claim carries one of seven status codes (\cref{tab:status},
\cref{fig:status}), and the code is part of its type, not an annotation on it. The codes are a tagged union, not a ladder
of belief: no numeric confidence is attached to any of them (\code{GM-STS-002}), and \(\st{R}\) is not a weaker
\(\st{E}\). The consequence an implementation must internalise is that identical text can be several different
assertions: the same sentence may occur as an established source statement, a project definition, a conjectural
generalisation, a disputed interpretation or an unresolved formalisation obligation, and a store that deduplicates on
text has destroyed the distinction \cite[Chapter~4]{Spec2026}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{.86\textwidth}@{}}
\toprule
Code & Meaning\\
\midrule
\(\st{E}\) & An established theorem or definition, with an exact source locator, complete hypotheses and a stated
  scope.\\
\(\st{S}\) & A source-grounded synthesis or interpretation, not itself asserted as a theorem.\\
\(\st{D}\) & A project-native definition, schema, component or interface.\\
\(\st{R}\) & A falsifiable research construction whose correctness, generality or empirical value remains open.\\
\(\st{C}\) & A mathematically stated conjecture.\\
\(\st{O}\) & A proof, implementation, coherence, source, security, evaluation or integration obligation.\\
\(\st{Q}\) & A disputed or unsettled claim, kept visible and quarantined from the established dependency closure.\\
\bottomrule
\end{tabular}
\caption{The seven status codes.}\label{tab:status}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-status.pdf}
\caption{The seven constructors of epistemic status: disjoint, a tagged union and not a ladder. Figure of the
specification.}\label{fig:status}
\end{figure}

What is ordered is admissibility as a premise. Write \(a\le b\) when a conclusion at \(a\) is admissible from a
premise at \(b\): \(\st{E}\) may stand wherever any code may, every code is admissible from itself, \(\st{Q}\) is
admissible from every code, and the five codes \(\st{S},\st{D},\st{R},\st{C},\st{O}\) are pairwise incomparable. The
meet of two codes is the code itself when they are equal, the other code when one of them is \(\st{E}\), and
\(\st{Q}\) otherwise; the status of a conclusion drawn from premises \(p_1,\dots,p_n\) is
\(\compose(p_1,\dots,p_n)=p_1\wedge\dots\wedge p_n\), with \(\compose()=\st{E}\).

\begin{proposition}[Composition never strengthens]\label{prop:compose}
For every list of premises \(ps\):
\begin{enumerate}[label=(\alph*)]
\item \(\compose(ps)\le p\) for every \(p\) in \(ps\);
\item \(\compose(ps)=\st{E}\) if and only if every premise is \(\st{E}\);
\item if \(\st{Q}\) is among the premises, then \(\compose(ps)=\st{Q}\).
\end{enumerate}
\end{proposition}
\lean{GaiMua.Status.compose_le, GaiMua.Status.compose_eq_E_iff, GaiMua.Status.compose_of_Q_mem}

\begin{proof}
By induction on the list, from the three properties of the meet: it lies below both arguments, it is \(\st{E}\)
exactly when both arguments are, and a \(\st{Q}\) argument absorbs. The Lean proofs decide the finite cases.
\end{proof}

A status changes only through the migration gate, and the gate computes the bound of a transition from the closure of
admitted dependencies, never from the requester. Adding evidence does not by itself change a status; only an applied
grant does.

\begin{proposition}[The gate]\label{prop:gate}
If the gate grants a request with bound \(b\), then \(b\) is the bound of the request's dependency closure, the target
status is admissible from \(b\), and the target is admissible from the status of every dependency in the closure. A
transition to \(\st{E}\) is granted only on a verified signature by a human principal over the subject's digest. Adding
a validated evidence edge does not by itself change the artifact's status.
\end{proposition}
\lean{GaiMua.Gate.gate_granted_bound, GaiMua.Gate.gate_granted_E_authorised, GaiMua.Gate.evidence_edge_preserves_status}

\begin{proof}
The decision procedure computes the bound from the closure and refuses unless the target is admissible from it; the
last clause of the first sentence follows from \cref{prop:compose}(a) applied to the closure. The second sentence is a
condition the procedure checks before any transition to \(\st{E}\); the third holds because the status after a list
of events is a function of the applied grants alone.
\end{proof}

\subsection{The chain of non-implications}\label{sec:const-chain}
Between a computation that has finished and a result that may be published there are three gaps, and the architecture
is organised around refusing to cross any of them automatically: ``operational completion does not imply mathematical
validity, which does not imply epistemic promotion, which does not imply publication'' \cite[p.~16]{TGP2026}. The chain
could be read as a workflow with four stages. It is not: a workflow's later stages are reached by completing the
earlier ones, and that is exactly what the chain denies. A job that ran without error within budget has shown that it
terminated; a proof term the kernel accepts has shown that it proves the stated proposition; neither has shown that the
proposition is the mathematics it purports to be, and neither has decided that the evidence suffices.

A promotion to \(\st{E}\) therefore requires four inputs, produced independently of one another and of the artifact's
producer (\cref{fig:nonimpl}): kernel replay with an axiom audit, in which the proof object is checked again by a pinned
kernel and the axioms used are compared with the approved policy; target fidelity, in which the formal statement is
checked to mean the mathematics it names; a status transition through the migration gate; and an explicit human
authorisation, a signature over the artifact digest. Each closes a failure the others leave open. Remove the axiom
audit and a proof may rest on an axiom that trivialises it; remove target fidelity and the system is a machine for
proving statements that look like the ones that matter; remove the human authorisation and the system publishes on its
own authority, which the seventh thesis forbids \cite[Chapter~5]{Spec2026}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-nonimpl.pdf}
\caption{The chain of non-implications, and the four independent inputs a promotion to \(\st{E}\) requires. Figure of
the specification.}\label{fig:nonimpl}
\end{figure}

Independence is not a process identifier. A second invocation of the same code with a different flag is not an
independent review; independence requires separation of executable version, mutable state, credentials, execution
domain and responsibility, attested by a party that is neither of the two.

\begin{proposition}[Independence]\label{prop:independence}
If the engine accepts an independence record for a producer, a checker and an attestor, then the three are pairwise
distinct and every dimension of separation is recorded and separated. Process identity alone is refused. A receipt is
issued only after the fidelity check, which precedes the proof candidate.
\end{proposition}
\lean{GaiMua.Structure.independence_ok, GaiMua.Structure.process_identity_insufficient, GaiMua.Identity.receipt_needs_fidelity}

\subsection{Seven roots and no self-authorisation}\label{sec:const-authority}
The constitutional boundary contains exactly seven roots that are immutable within a signed epoch and change only
through an externally authorised successor epoch (\cref{fig:roots}): the proof-kernel root, which replays proof objects
against a declared environment and an approved axiom policy; the target-fidelity root, which seals statements,
hypotheses, binders, quantifiers, conclusions and scope; the provenance root; the capability-and-policy root; the
signing root; the promotion authority; and the rollback controller. Each has a narrow function, and no two exercise the
same judgment.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-roots.pdf}
\caption{The seven constitutional roots, each with a narrow function; none exercises another's judgment. Figure of the
specification.}\label{fig:roots}
\end{figure}

\begin{proposition}[The roots]\label{prop:roots}
There are exactly seven roots, with distinct ordinals, identifiers, roles and judgments, and if two roots may exercise
the same judgment they are the same root.
\end{proposition}
\lean{GaiMua.Structure.seven_roots, GaiMua.Structure.root_narrow}

The rule that the roots protect is stated once in the first work, and everything else follows from it: ``No
candidate-producing module, learned evaluator, module-local controller, or global orchestrator may be the
authoritative prover, certifier, signer, promoter, or rollback authority for an artifact or version in whose
production, selection, or activation it has a material role.'' \cite[Vol.~VI, p.~13086]{GAIMUA2026} Selection is
included deliberately: a component that chooses which of a hundred candidates to submit has exercised judgment over the
outcome as surely as one that generated it. Five closures would let a component complete a cycle of authority over its
own output (\cref{fig:closures}), and the engine refuses each by name.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-closures.pdf}
\caption{The five prohibited closures; each would let a component complete a cycle of authority over its own output.
Figure of the specification.}\label{fig:closures}
\end{figure}

\begin{proposition}[No self-certification]\label{prop:closures}
Each of the fifteen acts in which a producer, a selector or an activator would prove, certify, sign, promote or roll
back what it produced, selected or activated is refused; and each of the five closures (produce and prove, produce and
certify, select and promote, activate and attest, fail and absolve) is refused with a failure code that names it.
\end{proposition}
\lean{GaiMua.Structure.fifteen_refused, GaiMua.Structure.five_closures_refused}

The deepest form of the rule is the proposition of the first work on non-self-authorisation
\cite[Vol.~V, Proposition~1.3]{GAIMUA2026}, formalised as a transition system over artifacts with its four hypotheses
explicit.

\begin{theorem}[Non-self-authorisation]\label{thm:nonself}
Suppose that capabilities cannot be forged; that no module is granted the signing or the promotion capability; that the
signing root and the validators accept only canonical envelopes; and that promotion requires a canonical receipt from a
validator whose version differs from the producer's. Then in every reachable state, every active artifact was signed by
a root over its canonical hash, promoted by a root, and supported by a canonical receipt from an independent validator.
In particular, a non-root module cannot make its own output both authoritative and active.
\end{theorem}
\lean{GaiMua.Prop13.non_self_authorisation}

\begin{proof}
An invariant on reachable states, proved by induction over transitions: a signature is by a root over the canonical
hash, a promotion is by a root and follows a signature and an independent receipt, and an activation follows a
promotion. Each transition preserves the invariant under the four hypotheses, and an active artifact satisfies the
conclusion by the invariant.
\end{proof}

\begin{remark}\label{rem:necessary}
None of the four hypotheses is decorative: for each, the Lean development exhibits a configuration that keeps the other
three and reaches a state violating the conclusion. They are the four failure cases of the source: a worker writing to
the status store, an evaluator sharing keys with its candidate, a signature detached from the hash, and a promotion
accepting the producer's own assertion. In the simpler model in which modules only produce artifacts and root
principals sign and activate them, every reachable artifact's signer and activator differ from its producer.
\end{remark}
\lean{GaiMua.Prop13.necessary_H1, GaiMua.Prop13.necessary_H2, GaiMua.Prop13.necessary_H3, GaiMua.Prop13.necessary_H4, GaiMua.Authority.no_self_authorization}

\subsection{Governed abstention and typed failure}\label{sec:const-abstain}
A system that records only its successes becomes unsafe in a specific way: missing outputs acquire flattering
interpretations, so that a timeout becomes no counterexample and a crashed evaluator becomes no regression
\cite[Chapter~8]{Spec2026}. The architecture's response is to make failure a type rather than an absence. The outcome of
a bounded task is one of six, mutually exclusive and exhaustive: success, counterexample, refusal, unknown, timeout and
internal failure. The distinctions among the last four carry the information: \emph{unknown} says the search was
complete within its bound and found nothing; \emph{timeout} says the bound was reached; \emph{refusal} says the task was
never admissible; \emph{internal failure} says the result carries no information about the mathematics at all.
Abstention is a decision the system takes and records, with the evidence that was missing and the scope within which
it holds, and it is a published outcome.

\begin{proposition}[Six terminals, every class counted]\label{prop:terminals}
The six outcomes are distinct, and silence is not one of them. An act grounded in a failure, incident, uncertainty or
abstention artifact is never permitted. The published ledger has one entry for every outcome class of the design, zero
counts included.
\end{proposition}
\lean{GaiMua.Evidence.six_terminals_distinct, GaiMua.Evidence.inert_authorises_nothing, GaiMua.Evidence.ledger_lists_every_class}

The ledger of the twelfth thesis is this proposition in operation: a campaign in which one outcome class does not occur
publishes that class with a count of zero, so that what was not found is as visible as what was.

\section{Worlds, artifacts and evidence}\label{sec:evidence}

The evidence model is the thin waist of the engine. Every component, in every ring and every plane, communicates
through the records defined here, and no component is permitted a private channel around them
\cite[Part~III]{Spec2026}. Its order is from bytes upward: canonical encodings, because identity in a content-addressed
system is identity of bytes; the envelope that carries every artifact and the binding that ties it to the epoch it was
made under; the world, the maps between worlds and the assumptions within which a world is used; receipts when a thing
succeeds and certificates when it fails; and the registries that hold them.

\subsection{Canonical bytes, envelopes and bindings}\label{sec:ev-bytes}
Two artifacts are the same artifact when their canonical encodings agree, and the canonical encoding is therefore a
constitutional object rather than a serialisation convenience. The engine keeps the two encodings of the source works
in the roles they give them: the canonical byte profile NCB-1, which encodes typed values (integers, rationals, sets,
maps, records, sums) so that distinct values never collide and the same value never has two encodings, gives value
identity at the waist; the JSON Canonicalization Scheme of RFC~8785 \cite{RFC8785} gives digests for JSON records.
Every digest is a \mbox{SHA-256} frame under a named domain, so that a payload identity can never be confused with an envelope
identity or a binding digest.

Everything that crosses an interface is an artifact, and every artifact travels in an envelope. Two identities appear
because they change independently: the payload identity is the content address of the content; the envelope identity
is the address of this presentation of it. The same payload may be enveloped twice, by two producers or at two epochs,
and the two envelopes are distinct artifacts carrying identical content. A constitutional binding asserts that an
artifact was produced under a named epoch, by a system whose seven roots resolved to seven named values. It is not a
signature and not evidence of correctness; it fixes the constitutional context, so that a later reader can determine
which kernel checked a proof, which policy admitted a transition and which fidelity root sealed a statement.

\begin{proposition}[Identity is recomputed, never trusted]\label{prop:identity}
An accepted envelope carries exactly the payload and record identities recomputed from its contents. An accepted
binding's stored digest is the digest recomputed from its epoch and its seven entries under the domain of its class: no
binding is accepted on a stored digest alone. A sealed artifact moves only to a terminal state; it is never changed in
place.
\end{proposition}
\lean{GaiMua.Identity.envelope_ok, GaiMua.Identity.binding_ok, GaiMua.Identity.sealed_only_terminal}

\subsection{Worlds, maps and preservation profiles}\label{sec:ev-worlds}
A world is the object against which every query is compiled and every result is stored \cite[Chapter~22]{Spec2026}.
Its record fixes what the world admits and assumes: its invariant families and admissible relations, so that the
transformations a world admits are exactly the relations its record names by signature; its assumptions, under which
every statement in it is taken; and its supported fragment, the boundary within which the world supports computation,
so that a query beyond it is unsupported, not false. The first thesis is this record: the content of a theorem depends
on an ambient category, a base, a class of admitted objects and morphisms, a logic, a universe discipline and a set of
invariants, and a system that stores sentences and retrieves them by similarity has discarded exactly the data that
determines what the sentences mean.

A map between worlds is typed and directed. It names its source and target, the kind of relation it is and its
direction, and the engine holds no symmetric relation between worlds: an equivalence is a pair of maps with the
composites exhibited, not a primitive. Every transport travels along a map and carries a preservation profile, which
records item by item what is preserved, what is lost and what is unknown; a transport without a profile is rejected.
The archetype is the passage from a ring to its spectrum: the underlying topological space of \(\operatorname{Spec}A\)
forgets nilpotents, and a representation that stores only the space has lost the scheme
\cite[Chapter~11]{Spec2026}.

A task is compiled against an assumption closure, and the closure is transitive: it contains the hypotheses the task
names, the hypotheses those depend on, and the hypotheses of every world and map the task traverses. Scope and bound
travel together, because neither is meaningful alone: a scope without a bound is a claim about an unbounded region
made by a bounded computation.

\begin{proposition}[Scope is never widened]\label{prop:scope}
A conclusion drawn from a certificate never has a wider scope than the certificate covers. An acceptance against a
pinned source snapshot ends when the snapshot moves.
\end{proposition}
\lean{GaiMua.World.conclude_ok, GaiMua.Provenance.acceptance_scoped}

\subsection{Receipts, certificates and licences}\label{sec:ev-receipts}
A receipt records that a named kernel, in a named environment, accepted a named proof object against a named target.
Every field of it is a hash or an identity, and that is the design: a third party can obtain the bytes of the target,
the proof, the environment and the kernel and repeat the check, which is the independence the constitution requires.
The axiom closure is recorded separately from the proof, because the axioms used are not recoverable from the proof
object without the environment; recording them is what makes the axiom audit possible without re-elaborating the
proof. A failure certificate records, with the same exactness, what was attempted and why it did not succeed.

Above receipts sits a licence system \cite[Chapter~37]{Spec2026}. Most of what an engine is tempted to say about its
results is a move from one statement to a stronger one: from a finite check to a general claim, from agreement among
experts to a proof, from a score to a cover. Each such move is a rule of the licence table, which either prohibits it
outright or admits it only on receipts for every hypothesis it needs. The engine's table has \DlicenceRules{} rules,
each a Lean theorem, and its \DrecordChecks{} record checkers state field by field what an accepted record carries.

\begin{proposition}[Discharge by receipt]\label{prop:licence}
A move is admitted only when it is not a prohibition and every hypothesis it needs has, among the receipts supplied, a
receipt that passes its binding and its evidence check. A prohibition is refused whatever receipts are supplied. An
authority receipt passes only on a signature that verifies under a pinned key.
\end{proposition}
\lean{GaiMua.Licence.grantReceipts_ok, GaiMua.Licence.never_refused_receipts, GaiMua.Licence.authority_needs_signature}

\subsection{Registries, versions and dependency closure}\label{sec:ev-registries}
A registry is not a mutable table but a sequence of manifests, each naming its entries, its predecessor and its root
digest, so that the state of the registry at any epoch is an addressable object; a manifest may be issued with
conflicts outstanding, and records them rather than resolving them silently. Dependencies form a graph, and the graph
is checked: an accepted topological order proves that it has no cycle, and an accepted cycle witness is a cycle. When
an artifact is invalidated, staleness propagates monotonically through the recorded closure, and a result is current,
stale or quarantined at every epoch, never silently invalid.

\begin{proposition}[Staleness is closed]\label{prop:stale}
An accepted stale set contains every artifact that depends, through any chain, on an invalidated one; an accepted order
proves the dependency graph acyclic; and a result's state at an epoch is current, stale or quarantined, never
invalid.
\end{proposition}
\lean{GaiMua.Graph.stale_closed, GaiMua.Graph.acyclic_of_order, GaiMua.Graph.result_never_invalid}

\subsection{What every result carries}\label{sec:ev-negative}
The ninth thesis asks that ``A result is not complete until it states what it does not establish''
\cite[Thesis~9]{Theses2026}. Every result artifact of the engine has a required field for this statement, and an
artifact submitted with the field empty is rejected. The rule is less a matter of modesty than of interface: a
consumer of a result needs to know where its licence ends, and the only reliable place to say so is the result itself.
The first work gives the reason in the language of operations: ``A low error rate does not show that outputs are
correct. A frequent theorem does not become true. A quiet dashboard does not establish that no incident occurred. A
severe infrastructure incident does not refute the mathematical proposition carried by a damaged run''
\cite[Vol.~V, p.~12876]{GAIMUA2026}.

\section{The mathematical substrate and its effective fragments}\label{sec:substrate}

The substrate is the mathematics the engine may use, and, with equal weight, the exact sense in which it may use it
\cite[Part~II]{Spec2026}. Each area is treated twice: once for the precise hypotheses under which its statements hold,
and once for the fragment of it that a machine can compute. The two must not be confused. A system may know the
statement of a theorem about derived categories and have no procedure that decides anything about them; it may compute
reliably in a finite proxy and have no licence to speak about the object the proxy approximates. The first work states
the obligation that follows: an algorithmic treatment of a theory must state which of its structures are represented,
which operations are effective, which equalities are decidable, and which conclusions remain external proof
obligations \cite[Chapter~9]{Spec2026}.

\subsection{Effective fragments}\label{sec:sub-fragments}
The specification sorts every area into four grades of effectivity. At the first, the area is exact and finite: exact
arithmetic, a decidable equality, and a certificate that an independent checker or the proof kernel can replay. At the
second, the fragment is specified completely, with its contract, but version 1.0 does not implement it. At the third,
the area is given type signatures and obligation generators but no evaluation: the engine records what an invocation
would require rather than producing a value. At the fourth, the area appears only programmatically, as the research
setting of a campaign. The grade of an area fixes what the engine may do with it, and its naming rule prevents a
computation at a lower grade from being reported under the name of the theory above it.

Finite categories are the first instance. The categorical discipline of the engine is conditional on fixed context:
once an ambient category, its composition law, a universe policy and the permitted probes have been fixed, properties
such as initiality, products, pullbacks, monomorphisms and representability can be stated and checked through
morphisms alone, by quantifying over maps rather than inspecting a hidden carrier \cite[Chapter~10]{Spec2026}. The
engine decides them on finite presentations, and the decisions are aligned with Mathlib's category theory.

\begin{proposition}[Finite categories]\label{prop:category}
A finite presentation that the engine accepts is total, unital and associative, with typed arrows, and in the category
of Mathlib it defines, the identity of an object and the composite of two arrows are those the presentation declares. A
square the engine judges a pullback commutes, and each cone over its cospan has exactly one mediating arrow.
\end{proposition}
\lean{GaiMua.Category.validate_sound, GaiMua.Category.Align.id_eq, GaiMua.Category.Align.comp_eq, GaiMua.Category.isPullback_sound}

\subsection{Finite sites and sheaves}\label{sec:sub-sites}
\begin{definition}[Finite site]\label{def:site}
A \emph{finite site} is a finite poset \(P\), regarded as a thin category in which every pair of objects has a meet,
together with, for every object \(u\), a list of covering sieves on \(u\), each stored by generators
\(g_1,\dots,g_k\le u\). The table of coverings is required to satisfy maximality (the maximal sieve covers),
stability (the pullback of a covering sieve along \(v\le u\), computed by meets, covers \(v\)) and local character.
\end{definition}
\lean{GaiMua.Site.validateSieves_sound}

No arbitrary category or arbitrary Grothendieck topology stands behind this interface: the kernel validates the
poset, the three axioms of the coverings, and a presheaf's identity and composition laws, and refuses with an
exhibited counterexample, such as the pullback that fails to cover, when one of them fails. A \emph{presheaf} \(X\) on
\(P\) assigns a finite set of sections \(X(u)\) to every object and a restriction map \(X(u)\to X(v)\) to every
\(v\le u\). A family of sections on the members of a covering sieve is \emph{matching} if its members agree on
pairwise meets, and an \emph{amalgamation} is a section on \(u\) that restricts to each of them.

\begin{proposition}[The sheaf verdict]\label{prop:sheaf}
If the kernel's verdict on a presheaf \(X\) over a finite site is \emph{sheaf}, then for every object \(u\), every
covering sieve on \(u\) and every matching family of sections on its members, the family has exactly one
amalgamation. For the empty covering sieve the only family is the empty one, so there is exactly one global section.
\end{proposition}
\lean{GaiMua.Site.sheafVerdict_sound}

The kernel's verdict is a computation over finite tables; Mathlib has its own sheaf condition, stated for presieves
in an arbitrary category. The two are related by a theorem, so that a verdict of the kernel is a statement in the
language of Mathlib.

\begin{proposition}[Alignment with Mathlib]\label{prop:align}
Let \(X\) be a presheaf on a finite site \(S\) that the kernel validates, and suppose the kernel's verdict by the
sieve criterion is \emph{sheaf}. Then for every object \(u\) and every covering sieve on \(u\), with generators
\(g\), the presheaf of Mathlib associated with \(X\) satisfies \code{Presieve.IsSheafFor} for the sieve generated by
\(g\).
\end{proposition}
\lean{GaiMua.Site.Align.isSheafFor_of_verdict, GaiMua.FiniteCover.decidableIsSheafFor}

\begin{proof}
The sieve criterion enumerates exactly the matching families of Mathlib's definition on the finite sieve, and
amalgamations correspond; the theorem translates one into the other. That the sheaf condition on a finite cover is
decidable is the second anchored declaration.
\end{proof}

\subsection{Descent, coherence and obstruction}\label{sec:sub-descent}
The kernel keeps apart three questions that informal reasoning tends to merge: whether a descent datum is well
formed, whether it is coherent, and whether it is effective. Effectivity is decided, never derived from coherence.

\begin{definition}[Finite descent datum]\label{def:descent}
A \emph{finite descent datum} \(D\) consists of charts \(i\), the overlaps and triple overlaps of the cover's nerve,
a one-dimensional rational vector space on each chart, and on each overlap \(\{i,j\}\) a comparison
\(\varphi_{ij}\in\Q^\times\). Its \emph{formation} holds when every overlap has a non-zero comparison and every
triple overlap has its three overlaps; it is \emph{coherent} when the defect
\(\varphi_{ik}^{-1}\varphi_{jk}\varphi_{ij}\) is \(1\) on every triple overlap; a \emph{global object} is a family
\(\mu\) of non-zero rationals on the charts with \(\varphi_{ij}\mu_i=\mu_j\) on every overlap. The \emph{holonomy}
of \(D\) along a closed walk \(v_0,v_1,\dots,v_n=v_0\) in the nerve is the product of the comparisons along it.
\end{definition}

\begin{theorem}[Holonomy obstructs]\label{thm:holonomy}
Let \(D\) be a finite descent datum whose comparisons are non-zero. If the holonomy of \(D\) along some closed walk
in its nerve is defined and differs from \(1\), then \(D\) has no global object.
\end{theorem}
\lean{GaiMua.Descent.holonomy_obstructs}

\begin{proof}
If \(\mu\) is a global object, transport along each edge multiplies \(\mu\) by the comparison, so along a closed walk
\(\mu_{v_0}\) is multiplied by the holonomy and returns to itself; since \(\mu_{v_0}\neq0\), the holonomy is \(1\).
\end{proof}

The theorem is what makes an obstruction a proof rather than a report. When the kernel decides that a well-formed
datum is not effective, it returns a closed walk and its holonomy as the certificate, and the conclusion that no
global object exists is a theorem, not an inference from a failed search.

\begin{corollary}[A refusal is a certificate]\label{cor:noteffective}
If a finite descent datum is well formed and the kernel's effectivity decision returns \emph{not effective}, with a
walk and a value, then the datum has no global object. If it returns \emph{effective}, with a family \(\mu\), then
\(\mu\) is a global object.
\end{corollary}
\lean{GaiMua.Descent.notEffective_no_global, GaiMua.Descent.effective_sound, GaiMua.Descent.coherence_sound}

\begin{example}[The M\"obius datum]\label{ex:mobius}
Three charts on a circle, with comparisons whose product round the circle is \(-1\), form a datum that is well
formed and coherent but not effective: its holonomy is \(-1\), of order two, and its square is effective. The kernel
decides all seven facts, and the example is a regression test of the distinction between coherence and
effectivity.
\end{example}
\lean{GaiMua.Descent.mobius_controls}

The degree-one class that a non-trivial holonomy represents lies in the first cohomology of the nerve with
coefficients in \(\GL_1(\Q)\); the kernel records it with the comparisons as its representative and its support on
the overlaps of the walk, so that later stages can act on the place where the obstruction lives.

\Cref{fig:sites} shows the sheaf test as the specification draws it: a site with its covering families, a presheaf of
finite sets or finite modules, the two decidable tests, and a verdict that is either \emph{sheaf} or the failing
descent datum, never a bare boolean. Sheafification is a separate matter: on a finite site the engine constructs it by
the plus construction applied twice, and outside the finite fragment the universal property is returned as an
obligation.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-sites.pdf}
\caption{The sheaf condition on a finite site: a presheaf either glues or returns the failing descent datum. Figure of
the specification.}\label{fig:sites}
\end{figure}

\subsection{\'Etale algebras, complexes and the six operations}\label{sec:sub-etale}
Finite \'etale covers are the one substantial part of Grothendieck's machinery that is fully effective: the objects
are finite, the equivalences decidable, and the fundamental group appears as an explicit profinite limit of finite
quotients \cite[Chapter~14]{Spec2026}. Bounded complexes are computed in a coefficient world in which kernels, images,
quotients and ranks are interpreted, and a change of coefficients is a change of world. The six operations
\(f^*, Rf_*, Rf_!, f^!, \otimes^{\mathbf L}, R\mathcal{H}om\) organise an enormous amount of modern geometry, and the
engine implements none of them. This is a decision about what can be claimed, not an omission: what the engine holds is
a licence system, which sorts every statement about the operations into those whose hypotheses are recorded and whose
source theorem is bound, those that are merely obligations, and those that are refused \cite[Chapter~16]{Spec2026}.

\begin{proposition}[Exact fragments]\label{prop:exact}
An algebra the engine accepts as finite \'etale is commutative, associative and unital, and its trace pairing has the
checked inverse. A bounded complex it accepts satisfies \(d_{k+1}\circ d_k=0\) in every degree. An identity it emits for
the six operations has both sides in one category. In characteristic \(p\), if \(x^p=x\), \(y^p=y\) and \(t^p=-t\),
then \((x+yt)^p=x-yt\): Frobenius exchanges the two roots of \(x^2-d\).
\end{proposition}
\lean{GaiMua.Galois.checkEtale_sound, GaiMua.Homological.validate_sound, GaiMua.SixFunctor.identity_same_category, GaiMua.Bridge.frob_quadratic, GaiMua.Galois.extension_exchanges}

\subsection{Motives and bounded proxies}\label{sec:sub-motives}
A motive, in any of the senses in which the word is used, is not an object the engine constructs. What it constructs is
a finite diagram of explicitly presented data, a finite Nori diagram, together with realisation functors into
categories it can compute in. That object is exactly computable and entirely legitimate, and it is not a motive
\cite[Chapter~17]{Spec2026}. The same holds for almost mathematics, perfectoid and prismatic geometry, condensed
mathematics and anabelian reconstruction: each has a small exactly computable part, each has a theory above it, and
each has a name that would carry the first into the second. The engine treats them alike: an explicit finite proxy at
the lowest grade, the theory itself at a higher one, and a label that travels with every result derived from a proxy.
The anabelian boundary is given a firewall in addition, because a reconstruction there could otherwise be reported as a
theorem it does not prove.

\begin{proposition}[Proxy labels propagate]\label{prop:proxy}
The proxy label a result inherits is at least as restrictive as the label of every antecedent.
\end{proposition}
\lean{GaiMua.Proxy.propagate_dominates}

\ENGpart{part:reasoning}{The reasoning engine}{The topos-native kernel in nine layers, the routing of proof experts
by a coverage condition, and the universe and language systems that propose worlds and notation.}
\section{The topos-native kernel}\label{sec:kernel}

The reasoning kernel is one kernel, and its layers are the units from which every part of the engine reasons. It
computes over evidence atoms, covers and cellular sheaves without reference to mathematical worlds; the universe
system's localisation, gluing, descent and transport are its operations applied to mathematical content
\cite[Part~IV]{Spec2026}. Its theory is that of the second work \cite{TNI2026}. What this section adds is the form in
which the engine computes it: each of the nine layers is a Lean module that computes the layer exactly over the
rationals, and each verdict a layer returns is stated by a theorem of what it guarantees.

\subsection{The tower of nine layers}\label{sec:kernel-tower}
The kernel is a tower of nine layers (\cref{fig:layers}), and each constructs an object the next consumes. The
dependency is visible in the types: one layer precedes another when the object it constructs appears in the type of
the other's input. The order is therefore forced on a sub-poset and free elsewhere, so that an implementation may
evaluate the free part in parallel and may not reorder the forced part. The layers are not a pipeline of peers but a
tower over a base: the context site of the lowest layer is the base over which every other layer's object lives. In one
phrase each, as \cref{fig:layers} labels them: L0, atoms, contexts, covers and the nerve; L1, a cellular sheaf on the
nerve; L2, transport along the restriction maps; L3, the activation as a modality; L4, local sections made to agree on
overlaps; L5, a class no vertex assignment reproduces; L6, truth as a sieve; L7, transport round the cycles of the
nerve; and L8, what happens when the site changes.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-layers.pdf}
\caption{The nine layers of the kernel. Each layer constructs an object the next consumes; the computing layers are in
cyan, the heads that certify in gold, and the layers that compare sites in blue.}\label{fig:layers}
\end{figure}

Two disciplines run through the tower. Every module carries a degeneration condition: a specialisation in which it
reduces to its counterpart in a standard architecture, so that the construction is a strict extension rather than a
replacement, and the degeneration is detectable. And a result is stored under its structure-carrying data, the site,
the cover, the nerve, the restriction maps and the coefficient system, never under its values: two results with the
same values and different structures are different results.

\begin{proposition}[The order of the tower]\label{prop:tower}
An evaluation order is accepted only when it lists the nine layers once and respects every forced pair: if the output
of one layer appears in the input type of another, the first precedes the second. Two results whose structures differ
are stored as two entries.
\end{proposition}
\lean{GaiMua.Kernel.Tower.checkOrder_sound, GaiMua.Kernel.Tower.insert_distinct}

\subsection{L0: the context site}\label{sec:kernel-l0}
The lowest layer turns evidence into a site. Evidence arrives as atoms; atoms carry provenance; and the contexts of
reasoning are built from them rather than from spans of text. The construction is well defined for any input: for an
arbitrary binary relation on atoms, such as the raw output of an entailment classifier, the transitive closure
descends to a partial order on the quotient by mutual reachability, so that nothing is assumed about the classifier's
quality \cite[Chapter~29]{Spec2026}. The contexts are the down-sets of that poset; they form a frame, and the frame is
what makes the internal logic of L6 available.

A cover of a target context is a family of contexts whose union is the target. Selecting a cover is where retrieval
happens, and the engine keeps apart two notions that are easily confused: a minimal sufficient cover, which covers and
of which no proper subfamily covers, and the output of a greedy routine, which maximises coverage relative to a budget
and is reported as exactly that.

\begin{proposition}[Sites and covers]\label{prop:l0}
A site built by the context layer is certified: its coverage satisfies the three axioms of a finite site
(\cref{def:site}). A family granted the status of minimal sufficient cover covers the target, and no proper subfamily
of it does. The greedy routine never grants that status: its result is named a relative maximum coverage, with the
minimality undetermined.
\end{proposition}
\lean{GaiMua.Context.buildSite_certified, GaiMua.Context.msc_sound, GaiMua.Context.selectGreedy_not_msc}

\subsection{L1 and L2: sheaf embedding and descent attention}\label{sec:kernel-l1}
Layer L1 is where value-carrying data enters the kernel. Over the nerve of the cover that L0 selected it places a
cellular sheaf in the sense of \cite{HansenGhrist2019}: a finite-dimensional inner-product space at each vertex, a
smaller one at each edge, and a linear restriction map from a vertex stalk to the stalk of each incident edge. The
section channel is an element of \(C^0=\bigoplus_i\mathcal F(U_i)\), and the coboundary on an edge \(e\) oriented from
\(i\) to \(j\) is \((\delta x)_e=\rho_{j\to e}x_j-\rho_{i\to e}x_i\). Layer L2 is attention rebuilt as descent: a section
at one vertex is transported to another along the restriction maps of the shared edge, by \(P_{j\to i}=\rho_i^\top
\rho_j\). Where a transformer mixes values by learned weights over all positions, descent attention moves information
only along the restrictions of the sheaf, and a restriction that is the identity everywhere is the detectable
degeneration to the standard case.

\begin{proposition}[Functoriality and transport]\label{prop:l1}
The restriction along a concatenated path is the composite of the restrictions along its pieces, so that the presheaf
identity holds identically. The transport from \(j\) to \(i\) is the composite of its factors: for all \(x,y\),
\(\langle P_{j\to i}x, y\rangle=\langle\rho_i y,\rho_j x\rangle\).
\end{proposition}
\lean{GaiMua.Sheaf.restrictPath_append, GaiMua.Sheaf.transport_adjoint}

\subsection{L3 and L4: nucleus activation and the descent solver}\label{sec:kernel-l3}
The two layers occupy the positions that a transformer block gives to its pointwise non-linearity and to nothing at
all. L3 is the non-linearity, read as an operator on the frame of activations: a nucleus that closes a stalk onto a
sublocale, so that passing through the activation acquires a logical reading rather than a numerical one. On the frame
of extended reals with coordinatewise meets and joins, the closed nucleus at a threshold \(\theta\) is
\(x\mapsto\max(x,\theta)\) coordinatewise. L4 has no counterpart in a standard architecture: it is the step at which
locally computed sections are made to agree on overlaps, and its absence is the structural reason a transformer can emit
a fluent average of two incompatible readings with no internal signal that it has done so \cite[Chapter~31]{Spec2026}.
The descent solver minimises \(\lVert y-b\rVert^2+\tau\lVert\delta y\rVert^2\) over sections \(y\), for a declared step
size \(\tau\ge0\).

\begin{proposition}[The nucleus and the solver]\label{prop:l3}
\begin{enumerate}[label=(\alph*)]
\item The closed nucleus is idempotent, and the schedule composes: applying the threshold \(s\) and then \(t\) is the
  closed nucleus at \(s\vee t\). Stride-one pooling, by contrast, is not idempotent; the engine carries the
  counterexample.
\item A checked solution \(x\) of the descent problem minimises the objective, and the excess of every other \(y\) is
  exactly \(\lVert y-x\rVert^2+\tau\lVert\delta(y-x)\rVert^2\). At step size zero the solver is the identity.
\item A refused candidate is inert: if every row \(r\) of a candidate satisfies \(\delta r=0\), the candidate vanishes on
  every vector \(\delta^\top y\) of the essential subspace.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Nucleus.close_idem, GaiMua.Nucleus.close_comp, GaiMua.Nucleus.pool_not_idempotent, GaiMua.Glue.glue_minimises, GaiMua.Glue.glue_zero, GaiMua.Glue.inert_sound}

\subsection{L5: the obstruction head}\label{sec:kernel-l5}
Layer L5 is a structural read-out, and its claim runs in one direction only. It certifies that a declared, independently
supplied edge datum is not representable as a vertex coboundary, and it certifies nothing else: not that the sheaf has
no global section, and not that an answer is false. The source states the direction without qualification: ``a
non-vanishing obstruction certifies incoherence, while a vanishing obstruction certifies nothing at all''
\cite[p.~726]{TNI2026}. The object L5 computes is the \v{C}ech complex of the cover, and its certificate is a least-squares
decomposition of the edge datum \(b\) into a coboundary part and a residual \(h\).

\begin{theorem}[The head reports only what it has checked]\label{thm:head}
Let \(N\) be the nerve of a cover, \(b\) an edge datum and \(c\) a certificate that the head's checks accept. Then the
squared norm of the residual \(h\) of \(c\) is at most \(\lVert\delta_0y-b'\rVert^2\) for every vertex assignment \(y\),
where \(b'\) is the cocycle part of \(b\); and if \(h\neq0\), no vertex assignment \(y\) satisfies \(\delta_0y=b'\). For
a relative datum, a checked dual certificate excludes every extension of the given section to a global one.
\end{theorem}
\lean{GaiMua.Obstruction.head_sound, GaiMua.Relative.relative_obstruction_sound}

The fifth thesis asks the system to report where local information fails to glue and to abstain when independent
overlap data are absent \cite[Thesis~5]{Theses2026}. L5 is the first half; the second is the rule that a head which
cannot obtain independent evidence about an overlap abstains rather than inventing a value for it, and records the
abstention (\cref{sec:const-abstain}).

\subsection{L6: the internal logic head}\label{sec:kernel-l6}
L6 evaluates statements in the internal language of the sheaf topos over the context site, and returns not a boolean
but an element of the subobject classifier: a sieve, which records not only whether a proposition holds but on which
part of the evidence it holds. At each context the truth values are the closed sieves, which form a complete Heyting
algebra under inclusion. A proposition of the geometric fragment, built from atom-level probes by meets and joins, is
evaluated to its support sieve, and a stage forces the proposition exactly when it belongs to the support, never when
the support is merely non-empty. Implication, negation and the universal quantifier are refused unless a flag admits
them, and are then marked as local to the site. Excluded middle holds only where the topos is Boolean, which on the
context site happens exactly when the atom poset is an antichain, and the head reports it.

\begin{proposition}[Forcing]\label{prop:l6}
A stage forces a proposition exactly when it is a member of the proposition's support sieve, and it forces a
conjunction exactly when it forces both conjuncts. The logic head is reported deletable exactly when the classifier is
Boolean; a trivial shape of the site is not enough.
\end{proposition}
\lean{GaiMua.Logic.forces_iff_mem, GaiMua.Logic.forces_conj, GaiMua.Logic.deletable_iff_boolean}

\subsection{L7 and L8: holonomy and change of base}\label{sec:kernel-l7}
The last two layers carry the strongest and the weakest claims of the architecture. L7 computes the group generated by
transporting a vector round the cycles of the nerve. A gap theorem of the source makes the natural complexity measure of
that group a binary certificate rather than a score: it is either exactly zero or bounded below by a constant that
depends only on the stalk dimension \cite[Chapter~34]{Spec2026}. L8 specifies what happens when the site itself
changes, and the source predicts an asymmetry between the transport of facts and the transport of refusals along a
morphism of sites; a failure of the Beck--Chevalley condition on a square of site maps is itself a certified obstruction
(\cref{prop:actions}(b)).

\begin{proposition}[Holonomy certificates]\label{prop:l7}
A verdict that the holonomy group is virtually abelian carries a finite set of matrices that contains the identity and
the generators and is closed under products: the generated group is that finite group. A certified grading rests on a
nilpotent that the engine has checked.
\end{proposition}
\lean{GaiMua.Holonomy.closure_witness_sound, GaiMua.Holonomy.grading_nilpotent}

The holonomy of \cref{sec:sub-descent} is the one-dimensional case of L7: for a descent datum with rational comparisons,
the holonomy round a closed walk is a single number, and \cref{thm:holonomy} makes a value other than \(1\) a proof that
no global object exists.

\subsection{Learning under the obligation to glue}\label{sec:kernel-dgspo}
The specification also states how the layers are to be trained, and its starting point is an identity proved in the
library. For the \(n\) rewards \(r\) of one group of rollouts, the group-relative advantage used by policy-gradient
methods is a quantity on the nerve of the group.

\begin{proposition}[Advantage as a Laplacian]\label{prop:advantage}
For \(r\colon\{1,\dots,n\}\to\Q\), the group-relative advantage at \(i\) equals \(\tfrac1n\) times the Laplacian of the
complete graph on the group applied to \(r\), at \(i\).
\end{proposition}
\lean{GaiMua.advantage_eq_laplacian}

The identity reads a training signal as a degree-zero cochain on the nerve of the rollouts, which the descent layers can
constrain; the specification builds on it an objective that rewards gluing, and the licence table refuses the
overstatements of what such an objective guarantees, among them that it reduces exactly to the published rule it
extends and that any training result stands behind it. Version 1.0 trains no layer of the kernel; it
computes every layer exactly, and the small rankers of the meta-layer (\cref{sec:evolution}) are its only learned
components.

\section{Topos-MoE}\label{sec:moe}
A proof of a hard statement is rarely written in one piece. A model that writes whole proofs leaves goals open;
a step prover closes local goals but cannot plan; the closing tactics of Lean finish what is routine. Topos-MoE
routes such experts by the structure of what remains to be proved, and its decisions are those of the topos of
presheaves on that structure.

The idea is the one the second work names for the selection of evidence: retrieval should be scored by
sufficiency, not by similarity \cite[p.~50]{TNI2026}. In a mixture of experts a router scores the experts
and a gate mixes their outputs \cite{Jacobs1991,Shazeer2017,Fedus2022}; agreement among experts is
evidence of a kind. Topos-MoE replaces the score by a coverage condition and the mixture by gluing, and both
replacements are decided by the kernel \cite[Chapter~35]{Spec2026}.

\subsection{The routing site and the experts}\label{sec:moe-site}
\begin{definition}[The routing site]\label{def:routing}
The \emph{routing site} is the finite poset of goal classes ordered by difficulty: \(0\), \emph{closable}, a goal
that a closing tactic or a decision procedure finishes; \(1\), \emph{local}, a goal of a proof sketch, solved on its
own tactic state; \(2\), \emph{statement}, a whole statement; with \(0\le1\le2\). The class of a goal is decided by
trying: a goal that a closer finishes is of class \(0\).
\end{definition}

\begin{definition}[Competence region]\label{def:region}
A \emph{competence region} is a down-closed set of classes, that is, a subterminal object of the presheaf topos
\(\Psh(P)\) on the routing site \(P\). An expert's identifier is not a region; a set of classes that is not
down-closed is not one either.
\end{definition}

\begin{proposition}[Regions are subterminal]\label{prop:region}
If the kernel accepts a region, its classes are objects of the routing site, and with every class it contains every
smaller class.
\end{proposition}
\lean{GaiMua.Subtopos.region_sound, GaiMua.Subtopos.checkRegion}

\begin{definition}[Expert]\label{def:expert}
The \emph{expert} of a region \(R\) is the open sub-topos \(\Psh(R)\hookrightarrow\Psh(P)\), presheaves on the
region, with its essential adjoint triple \(j_!\dashv j^*\dashv j_*\): extension by the empty set off the region,
restriction to the region, and the right Kan extension along the inclusion. A closed sub-topos, which carries no
left extension, is refused when it claims one.
\end{definition}

\begin{proposition}[An open realisation records its triple]\label{prop:triple}
If the kernel realises an expert as the open sub-topos of an accepted region, the record it returns carries the left
extension, the inverse image and the direct image.
\end{proposition}
\lean{GaiMua.Subtopos.open_records_triple, GaiMua.Subtopos.realiseExpert}

Down-closed sets of a finite poset are the open sets of its Alexandrov topology, and the subterminal objects of
\(\Psh(P)\) are exactly these. A family of experts is therefore a family of opens, and the natural question to ask
of it is the question asked of an open cover: whether its union contains what has to be covered.

\begin{definition}[Sketch, sieve and admission]\label{def:admission}
A \emph{sketch} of a statement is a proof with goals left open; the classes of its open goals form its \emph{sieve}.
A family \(F\) of experts with regions \(R_e\) is \emph{admitted} for the sketch when every class of the sieve lies
in \(\bigcup_{e\in F}R_e\). The router selects, for every class present, the cheapest routed expert whose region
contains it; if some class lies in no routed region, the run stops and returns the uncovered classes as its
obstruction.
\end{definition}

The admission is the coverage condition alone; no score enters it. A family is never admitted because the router
scores its members highly, and the kernel refuses such a move by theorem.

\begin{proposition}[Scores are not a cover]\label{prop:noscores}
The kernel refuses a routed family offered for admission on its router scores alone, whatever obligations are
discharged; the failure code is \code{F-MOE-SCORES-AS-COVER}.
\end{proposition}
\lean{GaiMua.Licence.Table.r_MOE_007_scores_as_cover_refused}

\begin{construction}[Gluing]\label{con:gluing}
Each goal of the sieve is solved by the expert selected for its class, and the solutions are composed into the sketch
as \code{have} steps. The \emph{gluing condition} is the kernel's check of the assembled proof: the glued proof
stands only when the kernel accepts it whole. Agreement among experts counts for nothing.
\end{construction}

Each run leaves two records, and both are submitted to the kernel's record judgment. The record
\code{RoutedFamily} states the selection, the sufficiency predicate, the costs, the links by which outputs are
combined and the router's input; the record \code{ExpertGluingRecord} states the nerve of the solved goals, the
combine link, the glued output with the kernel's verdict, and the status of the gluing class.

\begin{proposition}[The records]\label{prop:records}
A \code{RoutedFamily} or \code{ExpertGluingRecord} that the kernel accepts carries every required field in its
required form. The kernel refuses a glued output presented as independent of the combine link that produced it, and
refuses a verdict of \emph{no edges} reported as agreement between experts.
\end{proposition}
\lean{GaiMua.Licence.Records.s_RoutedFamily_sound, GaiMua.Licence.Records.s_ExpertGluingRecord_sound, GaiMua.Licence.Table.r_MOE_016_glued_without_link_refused, GaiMua.Licence.Table.r_MOE_018_no_edges_as_agreement_refused}

\begin{principle}[Acceptance]\label{pri:accept}
In the implementation, a proof is accepted in one place only: where the kernel's check of the assembled proof returns
success (requirement \code{GM-MAT-003}). What the experts report about the proof, and whether they agree, is not
consulted.
\end{principle}

With one expert and nothing to glue, the construction degenerates to a sequential pipeline, and the gluing record
says so: its class status is \emph{no edges}, which by \cref{prop:records} is never reported as agreement.

\subsection{Why a coverage condition}\label{sec:moe-why}
The construction is the kernel's own mathematics applied to the engine's own work. The goals of a sketch are local
pieces of one proof; their classes form a sieve on the routing site; a family of experts is a family of opens of the
Alexandrov topology; and the admission question, whether the union of the chosen regions contains the sieve, is the
covering question of a site. Each expert solves its goals on its own tactic state, which is a local section; the
composition of the solutions into the sketch is the gluing; and the kernel's check of the assembled proof is the
condition that the local sections define a global one. When that check fails the run does not return a mixture of
partial proofs, any more than descent returns an average of incompatible sections: it returns the obstruction, the
classes that no admitted region reaches or the goals whose solutions did not glue.

Three consequences follow, and each is a property a scored mixture does not have. First, the decision to admit a family
is decidable from the regions alone, before any expert runs, so that a run that cannot succeed is refused at once and
says why. Second, the admission is monotone in the regions: enlarging a region can admit a family that was refused, and
can never refuse one that was admitted. Third, the correctness of the result does not depend on the experts at all.
An expert can be replaced, quantised, retrained or wrong, and the guarantee is unchanged: a proof the engine returns is
one the kernel accepted whole.

\subsection{Proposers inside the loop}\label{sec:moe-proposers}
This is the place of the language models in the engine. They are proposers in Plane~B: they write proofs, choose tactics
and write code, and nothing they write is believed. What makes them useful is the structure round them. The routing
site tells each model which goals are its to solve; the kernel's messages are returned to the model that wrote a failing
step, so that it repairs its own proof against the checker; the sketch a model leaves open becomes the sieve the other
experts are asked to cover; and the meta-layer records each model's failures as obstructions of the engine
(\cref{sec:evolution}). A model of seven or eight billion parameters, run on a laptop, is a sufficient proposer under
this discipline, because the discipline, not the model, carries the guarantee. The specification states the general form:
an optional language-model proposer is admissible precisely because it changes nothing about what the system can
conclude \cite[Chapter~3]{Spec2026}.

\subsection{The experts of version 1.0}\label{sec:moe-experts}
Of the \DexpertsDeclared{} experts declared, \DexpertsRouted{} are routed; the kernel admits every routed region,
and realises every routed expert as an open sub-topos, before any goal reaches it, and a refusal stops the run
(\code{GM-MAT-001}). \Cref{fig:moe} shows them.
\begin{itemize}
\item \(\Ex0\), the closers, region \(\{0\}\): the closing tactics and decision procedures of Lean and Mathlib.
\item \(\Ex3\), the step search, region \(\{0,1\}\): BFS-Prover-V2-7B \cite{BFSProverV2} proposing tactics,
  followed by Lean's own library search and closers in a best-first search.
\item \(\Ex2\), the whole-proof expert, region \(\{0,1,2\}\): Goedel-Prover-V2-8B \cite{GoedelProverV2} writing
  whole proofs, repaired step by step and corrected from the kernel's messages; what stays open is its sketch.
\item \(\Ex1\), premise retrieval; \(\Ex4\), code generation for the meta-layer; \(\Ex5\), an optional external
  proposer: declared, not routed. \(\Ex1\) is the kernel's premise index and proves nothing; \(\Ex4\) writes the
  atoms of \cref{sec:meta}; \(\Ex5\) is off unless both a campaign manifest and a switch on the host enable it.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-moe.pdf}
\caption{Topos-MoE. Experts are open sub-toposes of competence regions; a family is admitted by the coverage
condition alone.}\label{fig:moe}
\end{figure}

\subsection{One run, as recorded}\label{sec:moe-run}
\Cref{fig:run} follows one statement through Topos-MoE, as the engine recorded it in the release. The statement is
\[
\forall n\in\N,\qquad \Bigl(\sum_{i=0}^{n} i\Bigr)\cdot 2 = n(n+1),
\]
given to the engine in Lean syntax with the namespace \code{Finset} open. First the declarations: every region and
every expert judged by the kernel, in \DsmokeDeclSec{} seconds. No closer finishes the statement, so the run passes
to the whole-proof expert, which wrote a whole proof, repaired against the kernel, in \DsmokeExpertSec{} seconds. The
family is \(\{\Ex2\}\), its sufficiency predicate holds, and the assembled proof checked whole by the kernel is
accepted. The two records, \code{RoutedFamily} and \code{ExpertGluingRecord}, judged by the kernel, are both
accepted; the gluing record reports no edges, and the solved goal names the expert that solved it. The proof the
kernel accepted is described, with its digest, in \cref{app:rec-proof}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-run.pdf}
\caption{One run of Topos-MoE, as recorded. Every verdict on the way is the kernel's.}\label{fig:run}
\end{figure}

\section{The universe and language systems}\label{sec:universe}

The kernel computes over evidence without knowing what the evidence is about. The universe and language systems supply
the mathematical content: the worlds the engine reasons in, and the notation in which it states what it finds. Both are
proposal systems. They are the largest untrusted components of the architecture, and almost everything in them produces
candidates rather than conclusions \cite[Parts~V and VI]{Spec2026}; what the engine guarantees about them is the set of
refusals that keep their candidates from being read as conclusions.

\subsection{GMUS and the structured latent space}\label{sec:univ-mue}
The Grothendieck Mathematical Universe System proposes and investigates mathematical worlds. At its base is MUE, the
Motivic Unification Engine: in the programme volume's phrase, ``a structured, non-vectorial latent space''
\cite[p.~17]{TGP2026}, the realisation of the third thesis \cite[Thesis~3]{Theses2026}. The specification makes
non-vectorial a definition with ten conditions: the sorts of MUE are typed by worlds; its operations are partial and
world-indexed; equality, isomorphism, equivalence, homotopy and comparison are disjoint relations; transport requires a
typed map and a preservation profile; local records may exist without a global amalgamation; uncertainty is represented
structurally and not by one scalar; and there is no global addition or scalar multiplication on the space
\cite[Chapter~39]{Spec2026}. Its rule is that it does not infer mathematical identity from proximity in an embedding,
agreement of labels, retrieval frequency or model confidence.

Below MUE sits GCL, the Geometric and Cohomological Layer, whose purpose is to be checkable rather than expressive: every
value the substrate holds is reducible to a floor-level presentation, a finitely presented algebra, a finite diagram of
modules, an explicit matrix, a finite set with its maps, and a construction that cannot be so reduced does not enter.
Above it, MUF-H, a bounded factorization backend, answers universal-property constraint systems only within a pinned
context: a finite subject, a coefficient profile, a competitor class, an identity strength and a resource bound.

\begin{proposition}[Bounded universality]\label{prop:mue}
\begin{enumerate}[label=(\alph*)]
\item A comparison judged compatible is exact equality of the two values on a common carrier.
\item An admitted factorization request has all five of its fields pinned and its subject on the floor. An accepted
  result is not universal, is scoped to its competitor class, has a ceiling its method supports, and a success has as many
  witnesses as the class has competitors. A counterexample is a competitor cone without exactly one mediating arrow.
\item Every refusal of a floor query is one of three kinds, each with its own code; an extension of the floor leaves
  every registered epoch's kinds unchanged.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Cocycle.typedCompare_sound, GaiMua.Universe.Factorization.checkRequest_sound, GaiMua.Universe.Factorization.checkResult_sound, GaiMua.Universe.Factorization.searchLimit_outcomes, GaiMua.Universe.Floor.ask_kinds, GaiMua.Universe.Floor.extend_sound}

The most informative output of the substrate is a comparison. A finite Nori diagram realised in several ways, by point
counts and zeta data, by \(\ell\)-adic data, by Hodge-type numerical data, produces a realisation prism
(\cref{fig:mue}). Agreement of the realisations across a computed range is evidence about that range and nothing more;
an incompatibility is an exact result, and the negative outcome is the informative one.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-mue.pdf}
\caption{A finite Nori diagram and its realisation prism; realisations that disagree are recorded as a
non-equivalence. Figure of the specification.}\label{fig:mue}
\end{figure}

\begin{proposition}[The prism]\label{prop:prism}
A comparison of two realisations of a finite diagram judged compatible commutes exactly on every checked face.
\end{proposition}
\lean{GaiMua.Motive.compatible_faces}

\subsection{TRE: the twin engine}\label{sec:univ-tre}
The Topos Reasoning Engine receives a world-scoped task, determines which registered worlds and bounded services may
take part, and coordinates two halves that cannot do each other's work (\cref{fig:tre}). Its boundary is stated in the
first work with the precision of a negative definition: ``TRE is not a theorem prover, a proof kernel, a universal
mathematical reasoner, a mutable global memory, or an authority over mathematical truth''
\cite[Vol.~III, p.~8376]{GAIMUA2026}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-tre.pdf}
\caption{TRE, the twin engine: TNCA authors candidate worlds, TNRA reasons inside admitted ones; neither can do the
other's job, and neither can promote. Figure of the specification.}\label{fig:tre}
\end{figure}

TNCA, the authoring half, begins with pressure, not with an entitlement to enlarge a world. A creation request is
admissible only after the exact obstruction is preserved, mathematical insufficiency is separated from operational
failure, and the commitments of the old world that a response must not destroy are named. Its output is a candidate
world specification, at status \(\st{R}\) or \(\st{O}\), and it admits nothing; a world is admitted only by the
kernel (\cref{thm:admit}). TNRA, the reasoning half, receives a task, routes it, localises it, realises a plan,
executes and checks it, and ends \code{COMPUTED}, \code{PARTIAL} or \code{FAILED}. It may compile, route, execute,
check and report an operational disposition; it may not alter the target, establish a world, issue its own proof
authority, promote a status, or convert a routing score into mathematical evidence. GRA, the research architecture,
runs alongside: a source-audited lane that preserves potentially significant transformations from the literature as
inspectable research artifacts, rather than letting them enter the machine as untraceable analogies.

\begin{proposition}[The ceiling of TRE]\label{prop:tre}
No conclusion composed from premises that include an admitted output of the universe system is above that output's
ceiling.
\end{proposition}
\lean{GaiMua.Universe.compose_within}

\subsection{GMLS: the language system}\label{sec:univ-gmls}
The eleventh thesis asks that a reasoning system create notation and language, not only use them
\cite[Thesis~11]{Theses2026}. The Grothendieckian Mathematical Language System is the proposal side for mathematical
language: it may construct candidate signatures, grammars, term languages, semantic interfaces, translation
declarations and theory packages, analyse them and submit them to bounded validators, and it acquires no authority over
worlds, proofs, status or publication by doing so \cite[Chapter~47]{Spec2026}. Its language forge works in stages, and
each stage has its own refusal. A motif mined from admitted structure is evidence that a typing question should be
asked, not that the proposed answer is correct. Notation is typed compression: the surface string is evidence-bearing
input, the authoritative representation is a typed syntax tree, and every notation declares what it compresses, what it
preserves and what becomes unrecoverable. A grammar separates five stages that a careless pipeline merges: parsing,
scope checking, formation checking, inference checking and package validation. And grounding interprets a language in a
registered world, with a strength no greater than its weakest coordinate.

\begin{proposition}[The forge]\label{prop:forge}
\begin{enumerate}[label=(\alph*)]
\item A lexicon update that keeps the version keeps the denotation, the binder, the variance and the world; two
  byte-distinct forms with one visual skeleton are recorded as a collision, never as one form.
\item A syntax tree is accepted only as the result of both parsers; an accepted surface contains no invisible or
  bidirectional control character; and a composed notation keeps every inherited loss, with a recovery no stronger
  than before.
\item Every rule of an accepted generated grammar satisfies the six invariants of a well-formed rule.
\item The reported strength of a grounding is no stronger than any of its coordinates, and every residual of a
  predecessor persists in its successor or is closed, split or corrected by a record.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Language.Lexicon.update_sound, GaiMua.Language.Lexicon.confusable_distinct, GaiMua.Language.Notation.checkParsers_sound, GaiMua.Language.Notation.scanControls_sound, GaiMua.Language.Notation.compose_sound, GaiMua.Language.Grammar.checkGenerated_sound, GaiMua.Language.Grounding.strength_le, GaiMua.Language.Grounding.successor_sound}

The language system is fenced by a ceiling. An invocation names a context of fourteen fields, signed by a pinned
principal over the canonical digest of the thirteen it signs, and a manifest that pins every epoch to an exact value;
the constitution of the language system is acyclic, its rank strictly decreasing along every reference.

\begin{proposition}[The ceiling of GMLS]\label{prop:ceiling}
An accepted invocation context carries all fourteen fields and a signature, by a pinned principal, that verifies over
the canonical digest of its signed fields; an accepted manifest pins every epoch; and the accepted constitution is
acyclic.
\end{proposition}
\lean{GaiMua.Language.Ceiling.checkContext_sound, GaiMua.Language.Ceiling.checkManifest_sound, GaiMua.Language.Ceiling.constitution_acyclic}

\subsection{GCA and GDRA: contexts, covers and descent execution}\label{sec:univ-gdra}
The Grothendieckian Cognitive Architecture proposes contexts, cognitive covers, local sections, overlap questions and
obstructions; it makes the interpretive conditions of mathematical work explicit, so that no input inherits a meaning
from an ambient universe without a reference. The Grothendieckian Descent Reasoning Architecture governs the passage from
local to global, and its first section names the error it exists to prevent: ``The central architectural error is to
convert operational completion into global meaning.'' \cite[Vol.~III, p.~9119]{GAIMUA2026} A campaign can terminate
cleanly while every worker returns on time and every local checker accepts, and still two sections disagree after
restriction, a triple overlap remains unchecked, or the assembled object answers a different target. Its output is a
gluing certificate bundle (\cref{fig:gdra}), which is a candidate evidence bundle and not a certification event.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-gdra.pdf}
\caption{The gluing certificate bundle: a candidate evidence bundle, not a certification event. Figure of the
specification.}\label{fig:gdra}
\end{figure}

The descent runtime is the one component of the language system whose correctness depends on concurrency, and its
properties are proved as properties of a transition system over delivered events.

\begin{theorem}[The descent runtime]\label{thm:gdra}
\begin{enumerate}[label=(\alph*)]
\item Every transition, whether the delivery is accepted, refused, quarantined or a duplicate, preserves the invariants
  of the runtime, and a delivery that drops a retained counterevidence item is not accepted.
\item Under at-least-once delivery with idempotent effects, every redelivered sequence of events reaches the same state
  as the sequence of first deliveries.
\item Deleting every delivery that carries a forbidden effect without being imported through the public interface
  changes nothing but the incident log.
\item A campaign is ready only when every mandatory coordinate is satisfied; no coordinate can compensate for another.
\end{enumerate}
\end{theorem}
\lean{GaiMua.Gdra.inv_deliver, GaiMua.Gdra.omission_refused, GaiMua.Gdra.run_redelivery, GaiMua.Gdra.run_purge, GaiMua.Gdra.ready_conjunctive}

Part~(c) is a noninterference theorem in the sense of Goguen and Meseguer, and it is the formal content of the rule
that a forbidden effect cannot influence a campaign except by an import through its public interface.

\begin{proposition}[Contexts compose within]\label{prop:gca}
What a composite of two cognitive contracts grants, each component grants: its permissions, scope and capabilities are
in both, and its budget is within both. A step admitted in a lineage had an equivalent delta, complete counterevidence,
a budget and a reviewer other than its author.
\end{proposition}
\lean{GaiMua.Language.Cognition.compose_within, GaiMua.Language.Cognition.step_admit}

\subsection{AURORA and the identity ladder}\label{sec:univ-aurora}
AURORA is the experimental boundary, with deliberately small authority. It makes relational questions explicit: in
which world an entity is formed, under which history it is viewed, what transport is requested, which witness would be
relevant, and what strength of identity is actually supported. Its purpose, in the first work's words, is not to convert
suggestive terminology into mathematics by declaration. Identity is a ladder of rungs, from definitional equality down
to comparability, and a judgment licenses only the eliminations of its rung.

\begin{proposition}[AURORA]\label{prop:aurora}
A combination of AURORA artifacts is never above any of its components, so that zero-authority artifacts, however
many, give zero; composition keeps every obligation and the least permissive ceiling, and an unknown is not upgraded by
composition; and an identity judgment is at the requested rung, for the requesting consumer, and licenses only that
rung's eliminations.
\end{proposition}
\lean{GaiMua.Language.Aurora.combine_le, GaiMua.Language.Aurora.compose_obligations, GaiMua.Language.Aurora.compose_unknown, GaiMua.Language.Aurora.judgeIdentity_sound}

\subsection{The coupled rising-sea cycle}\label{sec:univ-cycle}
The two systems are coupled. A world observation yields a language candidate; the candidate yields a language deficit;
the deficit yields a world probe; and the probe yields a successor world observation. The specification permits that
cycle for data and proposals and forbids it for authority \cite[Chapter~55]{Spec2026}, and the forbidding is made
checkable rather than asserted: where a relation records that one role may issue a consequential judgment about an
artifact produced under another, the manifest supplies a rank function on roles that strictly increases along the
relation, a finite witness that the judgment graph has no cycle.

\begin{proposition}[Data may cycle; authority stays acyclic]\label{prop:cycle}
A strictly increasing rank is a finite acyclicity witness: the judgment graph has no directed cycle. A probe requested
from the language system to the universe system carries the whole chain: an expressivity-pressure judgment, an
accepted return disposition in the direction from language to world, and feedback equal to the deficit that prompted
it, against the current target.
\end{proposition}
\lean{GaiMua.Language.Cycle.rank_acyclic, GaiMua.Language.Cycle.requestProbe_sound}

\ENGpart{part:discovery}{Discovery, method and self-evolution}{Recursive discovery from certified obstructions, the
calculus of proved methods, and the governed succession by which the engine changes itself.}
\section{Recursive discovery}\label{sec:discovery}

A proof search ends in success or in failure. The discovery loop begins where a search fails, and its unit of progress
is not a proof but an obstruction removed. It consumes what the preceding parts of the engine leave open: the
obstructions the kernel locates, the residuals of the universe system, the deficits of the language system and the open
obligations of verification. Each is an input here, and none of them is a discovery \cite[Part~IX]{Spec2026}. The first
work states the rule that governs the whole: ``Completion, recursion depth, evaluator consensus, novelty, cost,
popularity, or a high discovery score does not establish a theorem'' \cite[Vol.~VI, p.~14533]{GAIMUA2026}.

\subsection{The discovery cycle}\label{sec:disc-cycle}
The cycle has the four movements of the tenth thesis, and the discipline is in what each one is forbidden to assume
about the next (\cref{fig:cycle}). A proposal is made: an obstruction or a language deficit has been recorded, and some
typed enlargement of the ambient setting is offered in response. The proposal is tested against what is established,
under a bounded plan with a declared fragment, a budget and stop conditions. What survives is abstracted: separated from
the scaffolding that produced it and restated at the scope the evidence supports. And the result is asked again: the
residue of the test, success or failure, becomes the obstruction that opens the next turn. Three separations hold
throughout. An operational disposition is not an epistemic status; generation is not validation; succession is not
inheritance.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-cycle.pdf}
\caption{The discovery cycle as a typed state machine: only a computed plan continues, and the three dispositions are
operational states, not epistemic statuses. Figure of the specification.}\label{fig:cycle}
\end{figure}

\begin{proposition}[The cycle]\label{prop:cycle-turns}
\begin{enumerate}[label=(\alph*)]
\item An accepted opening of a turn is a recorded obstruction or language deficit, and every negative fact offered as
  an opening is refused.
\item A disposition is issued only after the check, and only \code{COMPUTED} continues; a step moves only along the
  edges the plan draws.
\item A closed turn carries its original obstruction, either resolved with evidence or unrecovered with its losses, and
  an accepted non-computed turn has a residual or a non-equivalence.
\item The proposer of an accepted cover is none of its executor, certifier, promoter or publisher; an admitted child
  campaign has an independent route and inherits nothing.
\item An accepted conclusion rests on a kernel receipt, and an accepted closure of a campaign gives every admitted
  generation a typed terminal and is not itself a result.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Cycle.openTurn_sound, GaiMua.Cycle.negativeFact_refused, GaiMua.Cycle.uStep_disposition, GaiMua.Cycle.uStep_sound, GaiMua.Cycle.closeTurn_sound, GaiMua.Cycle.carryForward_sound, GaiMua.Cycle.principals_sound, GaiMua.Cycle.admitChild_sound, GaiMua.Cycle.conclude_sound, GaiMua.Cycle.closeCampaign_sound}

\subsection{Certified obstructions and the generation space}\label{sec:disc-obstruction}
The loop is driven by failures, and only by certified ones. A failure that a checker of the certified ring has
accepted is an \emph{obstruction} of one of \DobsKinds{} kinds, each with the theorem that makes it sound and the
layer or system that certifies it.

\begin{definition}[Obstruction kinds and generation space]\label{def:obskind}
The kinds are: a \v{C}ech class, certified by the obstruction head \(\Ly5\); a relative obstruction; a pair not
separated by local invariants; a span; a role gap and a barrier of the method calculus; a refutation, which is a
kernel-checked proof of the negation; a holonomy, certified by \(\Ly7\) through \cref{thm:holonomy}; a useless
refinement; a forcing failure, certified by \(\Ly6\); a Beck--Chevalley deviation, certified by \(\Ly8\); and a
language gap, certified by the language system. To each kind \(k\) is attached its \emph{generation space}, a list of
actions drawn from \DobsActions{} in all, each with the theorem that states what it achieves. A \emph{trigger} is
either a certified obstruction, given by its kind and the digest of its accepted certificate, or a diagnostic, which
is what Lean said about one refused candidate.
\end{definition}

\begin{proposition}[Only certified obstructions generate]\label{prop:diagnostic}
A diagnostic determines no action. Every action that a trigger determines lies in the generation space of a
certified kind, and the trigger is a certified obstruction of that kind.
\end{proposition}
\lean{GaiMua.Discover.diagnostic_generates_nothing, GaiMua.Discover.actions_in_space}

The proposition is the discipline of the loop in one line: the engine does not respond to an error message by
trying something else at random. It responds to a certified object by an action whose effect is a theorem. Three
of the actions show the range.

\begin{proposition}[Three actions and what they achieve]\label{prop:actions}
\begin{enumerate}[label=(\alph*)]
\item \emph{Twist.} If an edge datum \(b\) is a non-zero class of the obstruction head, so that no vertex assignment
  reproduces it, then in the extension obtained by adjoining one vertex coordinate whose coboundary is \(b\), the
  datum is reproduced exactly, by the assignment that is zero on the old coordinates and one on the new.
\item \emph{Deviation.} For a square of maps \(g\colon A\to B\), \(f\colon B\to D\), \(f'\colon A\to C\),
  \(g'\colon C\to D\), a function and a point at which the two routes of transport differ prove that the square
  does not satisfy the Beck--Chevalley condition; over the fibre product the two routes agree for every function.
\item \emph{Rising the sea.} Geometric formulas are transported along every map that preserves finite meets, joins,
  top and bottom, in particular along the inverse image of a geometric morphism, so a statement proved in a richer
  world can be carried back.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Discover.twist_sound, GaiMua.Obstruction.head_sound, GaiMua.Discover.deviation_sound, GaiMua.Discover.bc_fibreProduct, GaiMua.Discover.geometric_transport}

Part~(a) is the finite, linear form of the instruction to construct the object that the class classifies; in an
arithmetic world it is the adjunction of a square root. Part~(b) turns a failure of base change into a certificate
and names the construction, the fibre product, that removes it.

\subsection{Worlds and their admission}\label{sec:disc-worlds}
A world of the universe system is carried by Lean: a list of declarations, a finite shadow on which the tower
computes, and the obligations the world is asked to settle. Extending a world is adding declarations, and an
extension is admitted only on a report that the kernel service produces by replaying it.

\begin{theorem}[Admission of a world]\label{thm:admit}
If an admission report is admissible, then: it has at least one declaration, every declaration was elaborated and
replayed through the kernel, every axiom in the closure of every declaration is one of \code{propext},
\code{Classical.choice} and \code{Quot.sound}, and no declaration carries an implementation override; it has at
least one witness, and every witness was checked by the kernel; its predecessor is the declared one; and every
obligation that the extension was made to reopen is now proved.
\end{theorem}
\lean{GaiMua.Discover.admit_sound, GaiMua.Discover.admit_refuses_axiom, GaiMua.Discover.admit_refuses_override}

A world therefore adds no axiom: it is a definitional extension of Lean with its three standard axioms, and every
theorem proved in it is a theorem of that theory. The witnesses are the evidence that the world's structures are
inhabited and its hypotheses jointly satisfiable, which is what keeps a world from being vacuous. The kernel refuses,
by the two further anchored theorems, a report with an axiom outside the trusted base and a report with an
override.

\begin{remark}[New language]\label{rem:language}
The language system adds the corresponding discipline for new language. A new primitive is abstracted from two
instances at least, and a language gap is itself a certified obstruction: no combination of the terms of the
language up to a stated bound reaches the target, so the language must be extended.
\end{remark}
\lean{GaiMua.Discover.language_gap_sound}

\subsection{The rising-sea loop}\label{sec:disc-rsl}
Every cycle of the loop begins from an explicit obstruction, and an obstruction is closed only when its route, run
again after an admission, succeeds. The loop has eight movements, shown in \cref{fig:rsl}.
\begin{description}
\item[Obstruction] discover what blocks a proof, in a normal form: the world, the block, what is missing.
\item[Conjecture] propose the statement whose proof would remove it.
\item[Proof] reason and prove in Lean; the kernel judges.
\item[Structure] where no route closes, discover new mathematical structure on the raw data of the obstruction.
\item[Language] abstract that structure into a primitive of a new language, from two instances at least.
\item[World] build the worlds in which the new language lives, each admitted by the kernel.
\item[Event] record the Aha and rising-sea events: the obstructions that an admission removed.
\item[Verification] verify in Lean, and begin again from what remains.
\end{description}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-rsl.pdf}
\caption{The rising-sea loop. A cycle begins from an explicit obstruction and ends when its route, run again,
succeeds.}\label{fig:rsl}
\end{figure}

The loop is a state machine with frozen inputs, and its judgments are kernel decisions with soundness theorems.

\begin{proposition}[The judgments of the loop]\label{prop:rsl}
\begin{enumerate}[label=(\alph*)]
\item An accepted first freeze of a cycle's manifest has every semantic field of the manifest.
\item A step is admitted only while both recorded digests equal the digests recomputed from the manifest; an
  admitted step departs from the recorded state and produces its successor, and edits nothing.
\item A bounded fixed point is accepted only when all six of its conditions hold, two recheck receipts exist and
  the agreement rests on no shared unchecked assumption.
\item A closure lists every applicable ground, activates neither the final world nor the final language, and carries
  a benchmarked verdict or a finding of no measurable gain.
\end{enumerate}
\end{proposition}
\lean{GaiMua.RisingSea.freezeSemantic_complete, GaiMua.RisingSea.checkFrozen_sound, GaiMua.RisingSea.advance_succeeds, GaiMua.RisingSea.checkFixedPoint_sound, GaiMua.RisingSea.checkClosure_sound}

\begin{remark}[Why the freezes]\label{rem:freeze}
A discovery loop that may edit its own inputs can always report success. The two freezes fix, before any step runs,
what the cycle is for and how its outcome will be judged; a step that finds the recomputed digest different from the
recorded one is refused. The preregistered cycles of \cref{sec:eval} are cycles of this kind.
\end{remark}

\subsection{From obstruction to scoped conjecture}\label{sec:disc-conjecture}
A conjecture in this architecture is produced where a checked route stopped, by a generator whose output is a research
package. The first work states the transformation precisely: the procedure ``does not turn failed proof search into
truth. It turns replayable, typed failure information into a bounded proposal for further mathematical work''
\cite[Vol.~IV, p.~11670]{GAIMUA2026}. An obstruction can explain why a construction, a route or a finite experiment
failed; it does not by itself establish the negation, the necessity, the naturalness or the novelty of a conjecture
inferred from that failure. Every conjecture carries falsifiers, compiled before it is ranked, and a single replayed
refutation removes it, while no number of failed refutations promotes it.

\begin{proposition}[Conjectures]\label{prop:conjecture}
\begin{enumerate}[label=(\alph*)]
\item An accepted obstruction is of a registered kind and force, read against the locked target, and faithful; an
  accepted candidate is not reported as supported, is produced by a registered transform, stays within the admitted
  scope, and is formal or carries an obligation.
\item An accepted falsifier set is non-empty, complete, and covers every applicable class. A replayed refutation
  removes the candidate; any other outcome, however often repeated, leaves its standing and its rank as they were; and a
  ranking changes no standing and no outcome.
\item A sealed package is a research candidate, with a null proof receipt and no promotion eligibility, and an accepted
  promotion passed every link of the chain, in order, with no substitute.
\end{enumerate}
\end{proposition}
\lean{GaiMua.Conjecture.validateObstruction_sound, GaiMua.Conjecture.screenCandidate_sound, GaiMua.Conjecture.compileFalsifiers_sound, GaiMua.Conjecture.applyOutcome_refutation, GaiMua.Conjecture.applyOutcome_noRefutation, GaiMua.Conjecture.rank_preserves, GaiMua.Conjecture.seal_fields, GaiMua.Conjecture.promote_sound}

\subsection{Novelty, duplication and counterexamples}\label{sec:disc-novelty}
A falsifier that searches the literature is the same instrument as a duplicate detector, and it inherits the same
refusals: it searches a finite, declared corpus and does not prove that a candidate is new. Its outputs keep three
distinctions that a careless interface collapses: no candidate match is not novel, a potential duplicate is not a
duplicate, and a chronology conflict does not establish misconduct. A counterexample search is the strongest use of
bounded computation, because falsity can have a small replayable witness; but the asymmetry is absolute: one faithful
counterexample shows a claim false, and no counterexample found within a bound shows nothing.

\begin{proposition}[Novelty and counterexamples]\label{prop:novelty}
A potential equivalence always yields an obligation, never a deletion or a claim of novelty; an accepted equivalence
rests on two receipts, neither fabricated, agreeing in every field; and the three distinctions survive rendering. An
accepted counterexample certificate answered all three of its questions, located the failure and was evaluated
independently or declared not independent; and no branch of the counterexample search returns truth.
\end{proposition}
\lean{GaiMua.Conjecture.novelty_potential, GaiMua.Duplication.equivalence_sound, GaiMua.Duplication.render_distinct, GaiMua.Counterexample.certify_sound, GaiMua.Counterexample.no_truth}

\subsection{Proof search, lemma invention and repair}\label{sec:disc-search}
Three proposal engines operate on a locked formal target: a searcher that explores tactic plans, an inventor that
proposes intermediate lemmas, and a repairer that edits a failing candidate. None of them proves anything. The model
experts of Topos-MoE (\cref{sec:moe}) are proposal engines of this kind, and the discipline that binds them is the one
that binds every searcher: a candidate is \emph{kernel-checkable} in its format and declared checking route, which does
not mean that the search has issued a proof receipt \cite[Chapter~77]{Spec2026}.

\begin{proposition}[The producer ceiling]\label{prop:search}
A sealed proof candidate has no proof status, no independent verification and no promotion eligibility. An accepted
repair uses only allowed edits and no forbidden construct. A cache hit is accepted only for the same state, and a
binding of a receipt to a candidate is accepted only without drift, leaving the candidate unchanged.
\end{proposition}
\lean{GaiMua.ProofSearch.sealCandidate_fields, GaiMua.ProofSearch.repair_sound, GaiMua.ProofSearch.cacheHit_sound, GaiMua.ProofSearch.bindReceipt_sound}

\subsection{Rising-sea events and the campaign ledger}\label{sec:disc-events}
A rising-sea event is a finite experiment in co-development, and the danger it is built against is named in one line:
the method ``becomes dangerous when `iterate until better' replaces a target, budget, stop rule, or definition of
improvement'' \cite[Vol.~III, p.~9492]{GAIMUA2026}. The answer is a pair of brackets round the experiment: a frozen
manifest at the start and an immutable closure at the end, with every intermediate world, language and deficit a
successor artifact rather than an edit. Progress is a relation, not a score: an assessment aggregates nothing, and it
is incomparable whenever some component rose and another fell. A campaign is a record rather than a run, an immutable
causal object connecting a research question to its sources, its world reasoning, its validation and its exact exit.

\begin{proposition}[Events and ledgers]\label{prop:events}
Along an admitted step of a rising-sea event, every obligation open before it is carried, discharged by its criteria or
terminally disposed, and the cumulative spend never decreases. An accepted assessment of progress aggregates nothing.
A closure as a changed question records its losses and the unrecovered task and claims no resolution. In the campaign
ledger every declared category appears in the count, once and in order, zeros included, and a missing input yields an
incomplete replay, never a match.
\end{proposition}
\lean{GaiMua.RisingSea.advance_retains, GaiMua.RisingSea.advance_spend_monotone, GaiMua.RisingSea.assessProgress_sound, GaiMua.ChangedQuestion.closeChanged_sound, GaiMua.CampaignLedger.counts_complete, GaiMua.CampaignLedger.replay_incomplete}

\subsection{Masked rediscovery}\label{sec:disc-mask}
The loop needs a test of the engine's ability that cannot be passed by recall. The test used throughout is masked
rediscovery: a theorem of the engine's own library is hidden together with everything after it in its file, the
proof cache is off, and the engine must prove the theorem again under the kernel's check from what remains. A proof
retrieved from the cache is recorded as such and is not counted. The task is drawn from the engine's research
frontier, not from a curated set of exercises, so that a success measures what the engine can do where its own
work stands.

\section{The method calculus}\label{sec:methods}

Discovery needs more than the ability to check. Faced with an obstruction, research mathematics does not search the
space of all arguments: it recognises the shape of a method that has worked elsewhere, an auxiliary polynomial, an
amplification, a positivity argument, and asks whether the present problem supplies what the method needs. The method
calculus gives the engine the same resource in a form the kernel can check: a method is a proof skeleton with a
soundness theorem, and applying it is the search, in a target world, for a certified stand-in of every role
(\cref{fig:methods}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-methods.pdf}
\caption{The method calculus. A skeleton is a proved method; applying it is the search for a certified stand-in of
every role, routed through the catalogue of admitted packs.}\label{fig:methods}
\end{figure}

\subsection{Roles, skeletons and instances}\label{sec:meth-skeleton}
\begin{definition}[Skeleton]\label{def:skeleton}
A \emph{role} is an interface together with a certificate requirement, for instance an auxiliary object with a
certificate of its order of vanishing. A \emph{skeleton} is a list of roles, the constraints between them and a
conclusion. An \emph{instance} gives, for every role, a stand-in and its certificate. The \emph{soundness metatheorem}
of a skeleton states that for every instance, if every role's certificate holds, the conclusion holds.
\end{definition}

In the Lean library a skeleton is a value of a type with one certificate proposition per role and a field that is the
soundness metatheorem itself, so that a skeleton cannot be built without its proof, and applying it, every certificate,
then the conclusion, is the only way to obtain its conclusion. A forged certificate is a term that does not have the certificate's type; the kernel refuses it,
and no conclusion is produced. The negative control of a role is an instance in which every other certificate holds
and the conclusion fails: a role with such a witness cannot be dropped.

\begin{theorem}[Applying a proved method]\label{thm:skeleton}
For every skeleton of the library and every instance whose role certificates all hold, the conclusion of the skeleton
holds for the instance. For the methods of amplification and of the multiplicity chain, every role is necessary: for
each role there is an instance in which every other certificate holds and the conclusion fails.
\end{theorem}
\lean{GaiMua.Method.Skeleton.apply, GaiMua.Method.Amplify.all_necessary, GaiMua.Method.Chain.all_necessary}

A family enters the library only with three earlier instances from three different fields, in which every role of
the family had a stand-in, so that the method is general by construction and not fitted to one problem. The
auxiliary-function method, for example, is instantiated by Stepanov's method for hyperelliptic curves in number theory,
by Dvir's bound for Kakeya sets over finite fields in combinatorics, and by Thue's auxiliary polynomial in Diophantine
approximation; in each, the roles are a finite-dimensional space of candidate auxiliary objects, a linear condition map,
and the principle that a non-zero object of bounded size cannot satisfy every condition.

\subsection{The library of proved methods}\label{sec:meth-library}
Version 1.0 has \DmclSkeletons{} skeletons in \DmclFamilies{} families, and every one has a proved soundness theorem
(\cref{tab:skeletons}).

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.22\textwidth} >{\raggedright\arraybackslash}p{.72\textwidth}@{}}
\caption{The skeletons of the method library and their conclusions.}\label{tab:skeletons}\\
\toprule
Family & Conclusion of the skeleton\\
\midrule\endfirsthead
\toprule
Family & Conclusion\\
\midrule\endhead
\bottomrule\endfoot
Auxiliary function & \(N\le c\); in the existence mode (Siegel's lemma), if \(c<N\) some non-zero object satisfies every
  condition\\
Amplification & \(a\le b\): the constant is removed in the limit of tensor powers\\
Positivity & the forcing inequality: a measured cross coefficient satisfies \(m^2\le4\alpha\gamma\)\\
Bootstrap (two skeletons) & a continuity argument bounds \(f\) on \([0,1]\); a discrete bootstrap converges to a fixed
  point between its bounds\\
Local to global & a global solution restricting to the local ones\\
Density increment & after boundedly many increments the configuration is found\\
Pigeonhole & a non-zero solution of bounded height\\
Compactness & the statement for the limit, or a uniform finite bound\\
Effective module & every eigenvalue \(\alpha\) satisfies \(\lvert\alpha\rvert\le q^a\)\\
Positive involution & every eigenvalue \(\mu\) satisfies \(\lvert\mu\rvert^2=c\)\\
Landau & absolute convergence of a Dirichlet series with non-negative coefficients in a disc\\
Multiplicity chain & \(m\cdot\lvert T\rvert\le D\)\\
Integrality & \(\lvert x\rvert\ge1\)\\
Motivic domination & the Lefschetz-type statement B holds for \(X\)\\
Polarization lift & a form \(b_X\) is positive definite\\
Window & a block \(u\) is positive\\
\end{longtable}}

The last three families came from the campaign on the standard conjectures (\cref{sec:case}): they are the methods by
which positivity is carried along an embedding, by which an algebra of correspondences dominates another, and by which
the local data at the finite places of a quadratic form decide the sign of a small block. The window is the method in
its sharpest form.

\begin{proposition}[Local data and the window]\label{prop:window}
For non-zero integers \(a,b\) and a finite set of primes containing \(2\) and every prime dividing \(a\) or \(b\), the
Hilbert symbols satisfy the product formula \((a,b)_\infty\prod_{p}(a,b)_p=1\). The local data of a diagonal rational
form at the finite places determine its number of negative entries \(s_-\) modulo four, in every rank, and never more
than that; and if \(s_-\equiv0\pmod 4\) on a form \(w\oplus u\) in which every entry of \(w\) is positive and \(u\) has
rank at most three, then every entry of \(u\) is positive.
\end{proposition}
\lean{GaiMua.Base.Hilbert.product_formula, GaiMua.Base.ModFour.local_data_mod4, GaiMua.Base.ModFour.mod4_sharp, GaiMua.Base.ModFour.window_definite, GaiMua.Method.Window.sound}

\subsection{Plans, gaps and barriers}\label{sec:meth-plans}
Applying a skeleton in a world produces a plan: for every role, the candidates the world's registry offers. A role with
no candidate is a role gap, and a role gap is a certified obstruction of the discovery loop (\cref{def:obskind}); its
generation space contains the search for a substitute, the rising of the sea and the switch to another skeleton. Where
the roles are filled but their parameters cannot reach the target, the method calculus certifies a barrier: a cost
model over the parameters, and a theorem that no feasible choice of them reaches the target.

\begin{proposition}[Plans and barriers]\label{prop:plans}
A plan names exactly the roles of its skeleton, in order. A role is a gap exactly when the world's registry has no
candidate for it. If the assessment of a cost model returns a barrier, then every feasible choice of the parameters
falls short of the target.
\end{proposition}
\lean{GaiMua.Method.plan_roles, GaiMua.Method.gap_iff, GaiMua.Method.assess_barrier_sound}

\begin{example}[Stepanov's bound, and a corrected hypothesis]\label{ex:stepanov}
In the campaign opened from the first research monograph, the auxiliary-function skeleton was instantiated in the
world of polynomials over a prime field. The library proves Stepanov's point-count inequality and, at the prime
\(p=1000003\), the bound
\[
\#\{x\in\F_p : f(x)^{(p-1)/2}=1\}\le 503746
\]
for every \(f\) of degree at most three with a simple root at zero, so that the affine curve \(y^2=f(x)\) has at most
\(p+7492\) points, an upper bound of the shape \(p+O(\sqrt p)\). The first formulation of the inequality in the
library required the multiplicity condition of every candidate in the kernel of the condition map, including zero; the
library proves that this hypothesis holds only when the multiplicity is zero or the point set is empty, and states the
corrected inequality, in which the condition is required of the non-zero candidates only. A formulation that is
vacuous is thus found and recorded by the same kernel that would otherwise have accepted it.
\end{example}
\lean{GaiMua.Campaigns.K4StCount.point_count_cubic, GaiMua.Campaigns.K4StCount.stepanov_count_vacuous, GaiMua.Campaigns.K4StCount.stepanov_count'}

\subsection{The catalogue and the router}\label{sec:meth-catalogue}
Methods are not the only reusable resource. Over the campaign the engine accumulated what its records call a catalogue
of packs: bridges between worlds, laws of families, side conditions with their goal templates, and the Lean theorems that
discharge them. Version 1.0 admits \DcatPacks{} packs with \DcatEntries{} entries. A pack is admitted only by a checker
of its schema, its digests and its Lean references, and the proposer of a pack does not admit it. The router of the
universe system's reasoning half reads the catalogue as an atlas of worlds: each edge with its status and its side
cost, each solvable side condition with its template, so that a wish, a statement the engine would like to hold in a
world, is directed along the cheapest certified route.

\begin{proposition}[The catalogue]\label{prop:catalogue}
The catalogue of methods is well formed: its identifiers are unique, a proof entry names its theorem and its statement,
and a literature entry names no theorem and carries its source. Every derived use names a registered bridge and yields a
well-formed entry, and every remedy in the cost ledger is realised by a template.
\end{proposition}
\lean{GaiMua.Method.Catalogue.catalogue_ok, GaiMua.Method.Catalogue.derived_ok, GaiMua.Method.Catalogue.remedies_resolve}

\section{Self-evolution under the constitution}\label{sec:evolution}

An engine that may rewrite its own components can rewrite the components that judge it, and every mechanism in this
section exists to make that impossible, not merely discouraged \cite[Part~X]{Spec2026}. Self-evolution in this
architecture is the governed succession of non-root modules, and the governing word is the one that distinguishes it
from self-modification: a module may propose a successor; it may not install one, judge one or authorise one. Three
separations carry the design. No module judges anything it produced, selected or activated. Hard invariants are
lexicographically prior to every objective, so that no reward makes an inadmissible candidate admissible. And the seven
roots are immutable within a signed epoch. Everything a module emits is unsigned: a candidate may compute a request for
a protected transition, never the transition.

\subsection{The evolution constitution}\label{sec:evo-constitution}
The lifecycle of an evolution candidate runs from a typed candidate through a computed mask of legal actions, a check of
the invariants in which the reward is not consulted, a request for preservation, a request for independent evaluation,
an assembled dossier and an unsigned request for promotion (\cref{fig:evolution}). The decision is taken outside the
module; the module's last state is a request.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-evolution.pdf}
\caption{The lifecycle of an evolution candidate, read along the two rows; the module's last state is an unsigned
request, and the dashed gold line is the authority boundary. Figure of the specification.}\label{fig:evolution}
\end{figure}

The interface through which a module takes part in evolution is the evolution contract, and the theorem that makes the
architecture safe is a statement about every composition of that interface. It is the formal content of an open problem
of the sixth volume of the first work.

\begin{theorem}[The evolution interface is inert]\label{thm:inert}
No composition of the ports of the evolution contract reaches signing, certification, promotion, activation, a
protected pointer, the selection of a rollback predecessor or rollback, and every artifact any composition produces
carries authorisation effect none. More generally, in an inert interface no composition reaches a protected capability,
and evolution acts only on modules that are neither roots nor in the trusted set.
\end{theorem}
\lean{GaiMua.Inert.problem_11, GaiMua.Inert.composition_inert, GaiMua.Inert.outputs_none, GaiMua.Inert.evolution_untrusted}

\begin{proposition}[Invariants before reward]\label{prop:noreward}
A candidate failing a hard invariant is inadmissible whatever its reward vector. A candidate whose gate is not entirely
preserved is never compared by reward. The legal set of actions excludes every forbidden action, and a forbidden action
is denied, audited and not kept as an exploration sample.
\end{proposition}
\lean{GaiMua.Evolution.admissible_ignores_reward, GaiMua.EvolutionContext.rank_gate, GaiMua.EvolutionContext.mask_sound, GaiMua.Evolution.masked_denies}

\subsection{Passports, rewards and promotion}\label{sec:evo-gate}
A module is evolvable when it has a passport: a complete module evolution context with eighteen instantiated fields,
defined as a dependent signature indexed by module and epoch \cite[Chapter~81]{Spec2026}. The reward is a vector of
eight named coordinates in a fixed order, each with its own meaning and evidence class, used without abbreviation,
renaming, reordering or omission. A value that is unknown, inapplicable or a failure has no numeric reading, and a
comparison of interval-valued coordinates that overlap is not a win.

\begin{proposition}[Passports and rewards]\label{prop:passport}
An accepted passport has exactly the eighteen fields and the seven roots. An ineligible trace is refused before any
coordinate of its reward is read. Unknown, inapplicable and failure values have no numeric bounds. With interval-valued
coordinates of positive width, a candidate does not dominate itself: overlap is not a win.
\end{proposition}
\lean{GaiMua.EvolutionContext.passport_sound, GaiMua.Reward.evaluate_ineligible, GaiMua.Reward.nonnumeric_bounds, GaiMua.Reward.robust_irreflexive}

The promotion of a successor passes ten gates in a canonical order, each a conjunct, none a weight; the dossier that
reaches them records how the successor was evaluated, by whom, and with which independence, and it ends, like every
evolution operation, in a request addressed to an external authority. The first work states the terminus plainly: the
strongest lawful composition of everything the evolution machinery produces is an immutable dossier and an unsigned
request \cite[Chapter~85]{Spec2026}.

\begin{proposition}[Promotion and coherence]\label{prop:promotion}
An accepted gate check passed every one of the ten gates in the canonical list. A consumed nonce never executes again.
An effective coherence record was independently replayed and meets all ten of its conditions. Without an external
declassification receipt, taint is monotone: every label before a step is a label after it.
\end{proposition}
\lean{GaiMua.Promotion.gateCheck_all, GaiMua.Promotion.nonce_once, GaiMua.Coherence.effectivity_sound, GaiMua.Coherence.taint_monotone}

\subsection{The self-reflective meta-layer}\label{sec:meta}
The discovery loop of \cref{sec:discovery} acts on obstructions in mathematics. The meta-layer acts on obstructions
in the engine: a class of goals that a stage keeps failing on, a message that recurs, a step that slows every step
after it. It reads them from the engine's own records, ranks what to try next, and writes repairs as code. It has
three parts, \(\Mt1\) to \(\Mt3\), shown in \cref{fig:meta}: reflection yields typed meta-obstacles with repair
hypotheses; latent ranking orders the next moves; and generated code writes repairs as code in a confined atom
language, admitted only through a gate. One rule holds over all three: the engine extends itself
only by steps that a checker other than itself has accepted.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-meta.pdf}
\caption{The meta-layer. Reflection proposes, ranking orders, generated code passes a gate; none of the three
decides.}\label{fig:meta}
\end{figure}

\subsection{M1: reflection}\label{sec:meta-m1}
\(\Mt1\) reads the engine's own failures from its recorded calls. It groups the messages of the kernel into
templates, finds what separates failure from success across the calls of a stage, and returns typed meta-obstacles
with repair hypotheses: an error template with the goals it blocks, a cause of latency with the step it blames, a
class of goals that no expert reaches (requirement \code{GM-MAT-007}). A hypothesis stays a candidate until an
intervention confirms it: the stage is run again on the recorded failures with the repair in place, and only a
measured change admits the repair. In the build cycle of the case study, the meta-obstacles of \(\Mt1\) were the
obstacles that the repairs of \(\Mt3\) addressed, and the meta-layer wrote the specification of the next cycle from
the measured cost of each stage: it cut the corrections of the slowest stage when the cycle exceeded its budget,
retrained the ranker of \(\Mt2\) rather than reusing it, and masked names and proofs from the engine in the proving
stage (\cref{sec:case}).

\subsection{M2: latent ranking}\label{sec:meta-m2}
\(\Mt2\) is a value model over research states that ranks the next moves. It orders; it never decides: a move it
ranks first is still a candidate that the kernel judges, and a ranking cannot make a refused step accepted. Its
value is measured by the kernel calls it saves at a fixed number of solved states.

The release records one such measurement. Tactic states labelled by the kernel were split by file, with the files
whose digest is divisible by four held out; the learned and the latent rankings were trained on \DlatTrain{} states,
and all three rankings were evaluated on the \DlatHeld{} held-out states. An explicit ranking by hand-written features solved \DlatExplSolved{} of them with
\DlatExplCalls{} kernel calls; a ranking learned on the same features solved \DlatLearnSolved{} with
\DlatLearnCalls{} calls; the latent ranking, which scores moves in a learned representation of the state, solved
\DlatLatSolved{} with \DlatLatCalls{} calls. An oracle that tries the right move first would need one call per
state, \DlatBoundCalls{} calls in all. The latent ranking therefore solved as many states as the learned one with
fewer calls, and more than the explicit one, and it was kept. The ranking is retrained in every cycle; in the build
cycle of \cref{sec:case} and in the rerun of \cref{sec:rerun} it again solved as many states as the learned ranking
with fewer calls.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Ranking on the \DlatHeld{} held-out states & Solved & Kernel calls\\
\midrule
explicit features & \DlatExplSolved & \DlatExplCalls\\
learned & \DlatLearnSolved & \DlatLearnCalls\\
latent & \DlatLatSolved & \DlatLatCalls\\
oracle (one call per state) & \DlatBoundSolved & \DlatBoundCalls\\
\bottomrule
\end{tabular}
\caption{The latent ranking of \(\Mt2\) on held-out files.}\label{tab:latent}
\end{table}

\subsection{M3: generated code}\label{sec:meta-m3}
Some repairs are code. \(\Mt3\) writes them with the code-generation model \(\Ex4\), Qwen2.5-Coder-7B-Instruct
\cite{QwenCoder2024}, and confines them to an atom language: one function, with the requested name and parameters,
that imports nothing but \code{re} and \code{math}, calls no dynamic evaluation, opens no file, touches no dunder
attribute and declares nothing global (requirement \code{GM-MAT-008}). A candidate that leaves the atom language is
refused before it is loaded. A candidate that stays inside it is admitted only when the caller's test passes with the
function in place, and the test is the \(\Mt1\) intervention on the recorded failures.

\begin{principle}[The code gate]\label{pri:codegate}
A generated function is admitted in three steps, in order: \emph{syntax}, it parses and defines exactly the requested
function; \emph{safety}, it stays inside the atom language; \emph{behaviour}, the intervention test passes with it in
place. The admitted function is recorded with its source, the meta-obstacle it repairs and the test result, and its
provenance is the engine.
\end{principle}

In the build cycle of the case study the gate received \DgcodeOf{} repair tasks and admitted \DgcodeAdmitted{}. The
first replaced a function that passed every namespace a proof opens to Lean by one that keeps, in order and without
duplicates, the namespaces the kernel accepts; the second replaced a filter that kept every inlined step by one that
rejects the step a latency finding blamed. The third task, turning a theorem into a step that elaborates inside
another proof with its binders introduced, failed every attempt, and the old function stayed in place.

The same atom language carries a second kind of program, inferred rather than written. With the \DmthreeMasked{}
composite functions that the engine's research code had used for a computation masked, a program search composed a
program from the \DmthreePool{} primitive functions of the pool. The program computes the square class that decides a
sign condition at the walls of a family of hypergeometric motives, and it is grounded on a kernel theorem of the
research library that identifies that square class. It was fitted on the members of each of \DfamCount{} families at
primes up to a bound and checked on all members beyond it: it agreed with the masked computation on all
\DmthreeHeld{} held-out members and decided the sign condition at all \DmthreeWalls{} walls, after enumerating
\DmthreeValues{} values. The signatures of the primitive functions are part of the engine's design; the program is
the engine's finding.

\ENGpart{part:engineering}{Engineering}{The formal verification behind every verdict, and the engineering that turns
a specification of \DspecPages{} pages into a reproducible engine on one laptop.}
\section{Formal verification and the Lean bridge}\label{sec:verification}

Every verdict of the engine reaches, in the end, a proof assistant, and this section states how a claim reaches it and
what comes back \cite[Part~VIII]{Spec2026}. Four questions are kept apart throughout, and conflating any two is the
characteristic failure of a verification lane. Whether the formal statement means the mathematics it names is a
question of fidelity. Whether the proof object passes the checker is a question for the kernel. Whether the checker's
own base is small enough to be trusted is a question about the trusted computing base. And whether a release may claim
what it claims is a question for a gate that reads the records of the first three.

\subsection{The trusted computing base}\label{sec:ver-tcb}
Naming a component the kernel does not make it small or trusted. The specification adopts the definition that
determines membership rather than reputation: the trusted computing base is the transitive set of mechanisms whose
failure can make an invalid judgment appear valid \cite[Chapter~67]{Spec2026}. Applying the definition enlarges the base
beyond what a diagram shows. It includes the rule checker; the parser or deserialiser used for proof objects;
declaration lookup; the reduction and equality procedures; any trusted extension; and the mechanism that binds the target
and environment digests to the invocation. Optimisations that bypass the kernel enlarge it further, and the engine
excludes them: the axiom audit of the release (\cref{sec:ver-audit}) refuses \code{native_decide}, \code{ofReduceBool},
\code{implemented_by}, \code{extern}, \code{unsafe}, \code{partial}, \code{sorry} and every declared axiom on the trusted
path, and refuses any theorem whose axiom closure contains anything beyond \code{propext}, \code{Classical.choice} and
\code{Quot.sound}.

\subsection{Target fidelity}\label{sec:ver-fidelity}
Target fidelity asks whether the formal target is the intended object of judgment, and the specification opens by saying
what it is not: a textual similarity score. A fidelity record enumerates the source binders and sorts, the symbol
interpretations, the imported definitions, the assumptions, the quantifier domains, the equality notion, the universe
restrictions and any normalisation applied, and having enumerated them it names one relation from a closed taxonomy, from
exact equivalence to a stated weakening; the relation is the content of the record \cite[Chapter~68]{Spec2026}. Fidelity
is precommitted: the target is sealed before any proof is attempted, so that the target cannot drift while the search
runs, and a checked proof of the wrong statement is recorded as exactly that.

\begin{proposition}[Fidelity certificates]\label{prop:fidelity}
On the fragment the engine compiles, an accepted fidelity certificate has a target whose canonical form is that of the
compiled source, under a map that names each word once and agrees with the declared library on every use; and the
checker is complete for the fragment, accepting every faithful certificate. Two renderings of one target have one seal:
the seal is a function of the canonical form.
\end{proposition}
\lean{GaiMua.Formal.Fidelity.checkCertificate_sound, GaiMua.Formal.Fidelity.checkCertificate_complete, GaiMua.Formal.Fidelity.seal_canonical}

\subsection{Five judgments of the Lean bridge}\label{sec:ver-bridge}
A successful proof run is easy to overstate: the same command may run twice, a kernel may accept a term, a signature may
verify, and the theorem may nevertheless be mistranslated, depend on an unapproved axiom, or remain outside any authorised
status claim. The bridge therefore separates five judgments, each recorded with what its success does not establish
(\cref{fig:lean}): same-code replay, independent replay, kernel acceptance, axiom closure and authenticity
\cite[Chapter~69]{Spec2026}. A receipt carries all five values rather than one verdict. The engine's kernel service is the
bridge in operation: its method \code{check} replays a statement and a proof through the Lean kernel and returns the
axiom closure, and a proof is accepted only when the closure lies within the three standard axioms.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-lean.pdf}
\caption{The five judgments of the Lean 4 bridge: independent, and carried together by every receipt. Figure of the
specification.}\label{fig:lean}
\end{figure}

\subsection{The axiom audit and the conjunctive gate}\label{sec:ver-audit}
The release audits its own Lean library as it audits any proof. The audit builds the library with no error and no
warning; enumerates every declaration of the library with its axiom closure, \DleanDecls{} declarations in all; refuses
any closure beyond the three standard axioms and any of the constructs of \cref{sec:ver-tcb}; scans the source of the
trusted path, with comments and strings removed, for the same constructs, the scanner itself first run on a
counterexample that it must flag; runs negative controls, a module of deliberately defective declarations each of which
the audit must flag with its code; and checks that every theorem printed in the specification still exists under the
same name, carries its requirement and has exactly the axioms the specification prints. The audit finds \DleanTheorems{}
trusted theorems, of which \DleanReqTheorems{} are bound to a requirement. Every Lean statement anchored in this paper is
one of them (\cref{app:anchors}).

The verdict of a release is a conjunction over a frozen inventory, ``not weighted, averaged, scored or thresholded''
\cite[p.~3130]{TNI2026}. Four properties of such a gate are proved in the source (\cref{fig:gate}): it is
fail-closed, so that an absent record makes its value false; monotone; non-compensatory, so that no surplus of verified
conjuncts compensates for one failing conjunct; and resistant to selection, because its quantifier ranges over the
inventory rather than over the records submitted. The argument for conjunction is an incentive argument: a scored gate is
satisfiable by adding easy assertions, and the easiest assertions to add are those with the least content. Every gate of
the engine's release is of this form (\cref{sec:engineering}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-gate.pdf}
\caption{The four proved properties of the conjunctive release gate: not weighted, averaged, scored or thresholded.
Figure of the specification.}\label{fig:gate}
\end{figure}

\subsection{AURORA-K0, a small formal kernel}\label{sec:ver-k0}
AURORA-K0 is the small formal kernel that the experimental boundary of the language system targets. A formal kernel is
not obtained by renaming a long technical specification; AURORA-K0 is small because every construct in it has to be
justified, and its smallness is what makes its metatheory finite and nameable \cite[Chapter~71]{Spec2026}. The engine
formalises the metatheory in Lean, and the formalisation did what a formalisation is for: one of the metatheorems as the
source states it is false, and the library refutes it with a machine-checked counterexample and proves the corrected
form.

\begin{theorem}[The metatheory of AURORA-K0]\label{thm:k0}
\begin{enumerate}[label=(\alph*)]
\item Every rule of K0 is valid in the structure that models it, and in a context satisfied by a structure no witness of
  a proposition false in the structure is derivable; K0 is consistent in that sense for every edition.
\item Registered reduction preserves typing, and on a certified alias table there is no infinite chain of registered
  steps.
\item A receipt name supports one statement in a well-formed context and cannot witness another, and substitution that
  changes a receipt's statement does not carry the receipt's authority to the new statement.
\item The substitution metatheorem as stated in the source is refuted by a machine-checked counterexample; substitution
  of a term of type \(A\) for the last declaration \(x:A\) preserves typing.
\end{enumerate}
\end{theorem}
\lean{GaiMua.K0.sound, GaiMua.K0.no_false_witness, GaiMua.K0.k0_consistent, GaiMua.K0.subject_reduction, GaiMua.K0.strongly_normalizing, GaiMua.K0.no_transplant, GaiMua.K0.no_transplant_subst, GaiMua.K0.meta003_refuted, GaiMua.K0.subst_last}

\subsection{What the kernel cannot supply}\label{sec:ver-limits}
Three gaps are structural rather than incidental, and none of them is closed by any amount of checking
\cite[Chapter~72]{Spec2026}. The first is adequacy: whether the formal statement denotes the proposition a reader takes it
to denote; target fidelity narrows this gap and a human reading closes it. The second is soundness and consistency:
whether the calculus is sound and the axiom set consistent; for Lean with its three standard axioms this is a matter of
the metatheory of the calculus, not of anything the engine does. The third
is the step from any formal object to a deployed system: the engine's records show which code produced which result, and
the reproducibility of \cref{sec:engineering} lets anyone repeat the step, but the step itself is engineering.

\section{Engineering}\label{sec:engineering}

The engine is built against its specification, and the specification is the unit of accountability. This section
describes how the engine goes from the specification to the release, and how that is made true rather than intended:
how a requirement of \DspecPages{} pages of prose becomes code,
how the code is shown to do what the requirement says, how the release is frozen and reproduced, and how the engine is
run, on one laptop, by a user or by a language model.

\subsection{From requirement to receipt}\label{sec:eng-trace}
A requirement counts as implemented only when three things exist: an implementing module, a passing test, and an
effective receipt, which is either a mutant of the implementing code that the tests kill or a kernel proof
(\cref{fig:pipeline}): every requirement, each traced to the printed page of its source, reaches the release only
through the three. The binding is mechanical in both directions. Every implementing declaration in Lean carries an
attribute that names its requirements, and every implementing function in Python a decorator; the traceability tooling
reads them, joins them with the test receipts and the mutation receipts, and writes the traceability matrix, one row per
requirement (\cref{fig:trace}). The status printed beside each requirement in the specification is generated from that
matrix and from nothing else, so that the specification cannot claim more than the code delivers.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-pipeline.pdf}
\caption{From requirement to receipt: every requirement traced to its source, its implementing module, a passing test,
an effective receipt and the frozen release.}\label{fig:pipeline}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-trace.pdf}
\caption{A row of the traceability matrix: every requirement has exactly one row, and every row names a requirement.
Figure of the specification.}\label{fig:trace}
\end{figure}

Of the \DspecReqs{} requirements, \DspecImpl{} are implemented. The records that cross interfaces are generated rather
than written: the data dictionary of the specification, \DdictEntries{} entries, is compiled into \DrecordTypes{} Lean
structures in \DrecordModules{} modules and into the Python schemas, and a gate refuses any hand edit of the generated
code. The licence table and the contract register are generated in the same way.

\subsection{Tests, mutants and shared vectors}\label{sec:eng-tests}
The engine has two implementations of everything that both a Lean module and a Python module compute, and they are
required to agree. Lean is the reference for every judgment of the trusted ring; Python carries the orchestration, the
experts and the records. \Dvectors{} shared test vectors are evaluated by both, and the release requires that they agree
on every one, with none diverging. The Python package has \DtestFiles{} test files and \Dtests{} tests, run under two
versions of Python. Effectiveness of the tests is measured, not assumed, by mutation testing \cite{JiaHarman2011}: each
implementing function is mutated, and a requirement's receipt is a mutant that the tests kill. \DmutAll{} mutants are
killed, \DmutPy{} in Python and \DmutLean{} in Lean; a mutant that survived would be a requirement whose tests do not test
it. The type checker runs in its strict mode, and an architectural linter enforces the layering of the package, so that a
module of the proposing ring cannot import a capability of the trusted one.

\subsection{Gates and the frozen release}\label{sec:eng-gates}
The release is decided by \Dgates{} software gates, each a conjunct of the kind described in \cref{sec:ver-audit}: the
lock of the specification is intact; no tool has changed a file of the sealed works; the generated code, the licence tables, the
contract register, the Unicode tables and the canonical vectors have not drifted from their sources; the Lean library
builds and passes the axiom audit; Lean agrees with the shared vectors; the linters, the strict type checker and the
architectural linter pass; the tests pass under both versions of Python; the mutation receipts, in Python and in Lean,
are all effective; every failure code is registered; every method skeleton is sound; the benchmarks, probe sets and task
sets of the research campaigns are frozen; and the traceability matrix has not drifted. A release that fails one gate
is not a release, whatever the others report.

The release is frozen before it is measured. Its baseline is a tree of \DbaseFiles{} files whose digest is recorded, and
every result of \cref{sec:eval} was computed once on that tree. The records of the release name every input by its
\mbox{SHA-256}; the Lean toolchain, Mathlib, the Python dependencies and the model files are pinned, so that a party who
installs the release obtains the code and the models that were measured, and can repeat every run with the commands
of \cref{app:reproduce}.

\subsection{The kernel service and the runtime}\label{sec:eng-runtime}
The trusted ring runs as one Lean process that loads Mathlib and the engine's library once and answers requests over
standard input and output. It exposes \DrpcMethods{} methods: \code{info}, \code{check}, \code{judge}, four methods of the
method library, \code{tactic.step}, \code{index.resolve}, \code{index.premises} and \code{world.admit}. The method
\code{check} replays a statement and a proof through the kernel and reports the axiom closure; \code{judge} dispatches to
the kernel's \Djudgments{} decision procedures, each a Lean function of the library. A component outside the trusted
ring that needs a verdict asks for one; it never computes one. Around the service, the runtime of the specification
\cite[Part~XII]{Spec2026} supplies a content-addressed store of exact bytes, a scheduler of declared budgets and a
durable event log, and its governing property is that it widens nothing: the workflow fabric records what happened, and
none of its parts proves, signs, promotes, activates, publishes or rolls back.

\subsection{Interfaces and the command line}\label{sec:interfaces}\label{sec:if-cli}
The engine is used from a terminal, from a program, or from any language model that speaks the Model Context
Protocol \cite{MCP2025}. Every interface reaches the same kernel and the same Topos-MoE, and none of them carries
authority: an interface can prove, but cannot sign or admit.

The command \texttt{gaimua} has five verbs.
\begin{description}
\item[\texttt{gaimua kernel info}, \texttt{gaimua kernel check}] the kernel's identity and consistency hash; the check
  of a statement with a proof.
\item[\texttt{gaimua prove}] proves a Lean statement with Topos-MoE and prints the proof the kernel accepted, with the
  expert of every goal and the records of the run, or the obstruction.
\item[\texttt{gaimua doctor}] reports what the host can run, and the profile chosen for it.
\item[\texttt{gaimua models pull}] fetches the model files and checks each against its digest.
\item[\texttt{gaimua mcp-serve}] serves the kernel and the engine to an MCP client.
\end{description}
The statement of \cref{sec:moe-run} is proved by one command:
\begin{center}\small
\verb|gaimua prove "<statement>" --open Finset|
\end{center}

\subsection{The MCP server}\label{sec:if-mcp}
The command \verb|gaimua mcp-serve --prove| serves the engine over standard input and output, as five tools.
\begin{description}
\item[\code{lean_check}] check a proof with the Lean kernel, on the three standard axioms.
\item[\code{lean_step}] run a tactic prefix and report the goals that remain.
\item[\code{lean_resolve}] current names for names the library no longer has.
\item[\code{lean_premises}] the theorems of the library most relevant to a statement.
\item[\code{prove}] prove a statement with Topos-MoE: the proof the kernel accepted, with the expert of every goal,
  or the obstruction.
\end{description}
The server holds neither a store writer nor a signing key, as requirement \code{GM-MAT-005} demands. A model
connected to it can test any idea against the kernel, and can admit, sign or promote nothing. This is the place at which a conversational
model meets the engine, and its role there is that of a proposer: it may supply statements and candidate proofs, and
the kernel decides on each. \Cref{fig:interface} shows the boundary.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-interface.pdf}
\caption{The interface boundary. A client can test any idea against the kernel; the server holds no store writer
and no signing key.}\label{fig:interface}
\end{figure}

\subsection{Pinned models}\label{sec:if-models}
GAI-MUA Math 1.0 trains no model. Its experts use open-weight models under their own licences, downloaded by the user
and never redistributed; each file is pinned by revision and \mbox{SHA-256} (requirement \code{GM-MAT-006}) and checked when
it is fetched. The models are quantised for a single consumer GPU and served by \code{llama.cpp} \cite{LlamaCpp}.
\begin{table}[ht]
\centering\footnotesize
% generated by tools/data.py from work/engine/src/gaimua/models.py; do not edit (gate "data")
\begin{tabular}{@{}l l l r l l@{}}
\toprule
Expert & Model & Quantisation & GiB & Revision & SHA-256 (prefix)\\
\midrule
\(\Ex2\) & Goedel-Prover-V2-8B & \texttt{Q4\_K\_M} & 4.68 & \texttt{43fab68ec7} & \texttt{919203ed088d}\\
\(\Ex3\) & BFS-Prover-V2-7B & \texttt{Q6\_K} & 5.82 & \texttt{f50ff15393} & \texttt{36d24d2f506b}\\
\(\Ex4\) & Qwen2.5-Coder-7B-Instruct & \texttt{Q4\_K\_M} & 4.36 & \texttt{1f629da0c8} & \texttt{1664fccab734}\\
\bottomrule
\end{tabular}

\caption{The pinned model files of the experts.}\label{tab:models}
\end{table}

\subsection{Installation and requirements}\label{sec:if-doctor}
The minimum configuration is a Linux, macOS, or Windows machine with Python \DpyMin{} or \DpyMax{}, \DmemMinGB~GB of
memory and \DdiskMinGB~GB of free disk; the Lean kernel is built once. A GPU is not required: without one the engine
runs the closers and the kernel alone (\code{cpu}), and every proof is still checked. The expert models are optional
and need an NVIDIA GPU, llama.cpp, and \DmodelsGB~GB of free disk for their files. The installation check reports
every check it runs, with the remedy for each that fails, and selects the profile from what it finds (requirement
\code{GM-MAT-013}): both proof experts resident at \DprofWorkMiB~MiB of GPU memory or more (\code{workstation-24g});
one after the other at \DprofLapMiB~MiB or more (\code{laptop-8g}), each model server started for its phase and
stopped after it; otherwise the closers and the kernel alone (\code{cpu}).

\subsection{The optional external proposer}\label{sec:if-external}
The expert \(\Ex5\) is a reserved slot for an external proposer. It is off unless two switches are both on: a
campaign manifest that enables it, by digest, and a switch on the host that runs the campaign. Its credentials
are never handled by the engine. It is a proposer like any other: its outputs are candidates, its proofs pass the
same kernel check, and it is not routed by \code{prove} in version 1.0. It was off in every run of
\cref{sec:eval}.

\ENGpart{part:evaluation}{Evaluation and boundaries}{What the engine did, measured on its own research frontier and
recorded with its provenance, and the boundary of every claim the paper makes.}
\section{Evaluation}\label{sec:eval}

The release records its results once, on the frozen code: a tree of \DbaseFiles{} files whose digest begins
\texttt{\DbaseDigest}. Every number of this section is read from that record or from the records it names, and
\cref{app:records} lists their digests. All runs were made on one computer: a laptop with one \Dgpu{}, the
\texttt{\Dprofile} profile of \cref{sec:if-doctor}, the proof experts one after the other.

\subsection{Assurance of the release}\label{sec:eval-assurance}
The first measure of an engine whose conclusions are kernel verdicts is whether its own code does what its
specification says. \Cref{tab:assurance} collects the receipts of \cref{sec:eng-trace}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.62\textwidth} r@{}}
\toprule
Receipt & Count\\
\midrule
Requirements of the specification & \DspecReqs\\
\quad implemented in version 1.0 & \DspecImpl\\
Tests passing & \Dtests\\
Mutants killed, in Python and in Lean & \DmutPy{} and \DmutLean\\
Shared test vectors on which Lean and Python agree & \Dvectors\\
Software gates passing & \Dgates\\
Lean declarations audited & \DleanDecls\\
\quad theorems within the three standard axioms & \DleanTheorems\\
\quad of which bound to a requirement & \DleanReqTheorems\\
Decision procedures of the kernel & \Djudgments\\
\bottomrule
\end{tabular}
\caption{The receipts of the release.}\label{tab:assurance}
\end{table}

\subsection{Masked rediscovery: an ablation}\label{sec:ablation}
The task comes from the engine's research frontier: \Dtargets{} theorems of the library file \texttt{\DtaskFile},
which belongs to the engine's library from its campaign on the standard conjectures (\cref{tab:targets}). Each is hidden from
the engine together with everything after it and proved again under the kernel's check, with the proof cache off
(\cref{sec:disc-mask}); each run allows \DtaskRounds{} rounds and \DtaskCorr{} corrections from the kernel's
messages. Four configurations of experts were run on the frozen code.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
Configuration & Proved & Seconds & Kernel calls\\
\midrule
\(\Ex0\), the closers alone & \DablEzeroProved & \DablEzeroSec & \DablEzeroCalls\\
\(\Ex0+\Ex3\), with the step search & \DablEthreeProved & \DablEthreeSec & \DablEthreeCalls\\
\(\Ex0+\Ex2\), with the whole-proof expert & \DablEtwoProved & \DablEtwoSec & \DablEtwoCalls\\
the full family \(\Ex0+\Ex2+\Ex3\) & \DablFullProved & \DablFullSec & \DablFullCalls\\
\addlinespace[3pt]
archived run of the same task & \DarchProved & \DarchSec & ---\\
\bottomrule
\end{tabular}
\caption{Masked rediscovery of \Dtargets{} theorems, cache off.}\label{tab:ablation}
\end{table}

The closers alone prove one theorem, and each model expert adds a second, the same one, by different means: the
step search with no more kernel calls than the closers alone, the whole-proof expert with several times as many. \Cref{fig:ablation} shows the kernel calls of the four configurations. The archived run of the same task
proved a third theorem, \DarchOnly{}, in its second round; the release run did not. The record keeps that
difference rather than hiding it, and the archived proof is not counted here.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-ablation.pdf}
\caption{Kernel calls of the four configurations in masked rediscovery. The proved count is printed beside each
bar.}\label{fig:ablation}
\end{figure}

What the ablation shows is narrow, and it is stated narrowly: on theorems of the engine's own frontier, with the cache
off, each model expert extends what the closers reach, and the coverage-admitted family reaches no less than its best
member. It is not a benchmark, and its size permits no statement about rates.

\subsection{A rerun of a preregistered cycle}\label{sec:rerun}
A research cycle of the engine is a preregistered sequence of stages, each with a success criterion fixed before it
runs (\cref{rem:freeze}). The cycle of the case study was run again on the frozen code: all \DrerunStages{} stages,
of which \DrerunCommon{} are also recorded in the archive. On all \DrerunAgree{} of these the verdict agreed with the
archive, the one failure included: the stage that proves new lemmas from statements given to it failed in both. The
proving stage of the rerun took its proofs from the cache, and they are not counted as proved (\cref{tab:rerun}).

\subsection{Compute: one laptop GPU}\label{sec:eval-compute}
Everything above ran on one laptop GPU with \DgpuGB~GB of memory. The two proof experts are open models of seven and
eight billion parameters, in four-bit and six-bit quantisations, loaded one at a time; the model files of all experts
come to about \DmodelsGB~GB. The longest configuration of the ablation took \DablEtwoSec{} seconds. No run used a
hosted model or a cluster, and no model was trained for the engine beyond the small rankers of \(\Mt2\), on the same
computer. The engine's capability on this computer comes from its architecture, in which a small model need only
propose and the kernel decides, rather than from the size of the models it calls.

\section{The engine at work: research campaigns}\label{sec:case}

The research monographs of the programme enter the engine as input (\cref{sec:prog-research}), and the engine's
research work is organised as campaigns opened from them. This section describes the five campaigns the specification
defines and what the engine computes in them, and then the campaign on Grothendieck's standard conjectures, the
engine's main research campaign, in which it did the work recorded with its provenance.

\subsection{Five campaigns from five research works}\label{sec:case-five}
Each campaign takes its world, its obstructions and its falsification tests from one research work and computes only
what that work's framework licenses (\cref{fig:campaigns}). None claims a proof of its subject, and each states first
what it does not construct \cite[Part~XI]{Spec2026}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-campaigns.pdf}
\caption{The five campaigns opened from the research works, each a cell of the honeycomb round the intake. Figure of the
specification.}\label{fig:campaigns}
\end{figure}

\begin{description}
\item[K4, Arithmetic Spectral Descent \cite{ASD2026}] The world is a finite-dimensional space of test functions and the
  Hermitian forms the explicit formula defines on it; nothing in the campaign leaves that space. In this campaign the
  engine's library proves, among others, an exact identity for the weighted count of zeros of the path quadric
  \(x_0x_1+x_1x_2+\dots+x_{k-1}x_k\) over \(\F_q\), a bound of square-root quality for its error term by iterated
  Parseval, the sign of that term on the quadratic residues for \(q\equiv1\pmod 4\), and Stepanov's point-count bound
  (\cref{ex:stepanov}).
\item[K5, Fractured Adelic Geometry \cite{FAG2026}] The world is a finite set of elliptic curves over the rationals from
  a frozen database snapshot, with the invariants a certified computation can reach for each; numerical statements about
  analytic rank are meaningful only with proved error bounds.
\item[K8, The Archimedean Prism \cite{TAP2026}] The world is a family of explicit smooth projective hypersurfaces,
  whose cohomology decomposes into eigenspaces of dimension one for a group of characters; the campaign counts Hodge classes and compares the
  counts with a published theorem. It constructs no cycle and proves no case.
\item[K6, Strained Prismatic Geometry \cite{SPG2026}] The world is the set of abc-triples with the radical and the
  quality in which the subject conjecture is stated; a negative answer counts.
\item[K7, The Arithmetic Topos \cite{TAT2026}] The world is one elliptic curve over the rationals, one weight-two
  newform, and the two finite lists of numbers that the classical correspondence says must agree; the campaign compares
  them over an explicit bound and certifies each agreement, a verification over a declared range and not a proof of
  modularity.
\end{description}

\begin{proposition}[Campaign K4]\label{prop:k4}
Let \(q\) be prime, \(t\colon\F_q\to\C\), and let \(N\) be the sum of \(t(x_0)\cdots t(x_k)\) over the zeros of the path
quadric in \(k+1\) variables, \(M=\sum t\) and \(R\) the remainder. Then \(qN=M^{k+1}+R\); if \(\lvert t\rvert\le B\),
then \(\lvert R\rvert^2\le(q-1)^2\lVert t\rVert_2^4B^{2k}q^{k+1}\) in \(k+2\) variables; and if \(q\equiv1\pmod 4\) and
\(t\) is the indicator of the quadratic residues, then \(R\) is real and \((-1)^kR>0\).
\end{proposition}
\lean{GaiMua.Campaigns.K4S.identity, GaiMua.Campaigns.K4S.R_bound, GaiMua.Campaigns.K4SClosed.k4s_c1}

\subsection{The campaign on the standard conjectures}\label{sec:case-sc}
The engine's main research campaign addresses the standard conjectures of Grothendieck
\cite{Grothendieck1969,Kleiman1994}, and in particular the conjecture of Hodge type for cycles of codimension two on
fourfolds in positive characteristic. The campaign is organised as the rising-sea loop of \cref{sec:disc-rsl}, and its
results are the subject of the paper on Alien Hodge Motives \cite{AHM2026}. We describe the engine's part in it, and
only that part: the steps the provenance ledger records as the engine's. \Cref{fig:campaign} shows the
campaign in outline.

For a smooth projective variety \(X\) of dimension \(d\) with a Lefschetz operator \(L\), the standard conjecture of Hodge
type asserts that on the primitive algebraic classes of codimension \(i\le d/2\), taken modulo numerical equivalence, the
pairing \((x,y)\mapsto(-1)^i\langle x, L^{d-2i}y\rangle\) is positive definite. Over the complex numbers it follows from
the Hodge index theorem; in positive characteristic the first open case is that of codimension two on fourfolds. The
local approach through Hilbert symbols \cite{AnconaMarmora2025} is the campaign's starting point, and its reach is a
theorem of the engine's library: the local data at the finite places determine the number of negative entries of a form
modulo four and nothing more, which decides the sign of a block of rank at most three and leaves a block of rank four
undecided (\cref{prop:window}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-campaign.pdf}
\caption{The campaign as a rising sea: from the Dwork walls, through the scan and the three worlds, to the
fixed-point theorem.}\label{fig:campaign}
\end{figure}

\subsection{The obstruction: the Dwork walls}\label{sec:case-obstruction}
The campaign's first sustained obstruction was a wall: on the Dwork family of sextic fourfolds, a weight-four motive
of rank five with Hodge numbers all one and not of CM type in general, the sign of the intersection form on the
algebraic classes of a Tate block could not be decided from local data at the wall points. The engine computed the
Frobenius data of the family, found the laws that hold off the walls, and located the walls as the points where
those laws stop deciding. The walls of the Dwork family are not resolved, in this campaign or in \cite{AHM2026}.

\subsection{The scan and the three worlds}\label{sec:case-scan}
The response was the rising sea: instead of attacking the Dwork walls, look for worlds of the same hardest type in
which the obstruction does not arise. The engine scanned every hypergeometric datum \((\alpha;\beta)\) with
\(\beta\equiv\alpha+\tfrac12\), of rank at most \DscanRank{}, \DscanData{} data in all. In rank five and Hodge type
\((1,1,1,1,1)\), the hardest type of the scan, it found \DscanWorlds{} worlds up to the exchange of \(\alpha\) and
\(\beta\) (\cref{tab:worlds}): the one already known, \(\Hone\), and two new ones, \(\Sthreethree\) and
\(\Sthree\).

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l l l l l@{}}
\toprule
World & \(\alpha\) & \(\beta\) & CM field of \(\CB\) & Walls predicted\\
\midrule
\(\Hone\) & \((\tfrac12)^5\) & \(0^5\) & \(\Q(i)\) & \(q\equiv3\pmod 4\)\\
\(\Sthreethree\) & \(\tfrac13,\tfrac13,\tfrac12,\tfrac23,\tfrac23\) & \(0,\tfrac16,\tfrac16,\tfrac56,\tfrac56\) &
  \(\Q(i)\) & \(q\equiv3\pmod 4\)\\
\(\Sthree\) & \(\tfrac13,\tfrac12,\tfrac12,\tfrac12,\tfrac23\) & \(0,0,0,\tfrac16,\tfrac56\) & \(\Q(\sqrt{-3})\) &
  \(q\equiv2\pmod 3\)\\
\bottomrule
\end{tabular}
\caption{The worlds of rank five and Hodge type \((1,1,1,1,1)\) found by the scan.}\label{tab:worlds}
\end{table}

Two structural findings came with the worlds. First, the Levelt involution of the three worlds is one and the same
signed anti-diagonal permutation \(\sigH\) \cite{BeukersHeckman1989}: the orthogonal splitting at the fixed point
\(t=-1\) of \(t\mapsto1/t\), into a definite part of rank three and a part \(\CB\) of rank two, is a phenomenon of
the data with \(\beta=\alpha+\tfrac12\), not an accident of \(\Hone\). Second, the walls are predicted by the
discriminant of \(\CB\): they lie at the primes inert in \(\Q(\sqrt{-\disc\CB})\). The prediction agrees, prime by
prime, with the exact Frobenius data, computed by finite hypergeometric sums; for \(\Sthree\) the walls lie at
\(q\equiv2\pmod 3\) and not at \(q\equiv3\pmod 4\), which is the signature of \(\Q(\sqrt{-3})\) rather than
\(\Q(i)\). The scan also shows that these three are the complete list of the class in rank at most \DscanRank{}.

On these three worlds the fixed-point theorem of \cite{AHM2026} proves, under the geometric hypotheses stated there,
that the intersection form is positive definite on numerical classes in the hypergeometric summand at all primes
outside a finite set and a set of density zero, without the Tate conjecture or CM lifts; on the part \(\CB\) the
sign is opposite to the Betti sign. Its arithmetic core is verified in Lean: \DahmTheorems{} theorems in
\DahmModules{} modules, each on the three standard axioms. The paper has \DahmPages{} pages and was published on
Hexagon as \DahmHexagon{}. It does not prove the standard conjectures, and it has not been refereed.

\begin{table}[tp]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth} >{\raggedright\arraybackslash}p{.6\textwidth}@{}}
\toprule
Steps & What the record shows\\
\midrule
Two masked theorems regenerated & \texttt{bit\_nonvacuous} and \texttt{binary\_nonvacuous} proved again under the
  kernel's check, cache off.\\
Two code repairs admitted & \(\Mt3\) functions admitted by the code gate (\cref{pri:codegate}).\\
Six inferred programs & one per family, each agreeing with the masked computation on every held-out member
  (\cref{sec:meta-m3}).\\
The latent ranker kept & the latent ranking of \cref{sec:meta-m2} kept in place of the learned one, on held-out
  files.\\
Six instances of the square-class law & on each family, the square class of \(P(1)\) on the members of sign
  \(-1\), and of \(P(-1)\) on those of sign \(+1\), is the same for every member up to the factor \(p\); \(P\) is
  the characteristic polynomial of normalised Frobenius on the invariant motive.\\
Total Lie algebras from ring data & for \DuoneRings{} cohomology rings, from K3 surfaces and their Hilbert squares to
  abelian varieties and hypersurface fourfolds, the total Lie algebra \cite{LooijengaLunts1997} computed from the
  ring alone agrees with the value in the literature.\\
Newton--Hodge decomposition at the walls & at every wall point of the stage, the Newton polygon split into pieces
  with their Hodge types.\\
CM-point candidates by wall rates & \DufourCM{} candidates, ranked by how much more often the walls reduce at them
  than in the background; candidates, not CM points.\\
A new channel decided a leaf; applicability certificates & \DutwoChannels{} new channels on \DutwoWorlds{} worlds:
  \DutwoActed{} of the \DutwoOutcomes{} outcomes acted, two deciding a leaf and one splitting a block, and each of
  the other \DutwoCerts{} returned a certificate naming the hypothesis that fails.\\
\bottomrule
\end{tabular}
\caption{The steps of the build cycle that the provenance ledger records as the engine's.}\label{tab:steps}
\end{table}

\subsection{The engine's steps in the build cycle}\label{sec:case-steps}
The cycle rerun in \cref{sec:rerun} was written by the meta-layer of the build cycle that precedes it, and the
provenance ledger of that build cycle records, step by step, which component produced each result. \Cref{tab:steps} lists the \DengineSteps{} steps it
records as the engine's, grouped by stage.

The pattern of \cref{tab:steps} is the pattern of the architecture. The engine proposes widely, by models and by
search, and what survives is what a checker other than the proposer accepted: the kernel for theorems, the code
gate for repairs, held-out members for programs and laws, the literature for the Lie algebras, and applicability
certificates for channels that do not apply. The ledger also records the steps of the campaign that were designed
outside the engine; they are not counted here.

\section{Related work}\label{sec:related}

\subsection{Machine proof in Lean}\label{sec:rel-prove}
Formal proof with learned models began with generative models of tactic steps \cite{GPTf2020} and retrieval of premises
from a library \cite{LeanDojo2023}, and has grown into systems that prove competition problems in Lean with
reinforcement learning at scale \cite{AlphaProof2025,Aristotle2025,SeedProver2025}, open whole-proof models that repair
their output against the kernel's messages \cite{DeepSeekProverV2,GoedelProverV2}, and step provers that search tactic
by tactic \cite{BFSProverV2}. The benchmarks of the field, miniF2F and PutnamBench \cite{MiniF2F2022,PutnamBench2024},
measure the proof of given statements. GAI-MUA Math uses two of these open models as proof experts and adds nothing to
their training. What it adds is the structure round them: a coverage condition that decides which of them is asked
about which goal, a gluing step that composes their partial proofs, and a kernel check of the whole that makes their
correctness irrelevant to the engine's guarantees. Its subject is also different. The engine is not primarily a prover
of given statements but a system for producing the statements, structures and worlds that research needs, and its
evaluation is on its own research frontier rather than on a benchmark; the standard benchmarks are deferred to version
1.1 (\cref{sec:boundaries}).

\subsection{Discovery with language models}\label{sec:rel-discovery}
Language models have found new mathematical constructions when an evaluator scores what they propose: programs for
combinatorial constructions \cite{FunSearch2024}, algorithms and bounds \cite{AlphaEvolve2025}, and olympiad geometry
with a symbolic engine \cite{AlphaGeometry2024}. The engine shares the principle that a proposer need not be trusted if
its outputs are checked, and differs in what checks them and what is searched. The checker is the Lean kernel, so that a
result is a theorem rather than a high score; and the search is driven by certified obstructions, so that the engine
responds to the reason a construction failed rather than to its distance from a target. Library learning in the sense of
DreamCoder \cite{DreamCoder2021} is close to the engine's language system and its inferred programs, which abstract
primitives from instances; the engine requires two instances at least, a declared compression, and admission by the
kernel of the world in which the primitive lives.

\subsection{Sheaves, toposes and learning}\label{sec:rel-sheaves}
Cellular sheaves and their Laplacians \cite{HansenGhrist2019} have been used to build neural architectures in which
features live on the vertices of a graph and restriction maps on its edges \cite{Bodnar2022}; the kernel's layers L1 and
L2 are of this kind, with the difference that the engine computes them exactly over the rationals and reads their
outputs as certificates. Toposes have been proposed as bridges between mathematical theories \cite{Caramello2017}; the
engine's use is more modest and more operational, a finite presheaf topos on the classes of goals, whose subterminal
objects are the competence regions of its experts. The foundations are those of the Grothendieck school
\cite{SGA4} and the standard texts \cite{MacLaneMoerdijk1992,Johnstone2002}.

\subsection{Mixtures of experts}\label{sec:rel-moe}
A mixture of experts routes an input to experts by a learned gate and combines their outputs \cite{Jacobs1991}; sparse
mixtures route to a few experts by their scores \cite{Shazeer2017,Fedus2022}. Topos-MoE keeps the idea of specialised
experts and replaces both the gate and the combination: admission is a coverage condition decided on the regions alone,
and combination is gluing, decided by the kernel. The licence table refuses, by theorem, the move that a scored mixture
makes implicitly, the admission of a family on its scores (\cref{prop:noscores}).

\subsection{Verified systems and specification-driven engineering}\label{sec:rel-verified}
The engine's engineering descends from verified systems in which a specification is the unit of accountability: an
operating-system kernel proved against its specification \cite{seL42009} and a compiler proved to preserve the semantics
of its source \cite{CompCert2009}. The engine does not prove its whole implementation correct. It proves the properties
of its trusted ring and of every verdict it returns, traces every requirement of its specification to code and tests,
and measures the effectiveness of the tests by mutation \cite{JiaHarman2011}. The trust base of every proof is the Lean
kernel \cite{deMouraUllrich2021} with Mathlib \cite{Mathlib2020}, in the sense of the de Bruijn criterion
\cite{BarendregtWiedijk2005}.

\subsection{The Grothendieckian Programme and the machine}\label{sec:rel-programme}
The architecture of the engine is that of the Grothendieckian Machine \cite{GAIMUA2026} and its topos-native kernel
\cite{TNI2026}, the machine at the centre of the Grothendieckian Programme \cite{TGP2026}, made precise in the
specification \cite{Spec2026}. The theses \cite{Theses2026} and problems \cite{Problems2026} of the programme are
stated and argued in the programme papers, and the overview \cite{Overview2026} relates the seven works to one
another. The research results of the engine's main campaign are the subject of the paper on Alien
Hodge Motives \cite{AHM2026}.

\section{Boundaries}\label{sec:boundaries}

\subsection{What is not claimed}\label{sec:bound-not}
The guarantees of this paper are of two kinds, and they are not to be confused. The first kind is formal: every proof
the engine returns has been replayed by the Lean kernel on the three standard axioms, and every anchored statement of
this paper is a theorem of the engine's library within the same axioms. These hold of
the code as released. The second kind is empirical: the ablation, the rerun and the case study report what happened,
on one computer, in the runs recorded. They are evidence of capability, not measurements of a rate.

Accordingly, no ranking against other provers is claimed, and no comparison is made. The masked-rediscovery task is
not a standard benchmark. The engine's research results are what its ledger records, and the standard conjectures are
not proved: the main theorem of Alien Hodge Motives is conditional on its stated geometric hypotheses and concerns
numerical classes, and the Dwork walls remain open.

\subsection{Limitations}\label{sec:bound-limits}
\begin{itemize}
\item \emph{Coverage of the specification.} \DspecImpl{} of the \DspecReqs{} requirements are implemented. The
  unimplemented ones concentrate in the Parts on formal verification, research programmes, runtime operations and
  conformance (\cref{app:trace}). The Parts on the universe system, the language system and recursive discovery are
  implemented in full, and \DpartIVImpl{} of the \DpartIVReqs{} requirements of the kernel's Part.
\item \emph{Scale of the evaluation.} The ablation has \Dtargets{} targets and one run per configuration. It shows
  that each expert extends what the closers reach; it cannot separate the two experts or estimate a success rate.
\item \emph{The archived difference.} The archived run proved one theorem more than the release run. The difference
  lies in the second round of a model expert, whose sampling varies between runs, and the release does not
  reproduce it.
\item \emph{The twelve principles.} The engine implements the clauses that \DthesesImpl{} of the twelve preregistered
  tests decide; for principles \DthesesOpen{} the mechanism is present in the form this paper describes but the clause is
  not yet satisfied in full (\cref{sec:prog-tests}). The falsification studies of the design have not been run, and none
  of the results here is offered as one.
\item \emph{Assessment by the author.} The records of the engine's research work are the engine's own, and a method
  assessed by its own records has not been independently assessed. The specification requires that the studies of the
  design be run, or independently reviewed, by a party other than its author.
\item \emph{Third-party models.} The model experts are open models trained by others; the engine's guarantees do not
  depend on their correctness, but its reach does.
\item \emph{The finite fragment.} The kernel decides finite sites, finite descent data and finite tables. Statements
  beyond the finite fragment enter as Lean statements, proved by the kernel, or as obligations; they are never decided
  by a finite proxy.
\end{itemize}

\subsection{Towards version 1.1}\label{sec:bound-next}
The next version will report the engine on the standard benchmarks miniF2F and PutnamBench under the same discipline:
frozen code, recorded runs, cache off, every number from a record. The campaign on the standard conjectures continues
from the obstructions that remain, the Dwork walls and the worlds of rank seven first, in which the Levelt
splitting still holds but both blocks are indefinite.

\appendix
\bookmarksetup{startatroot}
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\addtocontents{toc}{\protect\addvspace{.9em}}
\section{Reproduction}\label{app:reproduce}

Every number of the paper is taken from a record of the release, and the records are reproduced by the commands
below, run from the root of the engine's repository (\mbox{\texttt{\DrepoSoftware}}, version 1.0.0).
The computer of every run is recorded with the release:
one \Dgpu{}, profile \texttt{\Dprofile}; the Lean toolchain \mbox{\texttt{\DleanToolchain}}; Mathlib at revision
\texttt{\Dmathlib}.

\subsection{Installation}\label{app:repro-install}
\begin{verbatim}
cd lean && lake exe cache get
lake build gaimua-kernel
cd .. && uv sync --frozen
uv run gaimua doctor
uv run gaimua models pull
\end{verbatim}
The last command fetches the files of \cref{tab:models} and checks each against its \mbox{SHA-256}.

\subsection{Checking the receipts}\label{app:repro-receipts}
\begin{verbatim}
bash tools/sw_check.sh
uv run --frozen python -B tools/sw_axiom_gate.py
uv run --frozen python -B tools/traceability.py
\end{verbatim}
The first runs the software gates, the tests, the mutants and the shared vectors; the second the Lean build and the
axiom audit; the third the traceability matrix of the specification. They write the records of the directory
\code{out/software}: the report of the gates, the test receipts, the mutation records of Python and of Lean, the
shared vectors, the axiom audit and the traceability matrix, from which \cref{tab:assurance} and \cref{app:trace} are
drawn.

\subsection{Reproducing the results}\label{app:repro-results}
\begin{verbatim}
uv run --frozen python -u -B reproduce/recorded_run.py
uv run --frozen python -u -B reproduce/ablation.py
uv run --frozen python -B reproduce/results.py
\end{verbatim}
The first reproduces the run of \cref{sec:moe-run}, the second the four configurations of the ablation, and the third
writes the results record of the release from them and from the archived records. The ablation runs the masked-rediscovery stage of the preregistered cycle with the arguments of its specification;
an expert is switched off from outside, and the code of the stage library is not changed. The results record lists
every target of every configuration with its outcome, the seconds and the kernel calls, the comparison with the
archived run, the rerun stage by stage, and the digests of the archived records it does not recompute.

\section{Traceability by Part}\label{app:trace}

The requirements of the specification by Part, with the number implemented in version 1.0. A requirement is
implemented when it has an implementing module, a passing test and an effective receipt (\cref{sec:eng-trace}).

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l l r r@{}}
\toprule
Part & Subject & Requirements & Implemented\\
\midrule
I & The constitution & \DpartIReqs & \DpartIImpl\\
II & The mathematical substrate & \DpartIIReqs & \DpartIIImpl\\
III & Artifacts, worlds and evidence & \DpartIIIReqs & \DpartIIIImpl\\
IV & The topos-native kernel & \DpartIVReqs & \DpartIVImpl\\
V & The universe system & \DpartVReqs & \DpartVImpl\\
VI & The language system & \DpartVIReqs & \DpartVIImpl\\
VII & Algorithm contracts & \DpartVIIReqs & \DpartVIIImpl\\
VIII & Formal verification & \DpartVIIIReqs & \DpartVIIIImpl\\
IX & Recursive discovery & \DpartIXReqs & \DpartIXImpl\\
X & Self-evolution & \DpartXReqs & \DpartXImpl\\
XI & Research programmes & \DpartXIReqs & \DpartXIImpl\\
XII & Runtime operations & \DpartXIIReqs & \DpartXIIImpl\\
XIII & Conformance & \DpartXIIIReqs & \DpartXIIIImpl\\
& Front matter and appendices & \DpartOtherReqs & \DpartOtherImpl\\
\addlinespace[3pt]
& All & \DspecReqs & \DspecImpl\\
\bottomrule
\end{tabular}
\caption{Requirements of the specification by Part.}\label{tab:trace}
\end{table}

The Parts with the fewest implemented requirements are those on formal verification beyond the kernel, on the
research programmes, on the runtime operations of a deployed service and on conformance. The specification prints
the status of every requirement beside it, generated from the same traceability matrix.

\section{Lean anchors}\label{app:anchors}

Every statement of the paper that is formalised is anchored to the declarations of the engine's Lean library that
prove it, and every anchored declaration is a theorem or a definition of the axiom audit of the release, within
\code{propext}, \code{Classical.choice} and \code{Quot.sound}. The table lists, for each anchored statement, its
page and the full names of its declarations; the engine's repository gives, in \mbox{\code{docs/paper}}, the module and the
axiom closure of each.

\ENGanchortable

\section{The records of the release}\label{app:records}

\subsection{Digests of the records}\label{app:rec-digests}
The results record of the release names every record it rests on by its \mbox{SHA-256}; the prefixes below identify them.
The frozen code is a tree of \DbaseFiles{} files with digest \texttt{\DbaseDigest}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l l@{}}
\toprule
Record & \mbox{SHA-256} (prefix)\\
\midrule
ablation, \(\Ex0\) & \texttt{\DablEzeroDigest}\\
ablation, \(\Ex0+\Ex3\) & \texttt{\DablEthreeDigest}\\
ablation, \(\Ex0+\Ex2\) & \texttt{\DablEtwoDigest}\\
ablation, full family & \texttt{\DablFullDigest}\\
archived run of the task & \texttt{\DarchDigest}\\
\addlinespace[3pt]
statement of the recorded run & \texttt{\DsmokeStmtSha}\\
proof of the recorded run, accepted by the kernel & \texttt{\DsmokeProofSha}\\
\bottomrule
\end{tabular}
\caption{The records of the ablation and of the recorded run.}\label{tab:digests}
\end{table}

\subsection{The targets of the ablation}\label{app:rec-targets}
\Cref{tab:targets} lists the \Dtargets{} targets of \cref{sec:ablation} and the configurations that proved each,
with the cache off; the archived run is the comparison.

\begin{table}[ht]
\centering\small
% generated by tools/data.py from work/release/RESULTS-v1.0.0.json; do not edit (gate "data")
\begin{tabular}{@{}l c c c c c@{}}
\toprule
Target & \(\Ex0\) & \(\Ex0+\Ex3\) & \(\Ex0+\Ex2\) & full & archived\\
\midrule
\texttt{wall\_m1p2} & --- & --- & --- & --- & ---\\
\texttt{bit\_by\_hasse} & --- & --- & --- & --- & ---\\
\texttt{bit\_nonvacuous} & yes & yes & yes & yes & yes\\
\texttt{leg\_neg\_one} & --- & --- & --- & --- & yes\\
\texttt{ogus\_hasse} & --- & --- & --- & --- & ---\\
\texttt{binary\_nonvacuous} & --- & yes & yes & yes & yes\\
\bottomrule
\end{tabular}

\caption{The targets of masked rediscovery and the configurations that proved them.}\label{tab:targets}
\end{table}

\subsection{The rerun of the preregistered cycle}\label{app:rec-rerun}
\Cref{tab:rerun} gives the rerun of \cref{sec:rerun} stage by stage: its verdict and seconds, the archived verdict
and seconds where the archive records the stage, and the digest of the stage's record.

\begin{table}[ht]
\centering\small
% generated by tools/data.py from work/release/RESULTS-v1.0.0.json; do not edit (gate "data")
\begin{tabular}{@{}l c r c r l@{}}
\toprule
Stage & Success & Seconds & Archived & Archived seconds & SHA-256 (prefix)\\
\midrule
\texttt{B1-u1} & yes & 220.9 & yes & 292.2 & \texttt{0cbfa26fb60c}\\
\texttt{B2-u4} & yes & 66.8 & yes & 71.2 & \texttt{98e699b4b80e}\\
\texttt{B3-latent} & yes & 13.2 & yes & 13.3 & \texttt{903cd9537683}\\
\texttt{B4-u2} & yes & 0.0 & --- & --- & \texttt{1c75751ef0fd}\\
\texttt{B5-u5} & no & 2,705.8 & no & 2,458.4 & \texttt{23882ced23e1}\\
\texttt{B6-s4} & yes$^{*}$ & 2,306.5 & --- & --- & \texttt{56566acdefeb}\\
\texttt{B7-gcode} & yes & 46.4 & --- & --- & \texttt{adcbb8b538ee}\\
\texttt{B8-m3} & yes & 48.0 & yes & 69.9 & \texttt{668134d030c0}\\
\texttt{B9-k1} & yes & 0.2 & yes & 0.2 & \texttt{fbf27b9e942c}\\
\texttt{B10-map} & yes & 0.0 & --- & --- & \texttt{0f426ef3a1f2}\\
\texttt{B11-accept} & yes & 0.0 & --- & --- & \texttt{bb9295a40f9a}\\
\texttt{B12-meta} & yes & 0.0 & --- & --- & \texttt{a3d67203e6ad}\\
\texttt{B13-gates} & yes & 81.3 & --- & --- & \texttt{7b3d81533481}\\
\bottomrule
\end{tabular}

\caption{The rerun of the preregistered cycle. \(^{*}\)Proofs taken from the cache, not counted as
proved.}\label{tab:rerun}
\end{table}

\subsection{The proof of the recorded run}\label{app:rec-proof}
The proof that the whole-proof expert wrote for the statement of \cref{sec:moe-run}, and that the kernel accepted, has
\DsmokeProofLines{} lines; it is given, as recorded, in the directory \mbox{\code{docs/paper}} of the engine's repository, and the digests of the statement
and of the proof are those of \cref{tab:digests}. The proof
reduces the statement to the closed form of the sum from Mathlib, then proves by a case split on the parity of
\(n\) that \(n(n+1)\) is even, so that halving and doubling cancel; the closing steps are \code{omega}.

\section{The preregistered tests of the twelve principles}\label{app:theses}

Each principle of \cref{sec:prog-theses} is decided, for an implementation, by one preregistered test of the
specification, \code{T-THE-001} to \code{T-THE-012}, and each test decides one clause \cite[Chapter~2]{Spec2026}.
\Cref{tab:thesestests} lists, for each principle T\(n\), the clause that the test numbered \(n\) decides, its status in
version 1.0 as the traceability matrix records it, and its first implementing module, a module of
\code{GaiMua.Core}.

\begin{table}[ht]
\centering\footnotesize
% generated by tools/data.py from work/spec/src/Part_I_Constitution.md and out/software/traceability.json; do not edit (gate "data")
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{.3\textwidth} l l l@{}}
\toprule
& Principle & Clause & Status & Module\\
\midrule
T1 & worlds & \texttt{GM-KER-006} & implemented & \texttt{Artifact.World}\\
T2 & status & \texttt{GM-STS-003} & implemented & \texttt{Status.Basic}\\
T3 & structured latent space & \texttt{GM-MUE-001} & implemented & \texttt{Math.Cocycle}\\
T4 & attention as descent & \texttt{GM-TOP-001} & not in 1.0 & \texttt{---}\\
T5 & report failure, abstain without evidence & \texttt{GM-TOP-002} & implemented & \texttt{Math.Cocycle}\\
T6 & the chain of non-implications & \texttt{GM-PRM-001} & implemented & \texttt{Status.Governance}\\
T7 & machines propose, humans authorise & \texttt{GM-PRM-002} & implemented & \texttt{Authority.Ed25519}\\
T8 & the rising sea & \texttt{GM-RMD-001} & not in 1.0 & \texttt{---}\\
T9 & state what is not established & \texttt{GM-ART-001} & implemented & \texttt{Artifact.World}\\
T10 & discovery is recursive & \texttt{GM-RMD-002} & not in 1.0 & \texttt{---}\\
T11 & creating language & \texttt{GM-GML-001} & not in 1.0 & \texttt{---}\\
T12 & the open ledger & \texttt{GM-CNF-004} & implemented & \texttt{Artifact.Evidence}\\
\bottomrule
\end{tabular}

\caption{The twelve principles, their preregistered tests and the status of the clauses they decide.}\label{tab:thesestests}
\end{table}

A test is preregistered in the sense that its procedure, its inputs and its decision rule are fixed before any campaign
runs, and it names a mutation build, a deliberately weakened implementation against which it must fail. A registered
test is superseded, never edited, and its outcome is published whatever it is. The tests decide conformance; they are
not the falsification studies of the theses, which judge the design and have not been run (\cref{sec:prog-tests}).

% Declarations (the author's statements on AI use, licence, data and code), after those of the AHM paper (its D13).
% The run-in headings carry no period of their own: amsart adds one.
\section*{Declarations}\label{sec:declarations}

\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the work reported here was carried out throughout with AI assistance,
including the GAI-MUA engine itself. The architecture, the ideas and the theory of the engine originate with the
author, who is responsible for the paper. The work is protected by copyright.

\subsubsection*{Licence}
The text of this paper is released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The
source code and the Lean library of the engine are released under the Apache License~2.0. The open models used by the
experts are distributed by their authors under their own licences and are not redistributed with the engine.

\subsubsection*{Data and code}
{\setlength{\emergencystretch}{3em}
The engine \cite{Engine2026}, its Lean library, its engineering specification \cite{Spec2026} and the records of the
release named in \cref{app:records} are deposited. The engine is \texttt{doi:\DdoiSoftware}; the specification is
\texttt{doi:\DdoiSpec}; this paper is \texttt{doi:\DdoiPaper}. The three are in the repositories of
\texttt{\DrepoOrg}. \Cref{app:reproduce} gives the commands that reproduce every number of the paper from them.\par}

\subsubsection*{Competing interests}
The author declares no competing interests.

% generated by tools/refs.py from ledger/refs.yaml; do not edit


\begin{thebibliography}{BDG+22}
\bibitem[AM25]{AnconaMarmora2025} \textsc{Giuseppe Ancona and Adriano Marmora}, The Hilbert symbol in the Hodge standard conjecture, \emph{Comment. Math. Helv.} \textbf{100} (2025), 619--662. \href{https://doi.org/10.4171/CMH/591}{doi:10.4171/CMH/591}
\bibitem[BDG+22]{Bodnar2022} \textsc{Cristian Bodnar}, Neural sheaf diffusion: A topological perspective on heterophily and oversmoothing in GNNs, in \emph{Advances in Neural Information Processing Systems 35 (NeurIPS 2022)}, 2022. \href{https://arxiv.org/abs/2202.04579}{arXiv:2202.04579}
\bibitem[BH89]{BeukersHeckman1989} \textsc{Frits Beukers and Gert Heckman}, Monodromy for the hypergeometric function $_nF_{n-1}$, \emph{Invent. Math.} \textbf{95} (1989), 325--354. \href{https://doi.org/10.1007/BF01393900}{doi:10.1007/BF01393900}
\bibitem[BW05]{BarendregtWiedijk2005} \textsc{Henk Barendregt and Freek Wiedijk}, The challenge of computer mathematics, \emph{Philos. Trans. Roy. Soc. A} \textbf{363} (2005), 2351--2375. \href{https://doi.org/10.1098/rsta.2005.1650}{doi:10.1098/rsta.2005.1650}
\bibitem[Car17]{Caramello2017} \textsc{Olivia Caramello}, \emph{Theories, Sites, Toposes: Relating and Studying Mathematical Theories through Topos-Theoretic 'Bridges'}, Oxford University Press, 2017. \href{https://doi.org/10.1093/oso/9780198758914.001.0001}{doi:10.1093/oso/9780198758914.001.0001}
\bibitem[CSX+25]{SeedProver2025} \textsc{Luoxin Chen}, Seed-Prover: Deep and broad reasoning for automated theorem proving, preprint, 2025. \href{https://arxiv.org/abs/2507.23726}{arXiv:2507.23726}
\bibitem[EWN+21]{DreamCoder2021} \textsc{Kevin Ellis}, DreamCoder: Bootstrapping inductive program synthesis with wake-sleep library learning, in \emph{Proceedings of the 42nd ACM SIGPLAN International Conference on Programming Language Design and Implementation (PLDI 2021)}, ACM, 2021, 835--850. \href{https://doi.org/10.1145/3453483.3454080}{doi:10.1145/3453483.3454080}
\bibitem[FZS22]{Fedus2022} \textsc{William Fedus, Barret Zoph, and Noam Shazeer}, Switch transformers: Scaling to trillion parameter models with simple and efficient sparsity, \emph{J. Mach. Learn. Res.} \textbf{23} (2022), Paper No. 120. \href{https://arxiv.org/abs/2101.03961}{arXiv:2101.03961}
\bibitem[GG23]{LlamaCpp} \textsc{Georgi Gerganov}, llama.cpp: LLM inference in C/C++, software, github.com/ggml-org/llama.cpp, 2023. \url{https://github.com/ggml-org/llama.cpp}
\bibitem[Gro69]{Grothendieck1969} \textsc{Alexander Grothendieck}, Standard conjectures on algebraic cycles, in \emph{Algebraic Geometry (Internat. Colloq., Tata Inst. Fund. Res., Bombay, 1968)}, Oxford University Press, 1969, 193--199.
\bibitem[Gro86]{GrothendieckRS} \textsc{Alexandre Grothendieck}, \emph{R\'{e}coltes et Semailles. R\'{e}flexions et t\'{e}moignage sur un pass\'{e} de math\'{e}maticien}, 1986, typescript, Universit\'{e} des Sciences et Techniques du Languedoc, Montpellier; Gallimard, Paris, 2022 (2 vols.); cited from the transcription by M. Carmona. \url{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/RetSbis.pdf}
\bibitem[Har25]{Aristotle2025} \textsc{Tudor Achim}, Aristotle: IMO-level automated theorem proving, the Harmonic team, preprint, 2025. \href{https://arxiv.org/abs/2510.01346}{arXiv:2510.01346}
\bibitem[HG19]{HansenGhrist2019} \textsc{Jakob Hansen and Robert Ghrist}, Toward a spectral theory of cellular sheaves, \emph{J. Appl. Comput. Topol.} \textbf{3} (2019), 315--358. \href{https://doi.org/10.1007/s41468-019-00038-7}{doi:10.1007/s41468-019-00038-7}
\bibitem[HMS+25]{AlphaProof2025} \textsc{Thomas Hubert, Rishi Mehta, and Laurent Sartran}, Olympiad-level formal mathematical reasoning with reinforcement learning, \emph{Nature} (2025), and the AlphaProof team. \href{https://doi.org/10.1038/s41586-025-09833-y}{doi:10.1038/s41586-025-09833-y}
\bibitem[HYC+24]{QwenCoder2024} \textsc{Binyuan Hui}, Qwen2.5-Coder technical report, preprint, 2024. \href{https://arxiv.org/abs/2409.12186}{arXiv:2409.12186}
\bibitem[JH11]{JiaHarman2011} \textsc{Yue Jia and Mark Harman}, An analysis and survey of the development of mutation testing, \emph{IEEE Trans. Softw. Eng.} \textbf{37} (2011), 649--678. \href{https://doi.org/10.1109/TSE.2010.62}{doi:10.1109/TSE.2010.62}
\bibitem[JJNH91]{Jacobs1991} \textsc{Robert A. Jacobs, Michael I. Jordan, Steven J. Nowlan, and Geoffrey E. Hinton}, Adaptive mixtures of local experts, \emph{Neural Comput.} \textbf{3} (1991), 79--87. \href{https://doi.org/10.1162/neco.1991.3.1.79}{doi:10.1162/neco.1991.3.1.79}
\bibitem[Joh02]{Johnstone2002} \textsc{Peter T. Johnstone}, \emph{Sketches of an Elephant: A Topos Theory Compendium}, Oxford Logic Guides 43--44, Oxford University Press, 2002.
\bibitem[KEH+09]{seL42009} \textsc{Gerwin Klein}, seL4: Formal verification of an OS kernel, in \emph{Proceedings of the 22nd ACM Symposium on Operating Systems Principles (SOSP 2009)}, ACM, 2009, 207--220. \href{https://doi.org/10.1145/1629575.1629596}{doi:10.1145/1629575.1629596}
\bibitem[Kle94]{Kleiman1994} \textsc{Steven L. Kleiman}, The standard conjectures, in \emph{Motives (Seattle, WA, 1991)}, Proc. Sympos. Pure Math. 55, Part 1, American Mathematical Society, 1994, 3--20. \href{https://doi.org/10.1090/pspum/055.1/1265519}{doi:10.1090/pspum/055.1/1265519}
\bibitem[Ler09]{CompCert2009} \textsc{Xavier Leroy}, Formal verification of a realistic compiler, \emph{Commun. ACM} \textbf{52} (2009), 107--115. \href{https://doi.org/10.1145/1538788.1538814}{doi:10.1145/1538788.1538814}
\bibitem[Liu26a]{AHM2026} \textsc{Vincent Liu}, Alien Hodge Motives and Grothendieck's Standard Conjectures: Levelt splitting, sign reversal, and the Hodge-type conjecture for non-CM hypergeometric motives, version 1.0.0, Zenodo, 2026; Hexagon 2611.01265, 2026. \href{https://doi.org/10.5281/zenodo.24618111}{doi:10.5281/zenodo.24618111}
\bibitem[Liu26b]{GAIMUA2026} \textsc{Vincent Liu}, GAI-MUA: The Grothendieckian Machine. A Mathematical Universe Architecture for Verifiable and Self-Evolving Artificial Intelligence, version 1.0.0, six volumes, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23480696}{doi:10.5281/zenodo.23480696}
\bibitem[Liu26c]{TNI2026} \textsc{Vincent Liu}, GM-Omega-Infinity: Topos-Native Intelligence. A Sheaf-Theoretic Architecture for Verifiable Machine Intelligence, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23538544}{doi:10.5281/zenodo.23538544}
\bibitem[Liu26d]{TGP2026} \textsc{Vincent Liu}, The Grothendieckian Programme. Recursive Mathematical Discovery in the Age of Machine Reasoning, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23669107}{doi:10.5281/zenodo.23669107}
\bibitem[Liu26e]{Engine2026} \textsc{Vincent Liu}, GAI-MUA Math 1.0 (Topos-MoE): the engine, software, version 1.0.0, Zenodo; Apache-2.0, 2026. \href{https://doi.org/10.5281/zenodo.24745089}{doi:10.5281/zenodo.24745089}
\bibitem[Liu26e]{Overview2026} \textsc{Vincent Liu}, The Grothendieckian Programme: An Overview. Seven Open Works on Mathematics and Machine Reasoning, version 1.0, Zenodo; Hexagon 2611.00237, 2026. \href{https://doi.org/10.5281/zenodo.23734422}{doi:10.5281/zenodo.23734422}
\bibitem[Liu26f]{Theses2026} \textsc{Vincent Liu}, The Rising-Sea Theses: Twelve Theses on Mathematics and Machine Reasoning, version 1.0, Zenodo; Hexagon 2611.00259, 2026. \href{https://doi.org/10.5281/zenodo.23734424}{doi:10.5281/zenodo.23734424}
\bibitem[Liu26g]{Problems2026} \textsc{Vincent Liu}, The 57 Grothendieckian Problems: Open Problems for Mathematics and Machine Reasoning from the Grothendieckian Programme, version 1.0, Zenodo; Hexagon 2611.00208, 2026. \href{https://doi.org/10.5281/zenodo.23734427}{doi:10.5281/zenodo.23734427}
\bibitem[Liu26h]{ASD2026} \textsc{Vincent Liu}, Arithmetic Spectral Descent. Obstruction Theory, Hodge--Krein Realization, and a Falsifiable Architecture for the Riemann Hypothesis, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23564898}{doi:10.5281/zenodo.23564898}
\bibitem[Liu26i]{FAG2026} \textsc{Vincent Liu}, Fractured Adelic Geometry. A Foundational Framework for the Birch and Swinnerton-Dyer Conjecture, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23585887}{doi:10.5281/zenodo.23585887}
\bibitem[Liu26j]{TAP2026} \textsc{Vincent Liu}, The Archimedean Prism. Tame Period Geometry and the Hodge Conjecture, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23597954}{doi:10.5281/zenodo.23597954}
\bibitem[Liu26k]{SPG2026} \textsc{Vincent Liu}, Strained Prismatic Geometry. Deformation over the Absolute Base and the abc Conjecture, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23610034}{doi:10.5281/zenodo.23610034}
\bibitem[Liu26l]{TAT2026} \textsc{Vincent Liu}, The Arithmetic Topos. Foundations of a Trace-Theoretic Approach to the Langlands Programme, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.23629681}{doi:10.5281/zenodo.23629681}
\bibitem[Liu26m]{Spec2026} \textsc{Vincent Liu}, GAI-MUA: The Engineering Specification, version 1.0.0, version 1.0.0, Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.24745109}{doi:10.5281/zenodo.24745109}
\bibitem[LL97]{LooijengaLunts1997} \textsc{Eduard Looijenga and Valery A. Lunts}, A Lie algebra attached to a projective variety, \emph{Invent. Math.} \textbf{129} (1997), 361--412. \href{https://doi.org/10.1007/s002220050166}{doi:10.1007/s002220050166}
\bibitem[LTW+25]{GoedelProverV2} \textsc{Yong Lin}, Goedel-Prover-V2: Scaling formal theorem proving with scaffolded data synthesis and self-correction, preprint, 2025. \href{https://arxiv.org/abs/2508.03613}{arXiv:2508.03613}
\bibitem[mC20]{Mathlib2020} \textsc{The mathlib Community}, The Lean mathematical library, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, 367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}
\bibitem[MCP25]{MCP2025} \textsc{Model Context Protocol contributors}, Model Context Protocol specification, version 2025-11-25, modelcontextprotocol.io, 2025. \url{https://modelcontextprotocol.io/specification/2025-11-25}
\bibitem[MM92]{MacLaneMoerdijk1992} \textsc{Saunders Mac Lane and Ieke Moerdijk}, \emph{Sheaves in Geometry and Logic: A First Introduction to Topos Theory}, Universitext, Springer, 1992. \href{https://doi.org/10.1007/978-1-4612-0927-0}{doi:10.1007/978-1-4612-0927-0}
\bibitem[MU21]{deMouraUllrich2021} \textsc{Leonardo de Moura and Sebastian Ullrich}, The Lean 4 theorem prover and programming language, in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}
\bibitem[NVE+25]{AlphaEvolve2025} \textsc{Alexander Novikov}, AlphaEvolve: A coding agent for scientific and algorithmic discovery, preprint, 2025. \href{https://arxiv.org/abs/2506.13131}{arXiv:2506.13131}
\bibitem[PS20]{GPTf2020} \textsc{Stanislas Polu and Ilya Sutskever}, Generative language modeling for automated theorem proving, preprint, 2020. \href{https://arxiv.org/abs/2009.03393}{arXiv:2009.03393}
\bibitem[RBN+24]{FunSearch2024} \textsc{Bernardino Romera-Paredes}, Mathematical discoveries from program search with large language models, \emph{Nature} \textbf{625} (2024), 468--475. \href{https://doi.org/10.1038/s41586-023-06924-6}{doi:10.1038/s41586-023-06924-6}
\bibitem[RPE20]{RFC8785} \textsc{Anders Rundgren, Bret Jordan, and Samuel Erdtman}, JSON Canonicalization Scheme (JCS), RFC 8785, Internet Engineering Task Force, 2020. \url{https://www.rfc-editor.org/rfc/rfc8785}
\bibitem[RSX+25]{DeepSeekProverV2} \textsc{Z. Z. Ren}, DeepSeek-Prover-V2: Advancing formal mathematical reasoning via reinforcement learning for subgoal decomposition, preprint, 2025. \href{https://arxiv.org/abs/2504.21801}{arXiv:2504.21801}
\bibitem[SGA4]{SGA4} \textsc{Michael Artin, Alexander Grothendieck, and Jean-Louis Verdier}, \emph{Th\'{e}orie des Topos et Cohomologie \'{E}tale des Sch\'{e}mas. Tome 1: Th\'{e}orie des topos}, Lecture Notes in Math. 269, Springer, 1972, S\'{e}minaire de G\'{e}om\'{e}trie Alg\'{e}brique du Bois-Marie 1963--1964 (SGA 4). \href{https://doi.org/10.1007/BFb0081551}{doi:10.1007/BFb0081551}
\bibitem[SMM+17]{Shazeer2017} \textsc{Noam Shazeer}, Outrageously large neural networks: The sparsely-gated mixture-of-experts layer, in \emph{International Conference on Learning Representations (ICLR 2017)}, 2017. \href{https://arxiv.org/abs/1701.06538}{arXiv:1701.06538}
\bibitem[TLA+24]{PutnamBench2024} \textsc{George Tsoukalas}, PutnamBench: Evaluating neural theorem-provers on the Putnam mathematical competition, in \emph{Advances in Neural Information Processing Systems 37 (NeurIPS 2024), Datasets and Benchmarks}, 2024. \href{https://arxiv.org/abs/2407.11214}{arXiv:2407.11214}
\bibitem[TWL+24]{AlphaGeometry2024} \textsc{Trieu H. Trinh, Yuhuai Wu, Quoc V. Le, He He, and Thang Luong}, Solving olympiad geometry without human demonstrations, \emph{Nature} \textbf{625} (2024), 476--482. \href{https://doi.org/10.1038/s41586-023-06747-5}{doi:10.1038/s41586-023-06747-5}
\bibitem[XLS+25]{BFSProverV2} \textsc{Ran Xin}, Scaling up multi-turn off-policy RL and multi-agent tree search for LLM step-provers, preprint (BFS-Prover-V2), 2025. \href{https://arxiv.org/abs/2509.06493}{arXiv:2509.06493}
\bibitem[YSG+23]{LeanDojo2023} \textsc{Kaiyu Yang}, LeanDojo: Theorem proving with retrieval-augmented language models, in \emph{Advances in Neural Information Processing Systems 36 (NeurIPS 2023), Datasets and Benchmarks}, 2023. \href{https://arxiv.org/abs/2306.15626}{arXiv:2306.15626}
\bibitem[ZHP22]{MiniF2F2022} \textsc{Kunhao Zheng, Jesse Michael Han, and Stanislas Polu}, miniF2F: a cross-system benchmark for formal Olympiad-level mathematics, in \emph{International Conference on Learning Representations (ICLR 2022)}, 2022. \href{https://arxiv.org/abs/2109.00110}{arXiv:2109.00110}
\end{thebibliography}
\end{document}